%% file: ban-linial.tex
\documentclass[11pt]{amsart}
\input{preamble}

\hypersetup{pdftitle={Exact bisections of bridgeless cubic graphs},pdfauthor={Mingchang Liu}}
\title{Exact bisections of bridgeless cubic graphs}
\author{Mingchang Liu}
\date{}
\begin{document}
\begin{abstract}
Every finite simple connected bridgeless cubic graph other than the
Petersen graph has a bisection in which each vertex has at most one
neighbour of its own colour. This proves the bridgeless form of the
Ban--Linial conjecture. In a hypothetical counterexample, flips that decrease the number of
monochromatic edges reveal two colourings that satisfy the same local
condition and agree off a four-vertex star, but have opposite majorities. Computer-assisted boundary
calculations then handle strips of pentagons of arbitrary length.
The two sides of the resulting bisection induce isomorphic matchings.
For Petersen, four is the sharp component bound in a bisection into
isomorphic linear forests. We also
construct bisections for one-bridge graphs with cycle-permutation
or vertex-transitive bridgeless cores.
\end{abstract}
\maketitle
\raggedbottom

\section{Introduction}
A locally maximal cut in a cubic graph puts at least two neighbours of
each vertex across the cut. Can the two sides also have the same size?
Such a cut is a \emph{$2$-bisection}: each side induces only isolated
vertices and disjoint edges.

Ban and Linial conjectured in their preprint that every connected cubic
graph except Petersen has a $2$-bisection \cite[Conjecture~1]{banlinial}.
Esperet, Mazzuoccolo and Tarsi found counterexamples with bridges and
no perfect matching \cite{emt}. We prove the bridgeless conjecture
\cite[Conjecture~1.1]{abreu}.

\begin{theorem}\label{thm:main}
Every finite simple connected bridgeless cubic graph other than the
Petersen graph admits a $2$-bisection.
\end{theorem}

A proper three-edge-colouring suffices \cite{banlinial}. Two edge
colours form even cycles. Alternating signs on each cycle balances
the sides, and only edges of the third colour can be monochromatic.
More generally, a cubic graph of circular flow number less than five
has a $2$-bisection \cite[Proposition~5]{emt}. Known cases also include
claw-free bridgeless cubic graphs \cite{clawfree}, cycle-permutation
graphs other than Petersen \cite{abreu}, treelike snarks \cite{zerafa}
and several families of Halin snarks \cite{halin}.

For general cubic graphs, allowing monochromatic trees of order at most three
suffices for a bisection \cite[Theorem~11]{emt}. Keeping the component
bound at two, DeVos and Nurse obtained imbalance at most two for two
classes of cubic graphs \cite{dn}. Mamleev and Shapko proved this for
all even-order subcubic graphs \cite{ms}. Hao, Luo and M\'a\v{c}ajov\'a
also obtained the quasi-bisection bound: they showed that successive
attainable class sizes differ by at most two
\cite[Theorem~2.1]{hlm}.
On $2h$ vertices an imbalance of two gives sizes $h-1$ and $h+1$.
Theorem~\ref{thm:main} gives size $h$ on each side for the bridgeless
graphs other than Petersen.

\subsection*{How balance is recovered}
Give the colours signs $+1$ and $-1$. Their sum is the \emph{charge}
$Q$, and the number of monochromatic edges is the \emph{cost} $c$.
A colouring is \emph{admissible} if each vertex has at most one neighbour
of its own sign. Flipping a vertex that violates this condition lowers
the cost. Every descent therefore reaches an admissible colouring.
The difficulty is to reach charge zero.

In a counterexample satisfying the short-cycle restrictions of
Section~\ref{sec:reductions}, some colouring has descents to opposite
majorities. In a colouring of least such cost, the competing flips expose a monochromatic path
on five vertices. Its middle vertex and its three neighbours form a star.
Recolouring it gives admissible colourings of charges $+2$ and $-2$
with the same exterior (Section~\ref{sec:fork}).

Two such stars can share an arm or have two arms joined by a
monochromatic edge. At the prescribed charge and cost, choose a largest
connected collection of stars linked this way. A nearby monochromatic
edge usually yields a bisection or enlarges the collection. The exception
grows along a strip of pentagons. The length of this strip has no
a priori bound. We keep the marked cells and record the two boundary
signatures and half the excess over the native charge of each gap.
All $7{,}012$ records for seven unmarked cells occur again at length
eight. Replacing seven consecutive cells by eight with the same
record adds one unit of native charge and preserves both joins
and the excess (Sections~\ref{sec:contacts} and~\ref{sec:strip}).

A nearest monochromatic edge in the exterior now gives the final
recolouring. If the exterior is properly coloured, the only obstruction
closes up to form Petersen (Section~\ref{sec:terminal}).

For a set $S$ of vertices, write $Q(S)$ for its charge and $a(S)$ for
the number of monochromatic edges in its edge boundary $\delta(S)$.
Reversing $S$ gives
\begin{equation}\label{eq:flip}
 \Delta Q=-2Q(S),\qquad \Delta c=|\delta(S)|-2a(S).
\end{equation}
Cost counts edges. Admissibility must be checked at vertices: two
boundary edges reaching the same vertex share its allowance of one
monochromatic edge. Appendix~\ref{sec:checks} describes the finite checks.
The \href{https://github.com/michaeliu4/ban-linial-bisections/releases/tag/v1.2.0}{verification archive}
contains the programs and their inputs.

\subsection*{Consequences and the case of a bridge}
The two sides of a cubic $2$-bisection induce matchings of equal size.
Section~\ref{sec:ando} thus proves the Strong Ando conjecture for
connected simple bridgeless cubic graphs, with sharp component bounds.

A bridge introduces a different balance condition: on each side, the
vertices other than the bridge endpoint should split evenly.
Section~\ref{sec:rooted} establishes this for prescribed subdivisions
of cycle-permutation graphs, for their chains and for bipartite
substitutions. In any connected simple cubic graph on $n$ vertices with
a $2$-bisection, at least $n/2+4$ edges admit a rooted colouring after
subdivision.
In a vertex-transitive bridgeless core every edge does. The general
one-bridge case remains open.

\input{sections/reductions}
\input{sections/fork}
\input{sections/contacts}
\input{sections/strip}

\input{sections/terminal}
\input{sections/ando}
\input{sections/rooted}

\input{sections/root-obstruction}
\input{sections/root-limit}
\input{sections/rooted-data}
\input{sections/conclusion}
\section*{AI statement}
GPT-6.2 Astra assisted with the proof.
Gemini 4 Neon and Claude Fable 5.2 assisted with mathematical review.
The author takes full responsibility for all mathematical results and
the contents of this manuscript.

\input{sections/references}
\appendix
\input{sections/verification}
\input{sections/contact-certificate}
\end{document}

%% file: preamble.tex
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,array,longtable,needspace,float}
\usepackage[margin=1in]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,patterns}
\usepackage[unicode,colorlinks=true,linkcolor=blue!48!black,citecolor=blue!48!black,urlcolor=blue!48!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

%% file: sections/reductions.tex
\section{The geometry of a smallest counterexample}\label{sec:reductions}

Let $G$ be a smallest counterexample to Theorem~\ref{thm:main}
among all simple connected bridgeless cubic graphs other than
Petersen, without a girth restriction on comparison graphs. We
exclude squares and adjacent triangles, then contract all remaining
triangles to obtain a host of girth at least five.

Comparison graphs may have parallel edges, counted separately in
degrees and cost, but no loops.

\subsection{Choosing a smaller comparison graph}

A \emph{four-terminal graph} is a connected graph $K$ with four
specified distinct vertices $p_0,p_1,p_2,p_3$ of degree two and all
other vertices of degree three. Suppose that $K$ occurs as an induced
subgraph of a cubic graph, and write $a_i$ for the neighbour of $p_i$
outside $K$. The vertices $a_i$ need not be distinct. To \emph{smooth}
$K$ according to a pairing $M$ of $\{0,1,2,3\}$ means to delete $K$
and add an edge $a_i a_j$ for each $\{i,j\}\in M$. Added edges are
retained as separate edges if they are parallel to existing ones.

\begin{lemma}[Four attachments]\label{lem:four-attachments}
Let $K$ be an induced four-terminal graph in a simple connected
bridgeless cubic graph. At most one of the three pairings produces a
smoothing that is disconnected, has a bridge, or has a loop.
Consequently, any prescribed two pairings contain a connected
bridgeless loopless smoothing.
\end{lemma}

\begin{proof}
Put $R=G-V(K)$, retaining four labelled attachment incidences even
when endpoints coincide. Each component has at least two attachments,
since a sole attachment would be a bridge. If $R$ is disconnected,
it has two components with two attachments each. Both cross-pairings
give connected loopless smoothings. Every bridge within a component
separates its attachments; otherwise it was already a bridge of $G$.
The new edges bypass these bridges through the other component,
and bypass one another.

If $R$ is connected, every added nonloop edge lies on a cycle
through $R$. Each bridge of $R$ separates its attachments into two
nonempty sets. Every pairing bypasses a $1+3$ separation; only the
within-shore pairing fails for a $2+2$ separation. All $2+2$
separations agree: edge separations of the bridge tree are compatible,
whereas distinct partitions of four incidences into pairs have all
four intersections nonempty. Thus bridges exclude at most one pairing.

No outside vertex carries three attachments: together with $K$ it
would have one edge to its complement. A vertex carrying two has
degree one in $R$. The pairing creating a loop there is already
excluded by its incident bridge, so loops exclude no further pairing.
\end{proof}

\begin{lemma}[Parallel edges in a smaller graph]\label{lem:small-multigraph}
Every connected bridgeless loopless cubic multigraph of order less
than $|V(G)|$ that has parallel edges has an exact $2$-bisection.
\end{lemma}

\begin{proof}
The triple-edge graph has the opposite-sign bisection. Otherwise
choose a double edge $xy$ with other neighbours $a,b$. They are
distinct, since $a=b$ would make the sole edge leaving $\{a,x,y\}$
a bridge. Delete $x,y$ and add $ab$. The exterior is connected:
a disconnected component would have only one attachment. Every
exterior bridge separates $a$ from $b$ and is bypassed by $ab$.
Thus suppression preserves connectedness, bridgelessness, cubicity
and looplessness.

Lift an admissible colouring without changing charge by giving $x$ the sign
opposite to $a$ and $y$ the opposite sign to $x$. Both copies of
$xy$ and $ax$ are proper. A monochromatic $yb$ replaces a
monochromatic $ab$, so no outside degree increases.

Repeat until the graph is simple or is the triple-edge graph. A simple
terminal graph has an exact $2$-bisection by minimality unless it is
Petersen. For that exception, label Petersen by $0,\ldots,9$, with
outer cycle $0,1,2,3,4$, spokes $i(i+5)$ and inner edges
$(i+5)(5+(i+2\bmod5))$. By edge transitivity we may assume that the
first reversed suppression expands the edge $01$ into
$0x,xy,xy,y1$. On the ten old vertices take the positive set
\[
 \{0,1,3,6,7\},
\]
and give $x$ sign $+1$ and $y$ sign $-1$. Direct inspection of the
edges shows that this is a balanced admissible colouring of the expansion.
All subsequent reversals use the general lift above.
\end{proof}

\subsection{The finite reduction checks}

We need two finite checks: restoration from a Petersen smoothing
and signing transfer across a square with expanded corners. Their
four-terminal bodies are:
\begin{enumerate}
\item $K_0$ is the cycle $p_0p_1p_2p_3p_0$.
\item $K_1$ has vertices $x,y,z,b,d,e$, triangle $xyz$, and the four
 additional edges $yb,bd,de,ez$. Its ordered terminals are
 $(x,b,d,e)$.
\item $K_2$ has triangles $xyz$ and $uvw$, two further vertices
 $b,d$, and edges $yb,zd,vb,wd$. Its ordered terminals are
 $(x,b,u,d)$.
\end{enumerate}
Thus $K_1$ and $K_2$ have six and eight vertices, respectively. They
are obtained from a square by replacing one corner, or two opposite
corners, by triangles. Let
\[
 M_1=\{\{0,1\},\{2,3\}\},\qquad
 M_2=\{\{0,3\},\{1,2\}\}
\]
be the two cyclically adjacent pairings.

For these checks, represent Petersen as the Kneser graph $P$ on
the two-element subsets of $\{0,1,2,3,4\}$, adjacent when disjoint.

\begin{proposition}[Finite reduction obligations]\label{prop:reduction-finite}
The following assertions hold.
\begin{enumerate}
\item[\textup{(R1)}] Delete any two distinct edges of $P$, and list
 their four endpoint incidences in any order $a_0,a_1,a_2,a_3$.
 For each $K\in\{K_0,K_1,K_2\}$, the graph obtained by adding a
 disjoint copy of $K$ and the four edges $a_i p_i$ has an exact
 $2$-bisection.
\item[\textup{(R2)}] Let $K\in\{K_1,K_2\}$ and
 $M\in\{M_1,M_2\}$. Permit the identifications $a_0=a_2$ and
 $a_1=a_3$, either, both, or neither, and no other identifications.
 Any admissible colouring of the smoothed graph extends over $K$ with the
 same charge and with no increase in monochromatic degree at any
 outside vertex.
\end{enumerate}
\end{proposition}

\begin{proof}[Finite verification]
All tests use the same literal criterion. For a graph $F$, including
edge multiplicities when needed, a word $s\in\{-1,1\}^{V(F)}$ is
accepted precisely when
\begin{equation}\label{eq:reduction-sign-test}
 \sum_{v\in V(F)}s_v=0,
 \qquad
 \sum_{vw\in E(F)}\mathbf 1_{s_v=s_w}\leq1
 \quad\hbox{for every }v\in V(F).
\end{equation}
In the second expression the sum is over the edges incident with $v$.

For \textup{(R1)}, enumerate every unordered pair of Petersen edges
and every distinct ordering of its endpoint multiset. Of the
$\binom{15}{2}=105$ edge pairs, $30$ are incident and $75$ disjoint,
so each body has exactly
\[
 30\cdot12+75\cdot24=2160
\]
restorations. This count includes repeated outside endpoints.
For each restoration enumerate words on its ten exterior vertices
and its body, retaining pairs of total charge zero; neither piece
need be balanced. Test every vertex with all four attachments by
\eqref{eq:reduction-sign-test}. All $6480$ restorations have a witness.
The certificate records one positive-vertex mask per body, deleted
edge pair and ordered endpoint list. The checker regenerates the
index, requires each row exactly once, and reconstructs every graph
to verify its mask. This checks coverage without an orbit assumption.

For \textup{(R2)}, let $h_i\in\{-1,1\}$ be the outside signs,
with equal signs at identified vertices, and write $a(i)$ for the
actual outside vertex at incidence $i$. If $j_M(i)$ is the partner
of $i$ in $M$, define
\[
 r_a=\sum_{i:a(i)=a}\mathbf 1_{h_i=h_{j_M(i)}}.
\]
This is the number of monochromatic smoothing edges incident with
$a$, so an input is eligible only when $r_a\leq1$ for every $a$.

Enumerate all balanced words $t$ on $K$. Retain a word exactly when
\begin{align}
 d_{K,t}(v)+
 \sum_{i:p_i=v}\mathbf 1_{t_{p_i}=h_i}&\leq1
 &&(v\in V(K)),\label{eq:reduction-body-capacity}\\
 \sum_{i:a(i)=a}\mathbf 1_{t_{p_i}=h_i}&\leq r_a
 &&(a\text{ an outside vertex}),\label{eq:reduction-outside-capacity}
\end{align}
where $d_{K,t}(v)$ is the monochromatic degree inside $K$.
For each fixed $K$ and $M$, taking neither identification, only
$a_0=a_2$, only $a_1=a_3$, or both gives $16,6,6,2$ eligible
outside words, respectively. Every one of the
$2\cdot2\cdot(16+6+6+2)=120$ inputs has a retained word.
The body has charge zero, and
\eqref{eq:reduction-outside-capacity} uses at most the capacity
released by the removed edges. Both incidences at a repeated
outside vertex share one allowance.
For example, in $K_1$ take $(h_0,h_1,h_2,h_3)=(+,-,+,-)$ and
$M=M_1$, allowing both opposite identifications. Every $r_a$ is zero.
The balanced body word
$(t_x,t_y,t_z,t_b,t_d,t_e)=(-,+,-,+,-,+)$ makes all attachments
proper and has just the two monochromatic edges $xz$ and $yb$.
It therefore satisfies both capacity inequalities.

\textup{(R1)} uses at most $18$ vertices; \textup{(R2)} uses four
boundary signs and at most eight body signs. Neither bounds $|V(G)|$.
The \href{https://github.com/michaeliu4/ban-linial-bisections/releases/tag/v1.2.0}{verification release}
contains every witness and checks it against the restored graph
or \eqref{eq:reduction-body-capacity}--\eqref{eq:reduction-outside-capacity}.
\end{proof}

\subsection{Squares and adjacent triangles in the physical graph}

\begin{lemma}\label{lem:no-squares}
The graph $G$ has no cycle of length four.
\end{lemma}

\begin{proof}
First suppose that a square is induced. Use its cyclic vertex order
as the terminal order of $K_0$. Each of $M_1,M_2$ transfers every
admissible colouring of a smoothing to a balanced signing of the square,
without increasing any outside monochromatic degree. Indeed, if both
smoothing edges are proper, give each square vertex the sign opposite
to its outside neighbour. The vertices paired by either smoothing edge have
opposite signs; thus the square is balanced and admissible, and all
attachments are proper. If precisely one smoothing edge is proper,
use the alternating square signing whose two corresponding vertices
oppose its ends. The other square vertices are free internally, and
any new monochromatic attachment replaces a monochromatic incidence
on the other smoothing edge. If neither smoothing edge is proper,
either alternating square signing works. These statements hold
incidence by incidence, so they remain valid at repeated outside ends.

Before choosing a signing, Lemma~\ref{lem:four-attachments}
selects a connected bridgeless loopless smoothing from $M_1,M_2$,
of order $|V(G)|-4$. Minimality supplies a bisection if it is
simple and not Petersen; Lemma~\ref{lem:small-multigraph} does so
if it has parallel edges. The transfer gives a bisection of $G$.
For a Petersen smoothing, the two added edges are distinct, possibly
incident; \textup{(R1)} bisects the restoration directly.

A square with exactly one chord induces a diamond, namely $K_4$
with one edge deleted. Its two degree-two terminals have distinct
outside neighbours: a common neighbour would give a five-vertex set
with only one edge to the rest of $G$. Delete the diamond and join
these neighbours. As in the proof of
Lemma~\ref{lem:small-multigraph}, the exterior is connected and every
exterior bridge separates the two attachment points. The smaller
smoothing is thus connected, bridgeless, cubic and loopless.

Give each diamond terminal the sign opposite to its outside
neighbour. If the terminal signs agree, give both remaining vertices
the opposite sign; if they differ, give the two remaining vertices
opposite signs. This is an admissible balanced colouring of the diamond with proper
attachments.

Minimality and Lemma~\ref{lem:small-multigraph} again apply unless
the smoothing is Petersen. In that case delete edge $01$ in the rim labelling used above and take positive set
$\{0,1,3,6,7\}$ on the exterior. This is balanced and admissible after
the deletion, and the same diamond construction completes it.

A square with both chords makes $G=K_4$, which has a $2$-bisection.
\end{proof}

\begin{lemma}\label{lem:separate-triangles}
The triangles of $G$ are vertex-disjoint, and no edge joins two of
them.
\end{lemma}

\begin{proof}
Two distinct triangles meeting at a vertex of a cubic graph share an
edge, and their other edges form a square. Two edges between disjoint
triangles likewise give a square. By Lemma~\ref{lem:no-squares},
it remains only to exclude two triangles joined by one edge.

Call the ends of that edge the connectors. Each triangle has two
remaining vertices, its terminals; its pair of terminals will be
called a row. Delete all six vertices and insert two adjacent
vertices $u,v$, each receiving one attachment from each row. There
are two such crossed choices, with the two unordered columns
corresponding to $u$ and $v$.

Write $R$ for the exterior. A repeated endpoint must occur once
in each row, since a repetition within one row gives a square.
Assign its occurrences to different columns to preserve simplicity.
Two repeated endpoints exclude the same crossed choice. If $R$
is connected, choose an allowed assignment. Every bridge of $R$
separates attachments and is bypassed through $u,v$. Each attachment
edge is bypassed through $R$ and another attachment; $uv$ is
bypassed through $R$.

If $R$ is disconnected, it has two components with two attachments
each, with distinct endpoints in each component; a repeated endpoint
would have a bridge as its remaining edge. Choose a crossed assignment
different from the component partition. Each of $u,v$ then meets
both components. The resulting cycle through them bypasses all
attachment edges, all component bridges, and $uv$. Thus either case
gives a simple connected bridgeless graph of order $|V(G)|-4$.

For either crossed choice, a signing transfers as follows. If
$u,v$ have sign $s$, all four attachments are proper. Give the
terminals sign $s$ and connectors sign $-s$. Terminals match their
row-mates and connectors match each other, preserving charge $2s$.

If $u,v$ have opposite signs, start with each terminal carrying its
column's sign. Each row is mixed, and at most one old attachment per
column is monochromatic. If both monochromatic attachments lie in one
row, exchange its terminal signs. Both attachments become proper, so
either choice of opposite connector signs works.

Otherwise give the connectors opposite signs. A connector in a row with
a monochromatic attachment must oppose that terminal, leaving it free
to retain its old match. If both rows impose a requirement, the two
terminals lie in opposite columns, so the requirements agree.
In both cases the charge is zero. No formerly proper attachment becomes
monochromatic, even at a repeated outside endpoint.

Minimality now excludes the configuration unless the comparison
graph is Petersen. For this last case use the rim labelling above
and, by edge transitivity, take $u=0,v=1$. The four attachment
vertices are $4,5$ on the $u$ side and $2,6$ on the $v$ side.
On the eight surviving vertices, the two positive sets
\[
 \{3,4,6,7\},\qquad \{2,4,7,8\}
\]
give two admissible bisections. At $(4,5;2,6)$ their signs are $(+,-;-,+)$ and $(+,-;+,-)$.
For either crossed choice, one of these signings is mixed on
both actual rows. Give each terminal the sign opposite to its
outside neighbour and give the two connectors opposite signs.
Both rows are mixed, all attachments are proper, and this is a
balanced admissible colouring of the six-vertex body. Together with the
chosen exterior signing it contradicts the definition of $G$.
\end{proof}

\subsection{The contracted host}

For a cubic graph $H$ and a vertex set $S$, write $T_S(H)$ for the
graph obtained by replacing every $v\in S$ by a triangle, with its
three old incident edges attached to distinct corners. The old
vertices in $S$ will be called marked vertices of $H$.

\begin{lemma}[Minimal host]\label{lem:host}
There are a simple connected bridgeless cubic graph $H$ of girth at
least five and an independent set $S\subseteq V(H)$ such that
$G=T_S(H)$. The set $S$ may be empty. In the physical graph $G$ there are no
squares, no intersecting or adjacent triangles, no pentagon meeting
a triangle, and no hexagon meeting two triangles.
\end{lemma}

\begin{proof}
Contract each triangle to a marked vertex, deleting its internal
edges. Lemma~\ref{lem:separate-triangles} makes the contractions
disjoint and the marked set independent. Two corners cannot share
an outside neighbour: together with the path through the third
corner it would give a square. Thus $H$ is simple, connected and
cubic. Every surviving edge has an alternate route in $G$; its
projection gives an alternate walk in $H$, proving bridgelessness.

A triangle of $H$ has at most one marked vertex. With none, it
is an uncontracted triangle of $G$; with one, it lifts across an
edge of the inserted triangle to a square. Both are impossible.

Suppose that $H$ has a square. It is induced because $H$ is
triangle-free. An unmarked square is a physical square in $G$.
Otherwise independence of $S$ leaves precisely one marked corner
or two opposite marked corners. The expanded induced body in $G$
is respectively $K_1$ or $K_2$ from
Proposition~\ref{prop:reduction-finite}. Its four terminal owners
occur in the stated cyclic order. Only opposite terminal
incidences can have a common exterior endpoint. Indeed, in $K_2$
consecutive terminals have distance two, so a common endpoint
would give a square. The same holds for the pairs involving the
off-cycle corner $x$ in $K_1$. The other consecutive pairs in
$K_1$ are adjacent; a common endpoint would give a triangle
adjacent to the inserted triangle, contrary to
Lemma~\ref{lem:separate-triangles}. Some opposite identifications
may also be impossible, but allowing all of them only enlarges
the finite input set.

Apply Lemma~\ref{lem:four-attachments} to this physical six- or
eight-vertex body and choose a legal smoothing from $M_1,M_2$.
It has strictly fewer vertices than $G$. Minimality or
Lemma~\ref{lem:small-multigraph} gives it an exact $2$-bisection
unless it is simple Petersen. Assertion~\textup{(R2)} lifts that
bisection, whereas \textup{(R1)} handles a Petersen smoothing
directly. Both conclusions contradict the choice of $G$.
Therefore $H$ has girth at least five.

A simple cycle other than an inserted triangle visits each inserted
triangle in one segment: two visits would require four external spokes. Its projection to
$H$ is therefore simple and loses at least one edge per triangle
visited. Girth at least five in $H$ excludes a physical pentagon meeting
a triangle and a hexagon meeting two. The other restrictions are
Lemmas~\ref{lem:no-squares} and~\ref{lem:separate-triangles}.
\end{proof}

The proof now returns to $G$ and uses the short-cycle restrictions
of Lemma~\ref{lem:host}. The additional calculation for Petersen
hosts is given in Appendix~\ref{sec:checks}.

%% file: sections/fork.tex
\section{Polar descent and linked stars}\label{sec:fork}

Let $G$ be a finite simple connected bridgeless cubic graph,
square-free, different from Petersen, and without an admissible
balanced colouring. No minimum-order assumption is used below;
Lemma~\ref{lem:host} supplies square-freeness for a smallest
counterexample. Triangles are allowed. We construct two linked stars
in an admissible colouring of charge $-2$, starting from one star
whose fixed exterior admits phases of opposite charge.

A vertex with no like-coloured neighbour is \emph{free}; one with
exactly one is \emph{matched}, or \emph{saturated}, and that neighbour
is its \emph{mate}. In an admissible colouring these are the only
possibilities. The terms also apply within a specified induced
subgraph. An edge joining opposite signs is \emph{proper}.
A \emph{raw} colouring is any sign assignment, before admissibility
is imposed. By \eqref{eq:flip}, flipping a vertex with $k$
like-coloured neighbours changes cost by $3-2k$.

\subsection{The least mixed raw colouring}

We use the descending flips of Hao, Luo and M\'a\v{c}ajov\'a
\cite[Sections~2--3]{hlm}. Orient each edge of the colouring cube
toward lower cost; cubicity
makes the direction strict. A vertex is \emph{eligible} for descent
when it has at least two like-coloured neighbours. The sinks are
exactly the admissible colourings, none of charge zero. A raw
colouring is \emph{mixed} if it descends to sinks of both charge
signs. Along a directed edge, every sink reachable from the lower end
is reachable from the higher end. If no colouring were mixed, the sign
of a reachable sink would therefore be constant on the connected cube.
Complementary sinks have opposite signs. Set
\begin{equation}\label{eq:least-mixed-cost}
 m=\min\{c(\sigma):\sigma\text{ is mixed}\}.
\end{equation}
\phantomsection\label{obs:raw-walk-barrier}
\emph{Raw-walk barrier.} Each colouring of cost below $m$ has a unique
sink side. Adjacent colourings in this sublevel have the same side.
Thus a raw walk whose every colouring has cost less than $m$ cannot
join opposite-charge sinks, even through inadmissible colourings.

\begin{lemma}[The least fork]\label{lem:least-fork}
There is an induced star with centre $C$ and arms $A,B,D$ whose exterior
$E=G-\{C,A,B,D\}$ has an admissible balanced colouring with $e=m-5$
equal-colour edges. Each arm has two exterior neighbours of opposite
signs. These six vertices are distinct and free in $E$.
For each $s\in\{+1,-1\}$, giving all arms sign $s$ and $C$ sign
$-s$ produces an admissible sink of charge $2s$ and cost $m-2$.
\end{lemma}

\begin{proof}
Choose a mixed colouring of cost $m$. Each first descending move
has just one sink side, and both sides occur. Call first moves
\emph{opposed} when their sides differ. They must occur at adjacent
same-sign vertices of equal-colour degrees $(2,2)$. Indeed,
nonadjacent flips commute, as do adjacent opposite-sign flips
and adjacent same-sign flips of degrees $(3,3)$. For $(3,2)$,
flip the degree-two vertex, the other vertex, then the first back;
all three moves descend, joining the two first successors.
In each case a common descendant would supply a sink reachable
from both successors, making one mixed below $m$.
Reversing an opposed $(2,2)$ pair together preserves cost and
exchanges its two descending successors, giving another mixed
colouring of cost $m$.

Partition the eligible vertices by their successor's side.
Every cross pair is opposed, so all eligible vertices have one
sign, say positive, and equal-colour degree two. Every vertex in either part is adjacent to every vertex of the other.
Thus the two part sizes are $(1,1)$, $(1,2)$, or $(2,2)$, up to order.
The first case gives a four-vertex path. With three eligible vertices, the outer two either meet or have distinct leaf neighbours,
giving a triangle or a five-vertex path; a common leaf would be a
fourth eligible vertex. Four eligible vertices use both
like-coloured incidences in a square. All other monochromatic
components have order at most two.

To distinguish these possibilities we use the terminal-size bound of
Hao, Luo and M\'a\v{c}ajov\'a \cite[Lemma~3.1]{hlm}. Let $r_+,r_-$ be the minimum
numbers of edges whose deletion makes the two colour classes
matchings. Thus $r_\pm=e_\pm-\nu_\pm$, where $e_\pm,\nu_\pm$
are the induced edge counts and matching numbers. If $n_+$ is the
number of positive vertices, every descending sink has positive
class size in
\begin{equation}\label{eq:terminal-interval}
 [n_+-r_+,\ n_++r_-].
\end{equation}
A positive eligible flip removes at least two positive edges and
reduces the positive matching number by at most one, so $r_+$ falls
by at least one. It creates at most one negative edge, so $r_-$
rises by at most one. Thus the interval contracts. The negative
case is symmetric; at a sink both deletion numbers vanish.

The four-path has width one, insufficient for terminal class sizes
on both sides of $|V(G)|/2$. Each other possibility gives $[n_+-2,n_+]$.
Thus $n_+=|V(G)|/2+1$, with both endpoints attained. A square is
excluded physically. For a triangle, every negative exterior
neighbour must be matched: otherwise flipping the adjacent triangle
vertex gives a balanced admissible colouring. Reverse an opposed
pair on the triangle. If their exterior neighbours coincide, that
vertex now has equal-colour degree three, contrary to the least-state
classification. If distinct, the reversed pair and those neighbours
are four eligible vertices, forcing a physical square.

We have a positive path $x-a-b-c-y$. Let $a',c',z$ be the negative
exits at $a,c,b$. The moves at $a,c$ commute and have the same side,
so each is opposed to the central move. Flipping $b$ balances the
colouring and clears all positive defects. It must create a defect
at $z$, which therefore has a negative mate $z'$ and a further
positive neighbour $d$. Neither $a'$ nor $c'$ can equal $z$:
reversing the corresponding opposed pair would give $z$ equal-colour
degree three. Thus $d$ is neither $a$ nor $c$.

Reverse the opposed pair $a,b$.
The new colouring is again least mixed. Its negative path
$a'-a-b-z-z'$ has five distinct vertices: $a'=z'$ would give
the square $a-a'-z-b-a$. If $a'$ had been matched, it would now
be a fourth eligible vertex, contrary to the classification. Thus
$a'$ was free; reversing $b,c$ proves the same for $c'$.

This proves that either side exit of every least mixed five-path
is free. Apply it to $z$ in the reversed path: its exit $d$ is
free there. Neither changed vertex touches $d$: an edge to $b$
would give $b$ a third positive neighbour, and an edge to $a$
would give a square through $b,z$. Thus $d$ was free originally.

Delete the star $(C;A,B,D)=(b;a,c,z)$ of Figure~\ref{fig:fork}.
The contacts $x,y,z'$ lose their matches; $a',c',d$ were already
free. Each row is mixed, and contacts in different rows are distinct
by square-freeness. The deleted charge is $2$, equal to the total
charge, and five equalities disappear: three boundary and two
centre--arm edges. Thus the exterior is balanced of cost $e=m-5$.
Either uniform-arm phase restores three equalities and is admissible.

\end{proof}

\smallskip
\noindent\textbf{Definition (least fork).}
With $m$ fixed by \eqref{eq:least-mixed-cost}, a \emph{least fork}
is a pair $(Y,\sigma_E)$ in which $Y=\{C,A,B,D\}$ is an induced
claw and $\sigma_E$ is an admissible colouring of $E=G-Y$ of
charge zero and cost $m-5$. Its six arm neighbours, called
\emph{pins}, must be distinct and free in $E$, with opposite
signs at each arm.

The two pins of an arm form a \emph{row}, and one is the
\emph{sibling} of the other. For $s=\pm1$, the \emph{phase}
$\sigma_s$ extends $\sigma_E$ by assigning $s$ to all arms
and $-s$ to $C$; either is also called a \emph{native phase}.
Both phases are admissible, with
\[
 Q(\sigma_s)=2s,\qquad c(\sigma_s)=m-2.
\]

The sixteen star assignments form a forward-closed cube. No exterior
vertex becomes eligible; an arm is eligible exactly when it agrees
with the centre, and the centre exactly when at least two arms agree. Exactly
two agreeing arms give cost $m$ and two-step descents to both native
phases. Every reconstructed least fork therefore retains cutoff $m$.

\input{figures/fork}

A pin is \emph{active} if it has a matched neighbour in $E$, and
\emph{passive} otherwise. A vertex free in $E$ need not be physically
free: a native phase matches one pin of each row to its arm.

\Needspace{9\baselineskip}
\subsection{Raw walks near a pin}

\begin{lemma}\label{lem:fork-raw-walks}
For a least fork as in Lemma~\ref{lem:least-fork}:
\begin{enumerate}
\renewcommand{\labelenumi}{(\roman{enumi})}
\item A proper path starting at a pin cannot have its next two
vertices both matched in $E$.
\item Two adjacent pins in different rows cannot both be active.
\item On a proper three-vertex path of matched vertices in $E$,
the ends must be matched to each other.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), name the path $p-t-v$, with signs $+,-,+$, and let $p$
belong to $A$. The seven changed vertices $C,A,B,D,p,t,v$ have
internal edges $CA,CB,CD,Ap,pt,tv$. Their fixed incidences, by sign,
are
\[
 A:-;\quad B:+,-;\quad D:+,-;\quad p:-;
 \quad t:-;\quad v:-,+.
\]
The matched vertices $t,v$ cannot be pins. Their old mates are
fixed, and no other changed-vertex edge is compatible with the
signs, degrees and pin freeness. Begin with $C$ negative and
all arms positive. Flip
\begin{equation}\label{eq:pin-ss-word}
 p,t,B,v,C,D,A,p,t,v.
\end{equation}
The successive relative costs, including the initial cost, are
\[
 0,1,0,1,0,1,0,1,0,1,0.
\]
Only the four star vertices change at the endpoint. This joins
the opposite sinks at ceiling $e+4<m$. Fixed contacts may coincide:
the calculation counts distinct physical edges and is unchanged
by these identifications.

For (ii), let $p^+$ lie on $A$ and $q^-$ on $B$, with $pq\in E(E)$.
Their matched neighbours $t^-,w^+$ have free further proper tips
by (i). They are not adjacent, since $p,t,w,q$ would be a square,
and not mates, since their signs differ. Begin with $C$ positive
and all arms negative. The word
\begin{equation}\label{eq:adjacent-active-word}
 q,w,A,p,C,D,B,t,q,w,p,t
\end{equation}
has relative costs
\[
 0,1,0,1,0,1,0,1,0,1,0,1,0
\]
and again changes only the star at the endpoint. The internal
edges of the changed set are the star edges and $Ap,Bq,pq,pt,qw$.
The fixed incidences are the opposite pins at $A,B$, the mixed
pair at $D$, and a mate and proper tip at each of $t,w$.
These data give every entry by \eqref{eq:flip}.

For (iii), suppose the path is $t-v-r$ without the end match.
Its three old matching edges are distinct and leave the path;
none of the three vertices is a pin. Flipping successive prefixes
has exterior costs at most $e+1,e,e-1$. Perform these flips in one
uniform-arm phase, then flip two arms, the centre, and the last arm.
The centre--arm costs are $0,1,2,1,0$ along these four moves;
the three boundary equalities remain fixed. Undo the exterior walk.
The resulting walk has ceiling $e+4$ and opposite sinks as endpoints,
again impossible.
\end{proof}

\subsection{Good centres and the linked seed}

\begin{definition}\label{def:good-centre}
In an admissible colouring, a \emph{good centre} of sign $s$ is a
free vertex $C$ whose three neighbours have sign $-s$, are matched,
and each have a physically free proper neighbour other than $C$.
These neighbours of $C$ are its \emph{arms}; their indicated other
proper neighbours are its \emph{free tips}. Its \emph{star} consists
of the centre and arms. Two distinct good centres of the same sign
are \emph{linked} if they share an arm or an equal-colour edge joins
an arm of one to an arm of the other.
\end{definition}

A uniform-arm phase of a least fork has a good centre, whose free
tips are the pins of the centre's sign. We first dispose of a
possible triangle among the arms of a newly found centre.

\begin{lemma}[Mated arms]\label{lem:folded-good}
In an admissible colouring of charge $-2s$, a good centre of sign
$s$ cannot have two arms matched to each other.
\end{lemma}

\begin{proof}
Let $t_1,t_2$ be the mated arms and $t_3$ the remaining arm.
Flip $C,t_1,t_3$. The old sign sum is $-s$, so the new charge
is zero. The centre now agrees only with $t_2$, which has lost
its old match. Each switched arm gains exactly one equality at
its free tip, and the old external mate of $t_3$ is released.
The two receiving tips are distinct by square-freeness. The
resulting colouring is admissible, contrary to our assumption.
\end{proof}

The least-fork construction guarantees one good centre. We need a
linked pair so that the later maximum linked component has at least
two centres. The shared arms or matching links will let us control
its exterior and obtain the final recolouring.

\begin{lemma}[Two linked centres]\label{lem:seed}
There is an admissible colouring of charge $-2$ and cost $m-2$
containing two linked good positive centres. Deleting either
star gives a least fork as in Lemma~\ref{lem:least-fork}.
\end{lemma}

\begin{proof}
Fix a least fork with exterior $E$ and $e=m-5$ matching edges.
The following cases give a bisection, Petersen, or a linked pair
in one native phase. An edge from an arm to a pin is a \emph{seam}.
An unchanged vertex that gains a monochromatic edge in a flip is a
\emph{receiver}, or \emph{recipient}. If it is a pin, we protect it by
making its seam proper, so that the seam adds no second equality.
For a pin with one specified exterior neighbour, its \emph{spare}
is its other exterior neighbour; for a path in $E$, spare neighbours
are exterior neighbours off the path.

Two star assignments recur. Giving all three arms sign $s$ and the
centre sign $-s$ contributes charge $2s$. Giving $C$ and one arm $A$
sign $s$, and the other two arms sign $-s$, contributes charge zero.
In the latter assignment $CA$ is the only internal monochromatic
edge, so both seams at $A$ must be proper. We check the changed pin
signs and these seam conditions in each use.

\emph{An active pin.}
Let $p$ have sign $s$ and belong to $A$. Each matched $E$-neighbour
$t$ has a free further proper tip $f$ by
Lemma~\ref{lem:fork-raw-walks}(i). Its sign is $s$; it may be a pin.
If $p$ has two matched neighbours $t_1,t_2$ that are not mates,
choose the native phase $C=s$, arms $-s$. Then $p$ has matched
neighbours $A,t_1,t_2$ with physically free
proper tips $C,f_1,f_2$. A pin $f_i$ stays free because its arm
has sign $-s$. Thus $p$ and $C$ share arm $A$, whose mate is a
pin, distinct from the internally matched $t_i$.

If $t_1,t_2$ are mates, flip $p,t_1$ in $E$, preserving charge.
The old match becomes $pt_2$ and $t_1f_1$. Assign $C=A=s$,
$B=D=-s$. Both $A$-pins now have sign $-s$, so $p$ has a proper
seam. A pin $f_1$ has old sign $s$ and belongs to another row,
whose arm is $-s$. The resulting colouring is admissible and balanced.

With one matched neighbour $t$, let $z$ be the free spare of $p$,
of sign $-s$. Flip $p,t$: the old match of $t$ disappears and the
new matches $pz,tf$ have opposite-sign receivers. The assignment
$C=A=s$, $B=D=-s$ balances admissibly if $z$ is a nonpin or the
sibling of $p$. In the sibling case both saturated $A$-pins have
proper seams; a pin $f$ is protected on another row.

The remaining case has $z$ on a different row. It is passive
by Lemma~\ref{lem:fork-raw-walks}(ii). In the phase $C=s$, arms
$-s$, the neighbours $A,z,t$ of $p$ are matched and their proper tips of sign $s$ are physically free,
even if pins. The mate of $z$ is its other row's arm, while $t$
is internally matched. Thus $p$ is a good centre sharing $A$ with $C$.

\emph{Edges between passive pins.}
We may assume all pins are passive. Suppose a positive pin $p$
on $A$ is adjacent to a negative pin $q$ on a different arm $B$.
Flip $p,q$ and assign $A=+$, $B=-$. The spare neighbour of each
flipped pin is free and receives its only possible new equality.
If a receiver lies on $A$ or $B$, its seam is proper. Give the
third arm $D$ the sign opposite its one possible saturated pin,
and set $C=-D$. This is a balanced admissible completion unless
both spare receivers are the two pins of $D$.

If every cross-row edge fails, both neighbours of each endpoint
are cross-row pins. Its pin component is a cycle with row sequence
$A,B,D,A,B,D,\ldots$ and alternating signs. Its length is even
and divisible by three, hence six. Opposite positions have the
same row. The cycle and star use every pin incidence, so
connectedness makes $G$ Petersen. Thus every surviving
pin--pin edge joins siblings.

\emph{A proper exterior.}
Suppose $e=0$. There is a path in $E$ between pins of different
rows. Otherwise, the exterior components touching any one row,
together with its arm, attach to the rest only through that arm's
centre edge, a bridge. Choose such a path of minimum length.
Its internal vertices are not pins, since an internal pin shortens
a path between different rows. Length one was just handled.
At length at least two, flip the path. A new equality occurs only
at a spare neighbour of a path vertex. No receiver gets two:
consecutive path vertices have opposite signs, separation two
would give a square, and a larger separation would shorten
the chosen path.

An extra pin touching the path is a sibling at an endpoint,
except possibly a third-row pin at the middle of a length-two
path. Indeed, an interior contact gives a shorter route to
an endpoint of another row. If it is of the same row as that
endpoint, its opposite sign excludes the only unshortened
possibility, a contact one step from that endpoint. A third-row
pin touching the middle of a length-two path has the same sign
$s$ as both endpoints. In the phase with arms $s$, the middle
is a good centre of sign $-s$: its three pin neighbours match
the three different old arms, and their further proper neighbours
remain physically free. It links to $C$ through those matches.

Without this exception the path flip gives a bisection. If the
endpoints have sign $s$, the old path sum is $s$; take arms $s$
and centre $-s$ to compensate exterior charge $-2s$. For
opposite endpoints the path sum is zero; assign each endpoint
arm its pin's old sign, and the remaining arm and centre opposite
signs. Both endpoint rows are polarized. Any receiving sibling
has a proper seam, and other rows remain mixed, so these
completions are admissible.

\emph{Nearest exterior matching edges.}
Now let $e>0$. Keep the labelled star and signed pins fixed.
Minimize the distance $d$ from a pin to a matched vertex over
admissible balanced exterior colourings with $e$ matches and the
same internally free signed pins. This finite family contains the
original exterior. Every member remains a least fork: exterior
charge zero, cost $e=m-5$, and six distinct free mixed pins. Its
native cost remains $e+3=m-2$, and its least mixed star cost is
$e+5=m$.

The active-pin and pin-edge arguments apply to this minimizing
member: they require only these least-fork hypotheses and the fixed
graph assumptions. Unless they give a bisection, Petersen, or a
linked pair, all its pins are passive and every pin--pin edge joins
siblings. Thus $d\geq2$. Choose a shortest path
\[
 p=v_0,v_1,\ldots,v_{d-1}=u,t,
 \qquad \sigma(p)=s.
\]
Before $t$ all vertices are free, the edges are proper, and
no internal vertex is a pin.

Every matched neighbour of $u$ has a free further proper neighbour.
Otherwise let $t,v$ be successive matched vertices beyond $u$, and
$r$ the other proper neighbour of $v$. If $r$ is matched, it is
mated to $t$ by Lemma~\ref{lem:fork-raw-walks}(iii). Flip $t,v$.
Their distinct old matches become $tu,vr$; a matched $r$ loses
its old mate before accepting $v$. The receivers $u,r$ have
opposite signs and are nonpins: $u$ is internal on the shortest
path, and a pin $r$ would give distance one. Pin signs and internal
freeness, charge and cost are preserved, but $u$ is now matched at
distance $d-1$, a contradiction. The free far tips are nonpins,
since they neighbour matched vertices.

\emph{One matched neighbour at $u$.}
Let it be $t$. Except for an initial contact treated below, flip
the path through $t$. Its old match disappears; its far tip is
free, as are all other spare receivers by nearestness. A receiver
cannot gain two equalities: the two path vertices would have the
same sign, separation two gives a square, and larger separation
shortens the geodesic.

An unchanged pin can contact the path only at $v_0$ or $v_1$;
a later contact shortens the distance to $t$. At $v_0$ it must be
$p$'s sibling. If no extra pin touches $v_1$, the old path sum is
$s$ for even $d$ and zero for odd $d$. In the first case use arms
$s$, centre $-s$; in the second use $C=A=s$, other arms $-s$,
where $A$ owns $p$. Both choices balance the charge and protect
the polarized starting row, including any receiving sibling.

If another pin $h$ touches $v_1$, it has sign $s$ and belongs
to another row. For $d\geq3$, flip $p,v_1,h$, of old sum $s$,
and use uniform arms $s$. The spares at $p,h$ have sign $-s$,
are distinct by square-freeness, and, if pins, are siblings with
proper seams. The remaining receiver $v_2$ has sign $s$ and is
a free nonpin by nearestness. This gives a bisection.
For $d=2$, the native phase with arms $s$ makes $v_1$ a good
centre of sign $-s$, with arms $p,h,t$. Their proper tips are
physically free: old $-s$ pins stay free, and $t$'s far tip is a
free nonpin. The old matches of $p,h$ link $v_1$ to $C$.

\emph{Two matched neighbours at $u$.}
Write them as $t_1,t_2$. If they are not mates and $d\geq3$,
flip $u,t_1,t_2$. Their old sum is $-\sigma(u)$, so uniform
arms of sign $-\sigma(u)$ compensate exterior charge $2\sigma(u)$.
The receivers are three nonpins: the predecessor of $u$ and the
two far tips. The tips are distinct by square-freeness and opposite
in sign to the predecessor. Thus the switch balances admissibly.
For $d=2$, the native phase with arms $s$ makes $u$ a good centre
of sign $-s$ with arms $p,t_1,t_2$. The other proper neighbour of
$p$ is free by passivity, and stays physically free even if a
sibling pin; the far tips are free nonpins. The old match of $p$
links $u$ to $C$.

If $t_1,t_2$ are mates and $d=2$, the same phase gives a good
centre with mated arms, contradicting Lemma~\ref{lem:folded-good}.
For $d\geq3$, flip the path through $t_1$ alone. The omitted
$t_2$ loses its mate and accepts only $u$. Its other proper
neighbour cannot lie earlier on the path, since that would shorten
the distance to matched $t_2$. The other receivers and initial
contacts are as above; if another pin $h$ touches $v_1$, use the
short triple $p,v_1,h$ instead. This exhausts the cases.

Every surviving case gives two linked good centres of the same
minority sign in one native sink. Complementing all signs if
necessary makes them positive, at charge $-2$ and cost $m-2$.
By Lemma~\ref{lem:folded-good}, no two arms of either centre are
mates. Deleting its star removes three matches and charge $-2$,
leaving exterior charge zero and cost $m-5$. Each arm has a
negative old mate and a positive free tip. The old mates are
distinct by uniqueness of the matching; shared positive tips
would give a square through the centre. All six contacts are
therefore distinct and free after deletion, proving that either
star reconstructs a least fork.
\end{proof}

\subsection{The global maximum and its preservation}

Call an admissible colouring \emph{qualifying} if it has charge
$-2$, cost $m-2$, and at least one good positive centre. In each
qualifying colouring, form the graph on all good positive centres,
joining the linked pairs of Definition~\ref{def:good-centre}.
Choose a full connected component $K$ of maximum order over
\emph{all} qualifying colourings, and write
\begin{equation}\label{eq:maximum-centres}
 x=|K|\geq2,\qquad
 U=K\cup\bigcup_{C\in K}N_G(C),\qquad F=G-U.
\end{equation}
Lemma~\ref{lem:seed} gives $x\geq2$. A maximizing pair
$(\sigma,K)$ is a \emph{qualifying maximum marking}; the maximum
ranges over all qualifying colourings, not only the native phases
used to obtain the seed.

\begin{lemma}[Rerooting and preservation]\label{lem:maximum-preservation}
Every good positive centre in a qualifying colouring reconstructs a
least fork of cost $m$. Keep the labelled body $U$ and its signs
fixed. Suppose its exterior is changed to an admissible colouring
with the same exterior charge and number of matching edges, while
every physical boundary vertex retains its sign and stays free
in $F$. Then the whole colouring is qualifying, all centres of
$K$ remain good, and all their old links survive. A new centre
joining their full linked component contradicts the choice of $x$.
\end{lemma}

\begin{proof}
Deleting a good positive star removes charge $-2$, leaving
exterior charge zero. Lemma~\ref{lem:folded-good} excludes mated
arms, so the distinct free mixed pins and exterior cost $m-5$
follow exactly as at the end of Lemma~\ref{lem:seed}. The sign
restriction is essential: a negative star in a colouring of charge
$-2$ would leave exterior charge $-4$. Complementation gives the
corresponding rerooting statement for negative centres at total
charge $+2$.

Each arm retains its mate, inside $U$ or at a fixed negative
boundary vertex. Its positive free tip is a centre in $U$ or a
boundary vertex free in $F$. Positive boundary vertices have only
proper incidences to negative arms, even if shared. A negative
boundary vertex has exactly one incidence to $U$, already its
old match; its sign and internal freeness preserve that match.
These are all boundary incidences, since every neighbour of a
centre belongs to $U$.

Body and boundary signs and exterior charge and cost are unchanged.
The new colouring therefore qualifies, with all centres and links
of $K$ intact. Any additional centre in their component would
exceed $x$ in the same optimization family; otherwise that full
component remains $K$.
\end{proof}

When the body changes, a new centre must satisfy the least-fork
conditions in its own exterior: charge zero, cost $m-5$, and six distinct
free pins, opposite in each pair. Lemma~\ref{lem:maximum-preservation}
has a different use: it keeps the old centres and links when we compare
two colourings of the same body. A direct repair needs only an admissible
endpoint of charge zero. A raw walk needs opposite native endpoints and
cost below $m$ throughout.

%% file: figures/fork.tex
\begin{figure}[H]
\centering
\begin{tikzpicture}[x=0.87cm,y=0.87cm,
  vertex/.style={circle,draw,fill=white,inner sep=0pt,minimum size=4.4mm},
  pin/.style={rectangle,draw,fill=white,inner sep=0pt,minimum size=4.4mm},
  every node/.style={font=\small},line width=0.55pt]
\begin{scope}
  \node[pin,label=below:$x$] (x) at (0,1.1) {$+$};
  \node[vertex,label=below:$a$] (a) at (1.1,1.1) {$+$};
  \node[vertex,label=above:$b$] (b) at (2.2,1.1) {$+$};
  \node[vertex,label=below:$c$] (c) at (3.3,1.1) {$+$};
  \node[pin,label=below:$y$] (y) at (4.4,1.1) {$+$};
  \node[pin,label=left:$a'$] (A) at (1.1,2.2) {$-$};
  \node[pin,label=left:$c'$] (Cp) at (3.3,2.2) {$-$};
  \node[vertex,label=right:$z$] (z) at (2.2,-0.15) {$-$};
  \node[pin,label=below:$z'$] (m) at (1.1,-1.2) {$-$};
  \node[pin,label=below:$d$] (D) at (3.3,-1.2) {$+$};
  \draw (x)--(a)--(b)--(c)--(y) (a)--(A) (c)--(Cp)
        (b)--(z)--(m) (z)--(D);
  \draw[line width=1.5pt] (x)--(a)--(b)--(c)--(y) (z)--(m);
  \node at (2.2,3.15) {Least mixed state};
  \node at (2.2,-2.85) {$\text{cost}=e+5,\quad \text{charge}=+2$};
\end{scope}
\draw[->,line width=0.8pt] (5.1,0.55)--(6.3,0.55);
\node[align=center,font=\scriptsize] at (5.7,1.45) {two\\descending\\flips};
\begin{scope}[xshift=6.3cm]
  \node[vertex,minimum size=6mm,label=left:$b$] (b2) at (0,0.3) {$-s$};
  \node[vertex,label=above:$a$] (a2) at (1.4,1.85) {$s$};
  \node[vertex,label=above:$c$] (c2) at (1.4,0.3) {$s$};
  \node[vertex,label=below:$z$] (z2) at (1.4,-1.25) {$s$};
  \node[pin,label=right:$x$] (x2) at (3,2.3) {$+$};
  \node[pin,label=right:$a'$] (A2) at (3,1.4) {$-$};
  \node[pin,label=right:$y$] (y2) at (3,0.75) {$+$};
  \node[pin,label=right:$c'$] (C2) at (3,-0.15) {$-$};
  \node[pin,label=right:$d$] (D2) at (3,-0.8) {$+$};
  \node[pin,label=right:$z'$] (m2) at (3,-1.7) {$-$};
  \draw (b2)--(a2) (b2)--(c2) (b2)--(z2)
        (a2)--(x2) (a2)--(A2) (c2)--(y2) (c2)--(C2)
        (z2)--(D2) (z2)--(m2);
  \node at (1.7,3.15) {Uniform phase, $s\in\{+1,-1\}$};
  \node[font=\scriptsize] at (1.7,-2.15) {$(C;A,B,D)=(b;a,c,z)$};
  \node at (1.7,-2.85) {$\text{cost}=e+3,\quad \text{charge}=2s$};
\end{scope}
\end{tikzpicture}
\caption{The least mixed state and its uniform-arm phases. Circles are
star vertices; squares are the six external pins, paired as $(x,a')$,
$(y,c')$, $(d,z')$. The five bold edges on the left are equal-colour
edges. On the right all edges are thin because the three
matching seams depend on $s$. Flipping $b,z$ gives $s=+1$; flipping
$a,c$ gives $s=-1$. Deleting the star leaves a balanced exterior with
$e$ monochromatic edges, in which all six pins are free. Other exterior
edges are omitted.}
\label{fig:fork}
\end{figure}

%% file: sections/contacts.tex
\section{Contacts of a linked component}\label{sec:contacts}

We show that every exterior vertex touching a largest linked component
is free after the body is deleted, as are all its neighbours in the
exterior. The final recolouring can then reach the body along a path
whose first vertices are free.

Keep the hypotheses of Section~\ref{sec:fork}: $G$ is finite, simple,
connected, bridgeless, cubic, square-free, different from Petersen,
and has no $2$-bisection. Assume also that no triangle meets a pentagon.
No minimum-order assumption is used; Lemma~\ref{lem:host} supplies
these restrictions for a smallest counterexample. All vertices and
edges below are physical, before contraction. Keep $Q,c,m$ for the
charge, monochromatic-edge count and least mixed raw level.
The \emph{mate} of a saturated vertex is its monochromatic neighbour.

Among admissible colourings with $Q=-2$ and $c=m-2$, choose a
largest full linked component $K$ of good \emph{positive} centres.
By Lemma~\ref{lem:seed}, $x=|K|\geq2$. Let $U$ consist of its centres
and their negative arms, and put $F=G-U$. A \emph{port} is a vertex of
$F$ adjacent to $U$; its edges to $U$ are its \emph{seams}, possibly
more than one. For a good positive centre $C$, deleting its star
gives a least fork with exterior $E_C$: $Q(E_C)=0$,
$c(E_C)=m-5$, and two free, oppositely signed ports at each arm.

Which exterior we use matters. A vertex is \emph{physically free}
if it has no mate in $G$. It is free in $E_C$ if it has no mate after
deleting the star at $C$, and free in $F$ if it has no mate after
deleting the whole component body $U$. For example, a vertex matched
to an arm can be free after that arm is deleted.
A port is \emph{active} if it has a saturated neighbour in the specified
exterior, and \emph{passive} otherwise. Its \emph{activity} is the number
of such neighbours. For a single star the ports are the six pins.

\subsection{Short paths at a least fork}

The next two lemmas use raw walks between admissible opposite sinks;
intermediate colourings need not be admissible.

\begin{lemma}[Pin-free excursions]\label{lem:pinfree-sss}
Let $E$ be the balanced exterior of a least fork.  A pin-free proper
three-vertex path of saturated vertices in $E$ has its end vertices
mated.  A pin-free proper path with status sequence $SS F SS$ is
impossible if no two vertices of the path are old mates.  Here $S$
means saturated and $F$ means free in $E$.
\end{lemma}

\begin{proof}
Put $c_E=c(E)=m-5$.  Suppose a pin-free exterior walk, changing one
vertex at a time, has excess cost at most one and ends with cost at
most $c_E-1$.  Follow this walk with the claw in one uniform-arm
phase, change the claw by flipping two arms, the centre, and the last
arm, and reverse the exterior walk.  The claw contributes three seam
equalities throughout; its internal contribution during the four
claw flips is $0,1,2,1,0$.  The resulting raw walk joins the two
opposite sinks below level $c_E+5=m$, contradicting the
\hyperref[obs:raw-walk-barrier]{raw-walk barrier} following
\eqref{eq:least-mixed-cost}.

To construct such an excursion, delete the old matching from $E$.
A proper simple path avoiding the pins has proper degree two at an
$S$ vertex and three at an $F$ vertex.  For a prefix containing $a$
saturated and $b$ free vertices, its proper edge boundary has size
at most $2+b$.  If the path has no internal old mate, flipping this
prefix removes $a$ distinct old equalities, so its excess is at most
$2+b-a$.  The successive bounds for $SSS$ are $1,0,-1$, and those
for $SSFSS$ are $1,0,1,0,-1$.  Proper chords only decrease these
bounds.  On an $SSS$ path the only possible internal old mate is the
edge between its ends.  This proves both assertions.
\end{proof}

\begin{lemma}[The boundary cutoff]\label{lem:pin-ss}
In the balanced exterior of a least fork, no proper path $p,t,u$
starts at a free port $p$ and continues through two saturated vertices.
Consequently the far proper neighbour of a saturated neighbour of a
port is free, although it may itself be a port.
\end{lemma}

\begin{proof}
Lemma~\ref{lem:fork-raw-walks}(i) gives the first assertion. The
second follows by applying it to $p,t$ and the other proper
neighbour of $t$.
\end{proof}

In the next two repairs, freedom and saturation refer to the
balanced exterior of a single least fork.

\phantomsection\label{repair:folded-boundary}
\emph{Folded boundary repair.}
Let a port $p$ of old sign $s$ on row $A$ have mated saturated
neighbours $t_1,t_2$. Flip $p,t_1$. The match $t_1t_2$ disappears;
$t_2$ acquires $p$, and $t_1$ acquires its free far tip $f$.
The recipients $t_2,f$ have opposite old signs, so are distinct.

Give the centre and $A$ sign $s$ and the other arms sign $-s$.
Both seams on the now uniform $-s$ row $A$ are proper. If $f$ is
a port, then $f\ne p$ by simplicity and its sign $s$ places it
on another row; its seam is also proper. The exterior and cap
are balanced, giving a $2$-bisection.

\phantomsection\label{repair:one-active}
\emph{One-active repair.}
The same cap works if $p$ has one saturated neighbour $t$ and
a free spare $z$ that is a nonport or its row-$A$ sibling.
Flip $p,t$. The recipients $z$ and the free far tip of $t$ have
opposite old signs. In the sibling case, the polarized row makes
its seam proper despite its new exterior equality. Only a free
spare on a different row remains.

\begin{lemma}[Opposite activity on distinct rows]\label{lem:opposite-activity}
Two adjacent ports on different rows cannot both be one-active.
Moreover, opposite-sign ports on different rows cannot have activities
$(1,2)$ or $(2,2)$ in a least fork without yielding a
$2$-bisection.
\end{lemma}

\begin{proof}
Lemma~\ref{lem:fork-raw-walks}(ii) already excludes the adjacent
case, even if either pin has two saturated neighbours.

Now let $p^+$ on $A$ be one-active and $n^-$ on $J$ two-active.
The one-active repair leaves only a spare $q^-$ on the third row
$B$.  It is not $n$, since a neighbour of the free $p$ cannot have
two saturated neighbours.  The adjacent case makes $q$ passive.
Let $t^-$ be the saturated neighbour of $p$, and let $y^+,z^+$
be those of $n$.  The preliminary folded repair excludes $yz$ as
an old matching edge; Lemma~\ref{lem:pin-ss} excludes $ty,tz$.
The complete switchable edge list in order
$(C,A,B,J,p,q,t,n,y,z)$ is
\[
 CA,CB,CJ,Ap,Bq,pq,pt,Jn,ny,nz,
\]
with fixed incidences
\[
 A:-,\ B:+,\ J:+,\ q:+,\ t:-,+,\ y:+,-,\ z:+,-.
\]
From the positive-arm phase flip
\[
 p,t,B,q,C,J,n,y,A,z,p,q,t,y,n,z.
\]
The local costs are
\[
 6,7,6,7,6,7,6,7,6,7,6,7,6,5,6,7,6.
\]
It has relative ceiling one and opposite sink endpoints, which is
impossible.  The signs may be complemented.

For the $(2,2)$ case denote the positive and negative ports on row
$i$ by $p_i,n_i$.  A two-active port and its two midpoints form a
three-vertex star.  The two far tips are free and distinct, by
Lemma~\ref{lem:pin-ss} and square-freeness; its two midpoints are
not mates by the folded repair.  For opposite stars, midpoint signs
and far-tip signs are opposite, so there are no cross-star mate or
recipient collisions.  Flip both stars at $p_i,n_j$, where $i\ne j$.
Four old matches are replaced by four far-tip matches, and both
charge and exterior cost are preserved.

Rows $i,j$ are polarized oppositely. A far tip on either selected
row is protected by its proper seam. A balanced completion fails
exactly when both ports on the third row $k$ receive equalities, forcing
proper links $p_i$--$p_k$ and $n_j$--$n_k$, each through one
saturated midpoint.

Failure at $(p_1,n_2)$ forces $p_1$--$p_3$ and $n_2$--$n_3$;
the $(1,2)$ exclusion makes $p_3,n_3$ two-active. Failure at
$(p_1,n_3)$ and $(p_3,n_2)$ then forces $p_1$--$p_2$ and
$n_2$--$n_1$, again reaching two-active ports. Finally $(p_2,n_1)$
forces $p_2$--$p_3$ and $n_1$--$n_3$.

Each sign therefore forms a proper six-cycle alternating ports
and saturated midpoints. Denote the negative midpoints by
$u_{12},u_{23},u_{31}$ and the positive ones by $v_{12},v_{23},v_{31}$.
Within a ring, every pair shares a port, so a matching edge would
be a repaired fold. Opposite rings have opposite midpoint signs.
The six mates are thus distinct external vertices, free after
deleting the sixteen sites below; all other patch degrees are fixed.

In the order
\[
 C,A_1,A_2,A_3,p_1,p_2,p_3,n_1,n_2,n_3,
 u_{12},u_{23},u_{31},v_{12},v_{23},v_{31},
\]
assign the word $1000101111110000$, with $1$ meaning positive.
Its only equalities are
\[
 A_2p_2,\quad p_1u_{12},\quad p_3u_{23},\quad
 u_{31}\operatorname{mate}(u_{31}).
\]
Their endpoints are pairwise disjoint.  The word has eight signs
of each kind.  The six ports and six midpoints removed from the
balanced exterior have total charge zero, so this word completes
an exact bisection.  
\end{proof}

\subsection{Repeated contacts and positive passivity}

We first determine repeated ports, then prove positive passivity.

\begin{lemma}[Physical port geometry]\label{lem:port-geometry}
Every negative port of $U$ has exactly one seam, its old matching
edge.  Every positive port is physically free.  If a positive port
has more than one seam, it has exactly two, to private arms $a,b$
at different centres; $ab$ is an old matching edge, and its remaining
neighbour is a physically free nonport.  In particular, such a port
is passive in $F$.
\end{lemma}

\begin{proof}
A negative port meets a negative arm, so admissibility allows
one seam. A positive port is a free proper tip of each arm it meets.
Suppose $p^+$ meets arms $a,b$ owned by $C,D$. Square-freeness
gives $C\ne D$.

If the third neighbour is also an arm, all three neighbours are
matched with free owner centres as further proper tips. If two
are mates, flip $p$, one of that pair and the third arm. Their old
sum is $-1$; the unchanged arm loses its mate and acquires $p$,
and the changed arms acquire distinct free tips. This is a bisection.
Otherwise $p$ is a good centre linked to $K$, contradicting fullness.
Thus the third neighbour $t^-$ lies outside $U$.

If $t$ is physically free and $a,b$ are not mates, flip $p,a,b$.
Their old sum is $-1$; the distinct free recipients are $t,C,D$,
and the old mates release. If $a,b$ are mates, the asserted triangle
remains. Its free negative neighbour $t$ is a nonport, since a
negative port has a matching seam.

Suppose $t$ is matched, with other proper neighbour $r^+$.
Physical freedom of $r$ gives the same good-centre argument at $p$,
so $r$ is matched. Delete the stars at $C$ and $D$ separately.
In each exterior $p$ is a free port and the positive match of $r$
survives: the deleted centre is free and its arms negative.
Lemma~\ref{lem:pin-ss} forces the mate of $t$ into both deleted
stars. Call it $a_0$. It is their unique shared arm by square-freeness,
and differs from $a,b$, whose proper neighbours are fixed.
The edge $ab$ is absent, since its triangle $a,b,p$ would meet
the pentagon $C,a,b,D,a_0,C$.

Let $u^-$ be the other proper neighbour of $r$. If $u$ is free,
flip $p,a,b,t,r$: their old sum is $-1$, with recipients $C,D,u$.
Otherwise let $w^+$ be the other proper neighbour of $u$.
If $w$ is free, flip $t,r,u$, with distinct recipients $p,w$
by square-freeness. This also works if $w$ is the mate of $r$:
it loses $r$ as it acquires $u$.

Otherwise $r,w$ are saturated nonmates whose positive matches
survive either deletion. The vertex $u$ is not a good arm, since
its proper positive neighbours are saturated. If its match survived
either deletion, $r,u,w$ would violate Lemma~\ref{lem:pinfree-sss}.
Its mate must therefore be $a_0$, already matched to $t$, a contradiction.
\end{proof}

\begin{lemma}[Positive passivity]\label{lem:positive-passivity}
Every positive port is passive in $F$, in every qualifying colouring
with a maximum full linked component.
\end{lemma}

\begin{proof}
Lemma~\ref{lem:port-geometry} covers repeated ports. Let $p^+$
be singly incident with an arm $A$ of $C$. Measure all saturation
and activity below in $E_C$. Since $F\subseteq E_C$, excluding
saturated neighbours there proves passivity in $F$.

Deleting the star removes no positive matching edge: $C$ is free
and its arms negative. Thus positive $E_C$-free vertices are physically
free. For each saturated neighbour $t^-$ of $p$,
Lemma~\ref{lem:pin-ss} gives such a free positive far tip $f_t$.

\emph{Two saturated neighbours.}
If they are mates, use the
\hyperref[repair:folded-boundary]{folded boundary repair}.
Otherwise $A$ and both neighbours are matched with physically free
further tips. Neither neighbour can be matched to $A$, since its
match survives in $E_C$. Thus $p$ is a good positive centre sharing
$A$ with $C$, contradicting fullness of $K$.

This includes one neighbour saturated in $F$ and another $z$
matched to a surviving arm of $D\in K\setminus\{C\}$.
Though free in $F$, $z$ is saturated in $E_C$; the same cutoff
makes its far tip physically free.

\emph{One saturated neighbour $t$.}
Its spare $z^-$ is $E_C$-free. If $z$ is a nonport of $E_C$ or
$p$'s sibling, use the \hyperref[repair:one-active]{one-active repair}.
Otherwise $z$ is the negative port on a different row $B$.
Since $p$ is free, $z$ has at most one saturated neighbour;
Lemma~\ref{lem:opposite-activity} excludes one. Its remaining positive
proper neighbour is therefore $E_C$-free and physically free.

In the native colouring $z$ matches $B$, while $t$'s match survives
in $E_C$. Together with $A$, these are three matched neighbours
of $p$ with distinct matches and physically free further tips.
Again $p$ is a good positive centre sharing $A$. With no saturated
neighbour in $E_C$, $p$ is already passive in $F$.
\end{proof}

\subsection{Opposite two-active ports on one row}

For opposite two-active ports on one row we use a ten-vertex tree.
Let $T$ have root $0$, branches $1,2,3$,
and leaves $4,5$ at branch $1$, $6,7$ at branch $2$, and $8,9$
at branch $3$.  The six leaves have
twelve pairwise distinct contacts, all free after deleting $T$, with
one positive and one negative contact at each leaf. Index them by $(\ell,\epsilon)$, where
$\ell\in\{4,\ldots,9\}$ and $\epsilon\in\{-1,1\}$.
The other contact at the same leaf is its \emph{sibling}.

\begin{lemma}[Ten-vertex cap]\label{lem:ten-cap}
Suppose some contact signs are flipped and a specified set of
contacts must have proper seams.  In each of the following cases
there is an admissible colouring of $T$ of the stated charge,
with all required seams proper:
\begin{enumerate}
\item One contact of old sign $s$ is flipped. Each of the two prescribed
charges $0$ and $2s$ can be realized.
\item No contact is flipped, but one contact of sign $s$ is guarded:
charge $2s$.
\item Two contacts at different leaves, of old signs $s,t$, are
flipped: charge $s+t$.
\item Two contacts of the same old sign $s$ are flipped: charge $4s$.
\item Three contacts of the same old sign $s$ are flipped: charge $4s$.
\end{enumerate}
In cases other than (2), guard every flipped contact and its
unchanged sibling.
\end{lemma}

\begin{proof}
For each prescribed boundary and charge, test the $2^{10}=1024$
sign words on $T$.  Retain a word exactly when it has the prescribed
sum, every vertex of $T$ has equal degree at most one (including
seams), and every guarded seam is proper.  The numbers of requests
in the five cases, splitting the two charges in (1), are
\[
 12,12;\qquad12;\qquad60;\qquad30;\qquad40,
\]
and the respective minimum numbers of retained words are
$2,2,1,2,1,1$.  These exact tests are included in the
\href{https://github.com/michaeliu4/ban-linial-bisections/releases/tag/v1.2.0}{version~1.2.0 archive}
and summarized in Appendix~\ref{sec:checks}.

The contacts are distinct and initially free, so an unguarded
contact receives at most one seam equality. A flipped contact and
its unchanged sibling have the same new sign; guarding either
makes both seams proper. This checks every affected vertex.
\end{proof}

\begin{lemma}[The two-active row]\label{lem:two-active-row}
A least fork cannot have opposite two-active ports on a
single row in a square-free bridgeless graph without yielding a
$2$-bisection.
\end{lemma}

\begin{proof}
After the folded repairs, no far tip is a port: it would be an
active port on another row, opposite to one of the selected ports,
contrary to Lemma~\ref{lem:opposite-activity}. Take their original
arm as the root of $T$, the old centre and selected ports as its
branches, and their other neighbours as leaves.

These ten vertices are distinct. A same-star leaf edge is a removed
matching fold; an edge between opposite-star saturated leaves violates
Lemma~\ref{lem:pin-ss}. Old noncentral arms have all three incidences
specified. Signs, free/saturated status and squares exclude the
remaining identifications.

The twelve contacts are four untouched old pins, four far tips and
four released mates, disjoint by their original status. Same-star
tips differ by square-freeness, opposite-star tips by sign, and mates
by matching uniqueness. Deleting $T$ therefore leaves a balanced
exterior $H$ with twelve distinct free contacts in six mixed rows.

\input{figures/reroot-tree}

Reroot, for example, at the selected port $p$
(Figure~\ref{fig:reroot-tree}). Its arms are the original arm and
the two leaves at $p$. Give the old centre and the other selected
port opposite signs, and each child the sign opposite its parent. Their six
vertices have charge zero; the four children each meet a mixed
contact pair, giving four matching seams at distinct free recipients.
Rerooting at any branch gives exterior, sink and mixed costs
\[
 c(H)+4,\qquad c(H)+7,\qquad c(H)+9=m.
\]

Thus $c(H)=m-9$. The retained branches are opposite two-active
central pins. An $H$-saturated neighbour of a contact at a removed
leaf would give activities $(1,2)$ or $(2,2)$ on different rows,
using the opposite-sign central pin. Lemma~\ref{lem:opposite-activity}
excludes this. The three rerootings prove passivity of all contacts.
They remain valid under admissible rephasings of $H$ preserving
charge, cost, contact signs and contact freeness.

A contact edge between branches is impossible: reroot at one
endpoint's branch and phase the retained other branch to match its
endpoint to its leaf. This makes a noncentral port active.
For an edge between different leaves of one branch, flip its
opposite-sign ends and use Lemma~\ref{lem:ten-cap}(3). Their spare
recipients have opposite signs. A spare contact must be its endpoint's
sibling: other branches are excluded, and the opposite contact at
the other leaf is used. Its seam is guarded. Only same-leaf contact
edges remain.

\emph{An exterior with saturation.}
Minimize the distance $d\geq2$ from a contact to saturation over
the permitted rephasings. Choose a shortest proper path
$p=v_0,v_1,\ldots,u,t$, with first saturated vertex $t$.

Suppose $t$'s next proper neighbour $v$ is saturated, with other
proper neighbour $r$. If $r$ is saturated,
Lemma~\ref{lem:pinfree-sss} forces the match $tr$. Flip $t,v$.
Whether $r$ is free or matched to $t$, two old equalities are
replaced by $tu,vr$; in the latter case $r$ is released and rematched.
The noncontact recipients $u,r$ have opposite signs. Charge, cost
and boundary are preserved, but $u$ becomes saturated, contradicting
minimality. Thus every saturated neighbour of $u$ has a free
noncontact far tip.

This remains true for mated neighbours. If a far tip $r$ were
saturated, its next proper neighbour $w$ would be free, allowing
the same neutral transport, or saturated. In the latter case
Lemma~\ref{lem:pinfree-sss} makes $w$ the other midpoint, giving
a square through $u$. A path repair through one midpoint releases
the omitted mate as it receives an equality from $u$; shortestness
keeps its far tip off the earlier path, preventing overload.

\emph{Two nonmated midpoints.}
Flip both and $u$. For old sign $e$ at $u$, the exterior charge
changes by $2e$. The far tips are distinct by square-freeness and
oppose the predecessor of $u$. At $d=2$ this predecessor is the only
unchanged contact receiving equality. Case (2) of
Lemma~\ref{lem:ten-cap}, with its sign $-e$, supplies $-2e$.
For $d>2$ no contact receives equality; the same cap suffices.

\emph{One midpoint, including the mated-pair repair.}
Flip the path. A free off-path vertex could receive two equalities
only from equal-sign path vertices. Their even separation gives
a square if two, and a shorter geodesic otherwise. Extra contacts
can touch only $p,v_1$, since later contacts would be nearer
saturation. A contact at $p$ is its guarded sibling. With no extra
contact at $v_1$, the exterior charge change is $0$ or $-2s$, for
old sign $s$ at $p$; use case (1).

An extra contact $h$ at $v_1$ has sign $s$ and a different leaf
owner. For $d\geq3$, flip $p,v_1,h$, of old sum $s$. Their spares
are free; the endpoint spares differ by square-freeness, and $v_2$
has the opposite sign. Further contact recipients can only be
unchanged siblings. Case (3) supplies charge $2s$.

For $d=2$, flip $p,u,h,t$, of old sum $2s$. All three edges at $u$
stay proper and $t$ releases its mate. The endpoint spares and
$t$'s far tip are distinct by the three possible square tests.
Case (4) supplies $4s$. Cubicity of $u$ excludes an extra contact
and two midpoints simultaneously.

\emph{A proper exterior.}
Some component of $H$ joins different leaves' contacts. Otherwise
a leaf and its incident exterior components attach only through
its branch edge, a bridge. Choose a shortest different-leaf contact
path. An internal contact shortens a different-leaf subpath.
An extra contact at an interior neighbour also shortens one, unless
it belongs to the nearest endpoint's row; then its sign equals that
endpoint's, contrary to the mixed row. Endpoint siblings are guarded.

Flip the path and use case (3), except at length two when the middle
has a third contact neighbour. Those three contacts have one sign
$s$ and different leaf owners. Flip them and the middle, of old
total $2s$. Their spares are distinct by square-freeness; a spare
contact is its own sibling. Case (5) supplies $4s$.
\end{proof}

\subsection{Negative passivity}

Deleting an arm frees its negative port only in the exterior.
The two-active case below will distinguish physically free recipients
from those whose arm match must be released in a one-active repair.

\begin{lemma}[Passivity of the full boundary]\label{lem:passive}
In every qualifying maximum marking, all physical ports of $U$
are free and passive in $F$.
\end{lemma}

\begin{proof}
Port geometry gives freedom and Lemma~\ref{lem:positive-passivity}
gives positive passivity. Let $q^-$ match an arm $A$ at $C$, its
unique seam. A positive neighbour saturated in $F$ stays saturated
in $E_C$: its positive mate is neither a deleted negative arm nor
the free centre. Conversely, positive $E_C$-freedom implies physical
freedom. Work in $E_C$, settling two active neighbours first.

\emph{Two active neighbours.}
Let them be $t^+,u^+$.  If they are mates, the folded boundary
repair applies.  Otherwise a good positive centre $D$ not owning $A$
would leave the proper path $t,q,u$ saturated in its clean
exterior.  The path is pin-free, and its ends are not mates,
contrary to Lemma~\ref{lem:pinfree-sss}.  Thus every good positive centre
owns $A$.  Its two proper incidences and square-freeness imply
$K=\{C,D\}$ with precisely the shared arm $A$.

Write $B,J$ for the other arms of $C$ and $L,R$ for those of $D$.
The additional arm links form a partial matching between
$\{B,J\}$ and $\{L,R\}$.  With no link, $D$ and $q$ are
opposite two-active ports of row $A$ in $E_C$, and
Lemma~\ref{lem:two-active-row} applies.  With one link relabel
it $BL$; with two, use $BL,JR$.  The following words give
charge gain two:
\[
\begin{array}{c|c|c}
\text{order}&\text{links}&\text{new word}\\ \hline
C,D,A,B,J,L,R,q,t,u&BL&0011101100\\
C,D,A,B,J,L,R,q,t,u&BL,JR&0010110011
\end{array}
\]
For the first word, internal equalities are $DL,Aq$ and new exterior
recipients are the positive tips of $B,J,R$ and negative far tips
of $t,u$. A repeated positive tip would lie on an old matched
cross-pair by Lemma~\ref{lem:port-geometry}, giving a triangle meeting
the pentagon through $A$. Negative tips differ by square-freeness
at $q$; if one was $J$'s mate, the now positive $J$ releases it.

For the second word, internal equalities are $CB,DR$. Only the
positive tips of $J,L$ receive new equalities; they differ because
$J,L$ are not mates. The midpoints retain their matches.

\emph{One active neighbour and a second pinned spare.}
Let $t^+$ be saturated and $r^+$ free. The one-active repair
handles a nonport $r$ of $E_C$ or the sibling of $q$. Otherwise
$r$ is the positive port on another row $B$, forming the pentagon
$C,A,q,r,B,C$. It is not a good centre: its proposed arm $q$ has
a saturated further proper neighbour $t$.

Port geometry and the triangle--pentagon exclusion make $r$ singly
incident with $U$, so $B$ is private. Its other neighbour $s^-$ is
$E_C$-free, or $q,r$ would be the adjacent one-active pair excluded
by Lemma~\ref{lem:opposite-activity}.

Suppose $s$ is an $E_C$-port. It lies on row $J$: row $A$ already
contains $q$, and row $B$ gives a triangle meeting the pentagon.
It lies outside $U$, since $r$ meets only one arm. Let $w^+$ be
its other proper neighbour. The first table word handles free $w$;
the second handles $w$ matched to $t$.

Otherwise $t,w$ have free far tips by Lemma~\ref{lem:pin-ss}.
A good positive centre owning neither $A$ nor $J$ would leave a pin-free
$SSFSS$ path $t,q,r,s,w$ with no internal mate: $q,s$ retain
mates $A,J$, and $r$ has only its private $B$ incidence.
Lemma~\ref{lem:pinfree-sss} excludes this. Since $x\geq2$, another
centre shares $A$ or $J$; relabel symmetrically so $D$ shares $A$,
with other arms $L,R$.
At most one additional link joins $B$ to $L,R$, giving the last
two words:
\[
\begin{array}{c|c|c}
\text{order}&\text{condition}&\text{new word}\\ \hline
C,A,B,J,q,r,s,t&w\text{ free}&10101010\\
C,A,B,J,q,r,s,t,w&tw\text{ matched}&101010110\\
C,D,A,B,J,L,R,q,r,s,t,w&\text{no }B\text{-link}&001101100110\\
C,D,A,B,J,L,R,q,r,s,t,w&\text{a }B\text{-link}&100001111001
\end{array}
\]
The internal equalities are $CB$; $CB,qt$; $CJ,qr$; and
$DA,Js,qr$, respectively. New exterior recipients are $w$ and
$t$'s far tip in row one; only $w$'s far tip in row two; and the
tips of $L,R$ and exactly one negative far tip in rows three and
four. The tips of $L,R$ differ by square-freeness at $D$, and
cannot equal $r$ or the originally saturated $t,w$.

An $E_C$-free negative far tip can retain an old match only to a
deleted $C$ arm. In the first three rows only $B$ is possible,
and becomes positive; in the last row its mate is internal.
Shared far tips in row two are harmless because $t$ stays positive.
An unchanged negative arm creates no equality, even if its proper
tip coincides with a new recipient. Each word is admissible and
gains two in charge.

\emph{One active neighbour and physically free far tips.}
Now suppose $s$ is not an $E_C$-port. It is physically free,
since a match deleted with the star would make it a port, and
is a nonport of $U$, since $r$ meets only $B$.

The far proper tip $f^-$ of $t$ is $E_C$-free by
Lemma~\ref{lem:pin-ss}. It is not a good arm, having the saturated
proper neighbour $t$. If $f$ is a negative port of $U$, the
proved two-active case at its own centre makes its other proper
neighbour $g$ physically free. Flip $q,t,f$, of old sum $-1$.
Their three matches disappear and only $qr,fg$ appear, at distinct
free recipients $r,g$: coincidence gives the square $q,t,f,r$.
This is a bisection.

Thus $f$ is a \emph{physically free nonport}, distinct from $s$
by the square $q,r,s,t$.

Choose a centre linked to $C$.  Take an $A$-sharing centre
first if one exists.  Otherwise $B$ is private, so a shared
arm can only be $J$.  With the indicated orders, the direct
repairs are
\[
\begin{array}{c|c|c}
\text{order}&\text{condition}&\text{new word}\\ \hline
C,D,A,B,J,L,M,q,r,t&\text{share }A,\ \text{no }B\text{-link}&1001011100\\
C,D,A,B,J,L,M,q,r,t&\text{share }A,\ \text{a }B\text{-link}&1000011110\\
C,D,A,B,J,L,M,q,r,t&\text{share }J,\ \text{no }B\text{-link}&0001111100\\
C,D,A,B,J,L,M,R,q,r,t&\text{disjoint},\ BL\text{ matched}&10010011100
\end{array}
\]
Here $L,M$ are the private arms of $D$ in the first three rows;
its arms are $L,M,R$ in the fourth. Optional $J$-links are allowed in rows
one, two and four. The internal equalities are $DA,CB$;
$DA,qr$; $CA$; and $CB,DL$, respectively.

The new positive recipients are tips of two private arms at $D$,
distinct by square-freeness. They cannot be $r$ (sole $B$ incidence),
$t$ (original saturation), or the newly saturated $C$ (an additional
overlap). The negative recipients are the distinct physically free
$s,f$ in rows one, three and four, and only $f$ in row two.
Extra matching links release equalities. Each word is therefore
admissible with charge gain two.

Appendix~\ref{app:contact-certificate} checks all identifications:
sixteen variants including optional links, with $92$ retained
partitions. Every physical instance induces one. The roles distinguish
physical freedom, old mates and $E_C$-freedom; the two-active variants
also impose Lemma~\ref{lem:port-geometry}. The version~1.2.0 archive
supplies the exact load and charge tests. The preceding geometry
justifies these patches and accounts for exterior old matches.

\emph{A sole matching link through the third arm.}
Suppose $C$ has no overlap or $B$-link and links to a good centre
$D$ by $JL$, with $J$ unshared. Let $v,b$ be the mates of $t,B$.
Flip $q,t$, replacing $Aq,tv$ by $qr,tf$, then $r,B$, replacing
$qr,Bb$ by $rs,BC$. Both steps preserve charge and matching count;
the second is legal because $s\ne f$ and $C,s$ remain free.
Together they replace
\[
 \{Aq,tv,Bb\}\quad\hbox{by}\quad\{tf,rs,BC\}.
\]
The centre $D$ stays good: its arms exclude $A,B$, its matches
are unchanged, and its free positive tips cannot be $C$ (no overlap),
$r$ (sole $B$ incidence), or $t$ (original saturation). The unchanged
$Q,c$ therefore permit rerooting at $D$; no other centre is needed.

In this exterior, $J$ is a free negative port with saturated
neighbour $C$, now matched to $B$. Its other proper neighbour $k$
and the far proper neighbour $A$ of $C$ are free. If $k$ is a port
of $D$, the \emph{original} port geometry applies: since $J$ is
unshared, $k$ was a repeated tip of $J$ and a $D$ arm. Those arms
must be mates, so the latter is $L$. Thus $k$ is $J$'s same-row
sibling. For either a nonport or this sibling, the one-active
repair gives balance.

\emph{The remaining shared-arm configuration.}
The only unhandled link is that $D$ shares $J$ and $B$
is matched to its private arm $L$; let $M$ be its other
private arm.  The ten sites
\[
 C,A,B,J,D,L,M,q,r,t
\]
contain the physical pentagons
$C,A,q,r,B,C$ and $C,J,D,L,B,C$, sharing $CB$.
Their eight contacts, in order by owner, are
\[
 A^+_{\rm tip},\quad J^-_{\rm mate},\quad
 L^+_{\rm tip},\quad M^+_{\rm tip},\quad
 M^-_{\rm mate},\quad s^-,\quad f^-,\quad t^+_{\rm mate}.
\]
No centre shares $A$, by the earlier priority for such an overlap.
The pentagon arms $A,L$ have no repeated triangular tips; the tips
of $L,M$ differ by square-freeness at $D$. The saturated positive
mate of $t$ differs from these free tips. The negative mates are
distinct and differ from the physically free, distinct $s,f$.
Thus all eight contacts are distinct.

The edge $JM$ is absent by Lemma~\ref{lem:folded-good} at the good
positive centre $D$. Specified degrees, free tips at good arms and
square-freeness exclude other internal edges. Deleting the body
removes charge $-2$, leaving a balanced exterior with eight free
contacts. Complementing all signs gives the physical hypotheses
and seed colours of Lemma~\ref{lem:strip}, hence a bisection.
This uses no passivity assumption on the negative port in question.

No negative port is active. Since the maximum marking was arbitrary,
the conclusion holds throughout the family of
Lemma~\ref{lem:maximum-preservation}.
\end{proof}

\subsection{Edges between ports}

Port edges must belong to one arm, allowing later recolourings
to protect both seams together.

\begin{lemma}[Twin contacts]\label{lem:twins}
Every edge of $F$ between ports joins a singly incident
positive port $h$ to a negative port $q$ on the same
private arm $B$.  Thus $B,h,q$ is a triangle and $Bq$
is its old matching edge.  These port pairs are
vertex-disjoint; their remaining exterior neighbours
are free nonports.
\end{lemma}

\begin{proof}
Ports are free in $F$, so the ends of a port edge have
opposite signs.  A repeated positive port has only a
nonport neighbour in $F$, by Lemma~\ref{lem:port-geometry}.
Let $h$ be singly incident at $B$.  If its other exterior
neighbour is another negative port, its three negative
neighbours are matched and have physically free positive
further tips, by Lemma~\ref{lem:passive}.  Either a folded
pair gives an exact repair or $h$ is an additional good
centre linked through $B$, a contradiction.
Hence its other neighbour is a physically free nonport.

If $q$ is not matched to $B$, flip $B,h,q$, whose old
sign sum is $-1$.  The new recipients are the free owner
centre of $B$, the negative spare of $h$, and the positive
spare of $q$.  The positive recipients lie respectively
in $U$ and $F$, so are distinct; all old matches release.
This is an exact bisection. Therefore $Bq$ is the match.

Uniqueness of that match and of the private proper tip
makes these pairs disjoint.  A further port neighbour
would have to be the same unique pair, so both remaining
spares are nonports and are free by passivity.
\end{proof}

Call $h,q$ \emph{twins}. If one is flipped, its unchanged twin
may receive an exterior equality. Giving their arm the flipped
twin's old sign makes both seams proper and, for a negative
recipient, releases its old arm match. This is the boundary rule
for the terminal argument. Repeated positive contacts instead
have two seams sharing one matching capacity, as in
Lemma~\ref{lem:port-geometry}.

%% file: figures/reroot-tree.tex
\begin{figure}[H]
\centering
\begin{tikzpicture}[x=0.98cm,y=0.95cm,
  vertex/.style={circle,draw,fill=white,inner sep=0pt,minimum size=6mm},
  claw/.style={vertex,fill=blue!16},
  pin/.style={rectangle,draw,fill=white,inner sep=0pt,minimum size=5.5mm},
  every node/.style={font=\small},line width=0.55pt]
  \node[claw,label=above:$A$] (A) at (0,1.7) {};
  \node[vertex,label=left:$C$] (C) at (-4,0) {$s$};
  \node[claw,label=right:{$p$ (new centre)}] (p) at (0,0) {};
  \node[vertex,label=right:$q$] (q) at (4,0) {$-s$};
  \node[vertex,label=left:$B$] (B) at (-5,-1.6) {$-s$};
  \node[vertex,label=left:$J$] (J) at (-3,-1.6) {$-s$};
  \node[claw,label=left:$u_1$] (u1) at (-1,-1.6) {};
  \node[claw,label=left:$u_2$] (u2) at (1,-1.6) {};
  \node[vertex,label=left:$v_1$] (v1) at (3,-1.6) {$s$};
  \node[vertex,label=left:$v_2$] (v2) at (5,-1.6) {$s$};
  \draw (A)--(C) (A)--(p) (A)--(q)
        (C)--(B) (C)--(J) (p)--(u1) (p)--(u2)
        (q)--(v1) (q)--(v2);
  \foreach \leaf/\xx in {B/-5,J/-3,u1/-1,u2/1,v1/3,v2/5} {
    \node[pin] (\leaf-plus) at (\xx-0.43,-3) {$s$};
    \node[pin] (\leaf-minus) at (\xx+0.43,-3) {$-s$};
    \draw (\leaf)--(\leaf-plus) (\leaf)--(\leaf-minus);
  }
  \draw[line width=1.5pt] (B)--(B-minus) (J)--(J-minus)
        (v1)--(v1-plus) (v2)--(v2-plus);
  \node[claw,minimum size=3mm] at (-1.6,-3.8) {};
  \node[anchor=west,font=\scriptsize] at (-1.35,-3.8)
    {vertices of the new claw};
\end{tikzpicture}
\caption{Rerooting the ten-vertex tree $T$ at $p$. The shaded claw
$Y=\{p,A,u_1,u_2\}$ has unassigned signs. The six vertices of $T-Y$ have total charge zero. Squares show all twelve contacts, one of
each sign at every leaf; all are free in $H=G-T$. The four bold
seams match $B,J,v_1,v_2$ to distinct like-signed contacts in the
new exterior $G-Y$, so these four contacts are no longer free there.
Seams incident with the unassigned claw remain thin.
Here $s\in\{+1,-1\}$; other exterior edges are omitted.}
\label{fig:reroot-tree}
\end{figure}

%% file: sections/strip.tex
\section{The exceptional pentagon strip}\label{sec:strip}

The remaining shared-arm case of Lemma~\ref{lem:passive} contains two
pentagons sharing an edge. A local repair gives a bisection or exposes
another pentagon at one end. Keeping the signs and capacities of all
exposed vertices, we show that a first return admits a repair and every
step without a return absorbs three new vertices. Finiteness then ends
the growth. The argument uses the least-fork cost bound and the stated
boundary conditions. It proves the strip case needed for negative passivity.

As before, $Q(\sigma)=\sum_v\sigma(v)$ is the charge and $c(\sigma)$
counts monochromatic edges. In a specified induced subgraph a vertex
is \emph{free} if it has no monochromatic neighbour and \emph{saturated}
if it has one. A saturated neighbour of a free vertex is a
\emph{midpoint}; its other proper neighbour is its \emph{far tip}.
A \emph{port} is an exterior vertex incident with the strip body,
and the incident edge is its \emph{seam}. Until the first return each
port has one seam.

\subsection{The seed and the statement}

The seed has vertices $z_0,\ldots,z_9$ and internal edges
\begin{equation}\label{eq:strip-seed-edges}
 01,\ 02,\ 03,\ 14,\ 25,\ 36,\ 37,\ 46,\ 57,\ 48,\ 59.
\end{equation}
Its native signing and eight exterior incidences are
\begin{equation}\label{eq:strip-seed-data}
\begin{split}
 (\sigma(z_0),\ldots,\sigma(z_9))&=(-,+,+,+,+,-,-,+,-,+),\\
 \text{seam owners}&=(z_1,z_2,z_6,z_7,z_8,z_8,z_9,z_9),\\
 \text{exterior signs}&=(-,+,+,-,-,+,+,-).
\end{split}
\end{equation}
Tuple signs denote $-1$ or $+1$. The pentagons are
$z_0z_1z_4z_6z_3z_0$ and $z_0z_2z_5z_7z_3z_0$; $z_8,z_9$ lie
outside them (Figure~\ref{fig:strip-seed}).
\input{figures/seed}

In the notation of the shared-arm case the vertex order is
$(C,A,J,B,q,D,r,L,t,M)$; complementing its signing gives
\eqref{eq:strip-seed-data}. To check the boundary, work before
complementation. The two negative old matching contacts are distinct
and differ from the physically free negative contacts $s,f$; a
coincidence $s=f$ would give a square. The positive proper tips of
$L,M$ differ by the same square test. The repeated-tip classification
at a pentagon arm excludes a coincidence with the proper tip of $A$.
The positive old mate of $t$ is saturated and hence differs from those
free tips. Cubicity, the old matches and the free proper tips leave
exactly \eqref{eq:strip-seed-edges}, with eight distinct contacts that
are free after deleting the body. Here the preceding reduction that
$f$ is physically free is essential; freeness only after deleting the
original claw would not suffice.

\Needspace{10\baselineskip}
\begin{lemma}[Pentagon-strip termination]\label{lem:strip}
Let $G$ be a finite connected simple bridgeless cubic graph with no
square and with no triangle meeting a pentagon. Suppose $G$ has no
$2$-bisection, and take any least fork, with $m$ the least mixed cost,
including one obtained by Lemma~\ref{lem:maximum-preservation}. If its
native colouring contains the induced seed
\eqref{eq:strip-seed-edges}--\eqref{eq:strip-seed-data}, with eight
distinct exterior-free contacts, and if its native signing and the
signing obtained by reversing $z_0,z_1,z_2,z_3$ are the opposite sinks
of that least fork, these assumptions yield a contradiction.
\end{lemma}

The two sinks have common raw cost $c_0=m-2$ and charges $+2,-2$.
By the \hyperref[obs:raw-walk-barrier]{cost barrier} following \eqref{eq:least-mixed-cost}, no raw single-vertex-flip walk of
ceiling $c_0+1$ joins such opposite sinks without yielding a
$2$-bisection. Intermediate signings need not be admissible. This
obstruction will exclude short saturated continuations at the ports.

\subsection{Growth, charge and the exact boundary calculation}

At each end order the four terminal ports as $(a,b,c,d)$, with signs
$(-,+,+,-)$.  At the seed their owners are, respectively,
\begin{equation}\label{eq:strip-end-owners}
 (z_8,z_8,z_6,z_1)\quad\hbox{and}\quad
 (z_9,z_9,z_2,z_7).
\end{equation}
Only $a,b$ at the same end share an owner; call them siblings.
Number these terminal slots $0,1,2,3$ on the left and $4,5,6,7$ on
the right.  Each later retired slot is negative and has its own owner.

A growth step absorbs a negative port $a$, its positive spare $c$,
and its private saturated positive neighbour. Denote them by $V,J,M$,
and the old owners of $a,c$ by $X,Y$. We will justify the four new
internal edges
\begin{equation}\label{eq:strip-cell}
 XV,\quad YJ,\quad VJ,\quad VM.
\end{equation}
The new terminals are $(a',b',c',d')$: $a'$ is the negative proper
tip of $M$, $b'$ its positive old mate, $c'$ is the old $b$, and $d'$
is the remaining negative neighbour of $J$.  The old $d$ becomes a
retired negative port.  Let $L,R$ count cells added on the two ends and
put $n=L+R$.  The body has $10+3n$ vertices, $11+4n$ edges and
$8+n$ boundary incidences.

\input{figures/strip}

Each cell has native charge $-1+1+1=1$. Since the seed exterior is
balanced, the unchanged native exterior $F$ has
\begin{equation}\label{eq:strip-charge}
 Q(\sigma|_F)=-n.
\end{equation}
A change of exterior charge by $-h$ therefore requires body charge
$n+h$ for balance; call $h$ the \emph{cap excess}. The two native
completions have excess $+2$ and $-2$. In particular the displayed
native sink always has global charge $+2$, and its growing negative
port has the minority sign. When minimizing distances below, we allow
only admissible rephasings of $F$ that preserve its charge, number of
monochromatic edges, port signs and port freeness. With the native body
signs fixed, both original sinks retain their charges and cost $c_0$.

The cap calculation records both sign and available seam capacity.
Encode them by
\[
 q=2\epsilon+b\in\{0,1,2,3\},\qquad
 \epsilon\in\{0,1\},\quad b\in\{0,1\}.
\]
The bit $\epsilon$ records the sign, with $0$ negative and $1$
positive; $b=1$ allows a seam equality. The native end word is
$(1,3,3,1)$ and retired slots have code $1$. A \emph{guard} sets
$b=0$, as required when a port acquires an exterior equality.

Test each of the $2^{10}$ seed signings against the supplied boundary
word. Count internal and seam equalities at each owner, reject a count
above one or an equality at a guarded exterior port, and retain the
exact charge. The two incidences at each of $z_8,z_9$ are counted
jointly. Although the ends have disjoint owner sets, their tests must
use the \emph{same} seed signing.

For a cell, let $q'=(q'_a,q'_b,q'_c,q'_d)$ be its outer word and
let $r$ be the code at its retired slot.  Enumerate all eight bit
assignments $(v,j,u)$ to $(V,J,M)$.  Put
\begin{align*}
 \ell_V&=[v=j]+[v=u],\\
 \ell_J&=[j=v]+[j=\lfloor q'_d/2\rfloor],\\
 \ell_M&=[u=v]+[u=\lfloor q'_a/2\rfloor]
                    +[u=\lfloor q'_b/2\rfloor],
\end{align*}
where $[P]$ is one if $P$ holds and zero otherwise.  Require all
three loads to be at most one.  Each equality to $q'_a,q'_b,q'_d$
also requires that code to be odd.  The resulting inner word and
half-excess are
\begin{equation}\label{eq:strip-transition}
 \left(2v+1-\ell_V,\ q'_c,\ 2j+1-\ell_J,\ r\right),
 \qquad \delta=v+j+u-2.
\end{equation}
The cell charge $2(v+j+u)-3$ exceeds the native increment by
$2\delta$. The capacities at $V,J$ reserve the remaining allowances
for $XV,YJ$, while the full degree at $M$ has been checked. Thus
composing \eqref{eq:strip-transition} and applying the seed test gives
exactly the attainable cap charges.

A request specifies flipped ports,
guarded ports and an even excess $h$, assigning each named port code
\begin{equation}\label{eq:strip-request}
 2(\epsilon\mathbin{\mathrm{xor}}[\text{flipped}])
       +1-[\text{guarded}].
\end{equation}
All unnamed ports keep their native codes.  Accept the request if some
seed signing and two composed cell sequences satisfy
\[
 Q(\text{seed})/2+\sum_{\text{both ends}}\delta=h/2.
\]
Every sum is an exact integer; no range of charges is discarded.

\subsection{Why finitely many requests cover every length}

Let $T$ be the weighted relation \eqref{eq:strip-transition} with
$r=1$, retaining both four-code endpoint words and the weight $\delta$.
There are $256$ endpoint words and $416$ one-cell triples. Set
$T^0=\{(q,q,0):q\in\{0,1,2,3\}^4\}$ and compose relations by adding
weights. Thus $(q',q,\omega)\in T^k$ means that $k$ unmarked
cells with outer word $q'$ give inner word $q$ and
$\sum\delta=\omega$. Appending one cell at the inner end gives
the next relation by composition.
Exact enumeration gives $|T^7|=7012$, $|T^8|=8672$, and
\begin{equation}\label{eq:strip-padding}
 T^7\subseteq T^8.
\end{equation}
Composition preserves inclusion, so $T^k\subseteq T^{k+1}$ for
$k\geq7$. Any successful seven-cell assignment can therefore be
lengthened with both endpoint words and exact excess fixed. Only this
inclusion, not equality of spectra, is needed.

Mark every retired port whose code changes in a request. A side with
$j$ marks consists of $j$ marked cells and $j+1$ unmarked gaps.
Keep the marked cells, with any of their four retired-slot codes,
and shorten each gap of length $g$ to $\min(g,7)$. By
\eqref{eq:strip-padding}, a solution for this representative extends
through each shortened gap with the same endpoint words and excess.

For example, unmarked runs of lengths $12$ and $9$ separated by a
marked cell are represented by $7$ and $7$, with the marked cell
kept in place. Padding adds five native units of charge in the first
run and two in the second; its contribution to the excess stays fixed.

Thus only gap lengths $0,\ldots,7$ and the selected terminal and marked
slots need be tested. For $j$ marks in total the number of left/right
placement representatives is
\begin{equation}\label{eq:strip-mark-count}
 R_j=(j+1)8^{j+2};\qquad
 R_0=64,\quad R_1=1024,\quad R_2=12288,\quad R_3=131072.
\end{equation}
A side has at most $8j+7$ cells.  None of the requests below uses
more than three marks, so the largest side has $31$ cells and the
total length is at most $38$.  These bounds concern the finite
representatives; the physical strip has no length bound.

The following are the complete request families. Here $s$ is the old
sign of port $i$, selected slots are distinct, and every mark is
selected. ``Either'' and ``one of'' allow the indicated alternatives
with all their guards retained.
\begin{center}
\small
\begin{tabular}{p{.15\textwidth}p{.54\textwidth}r}
 family&request and quantifiers&profiles\\ \hline
 one port&flip and guard $i$; require both $h=0$ and $h=2s$
 &1,536\\
 fixed guard&keep and guard $i$; require $h=2s$&1,536\\
 pair&choose two ports at different owners; flip and guard both;
 $h=2s$ if their signs agree, and $h=0$ otherwise&22,144\\
 distance two&choose two ports of sign $s$; guard both and flip
 either one; require $h=2s$&17,152\\
 two midpoints&choose $i$ and an unordered set of zero, one or two
 other ports of sign $s$; flip $i$ without guarding it, keep and
 guard those receivers; require $h=-2s$&596,480\\
 three ports&choose three ports of sign $s$; guard all and flip
 one of their three two-element subsets; require $h=2s$&186,880
\end{tabular}
\end{center}
All $825{,}728$ profiles are accepted. The only owner coincidences are
the sibling pairs $\{0,1\},\{4,5\}$; each retired slot has its own
owner. These data determine the sign and owner restrictions without
reference to the ambient graph.

One further request will handle two mutually mated midpoints.  For
every ordered pair $i,j$ of distinct same-sign ports, flip and guard
$i$, keep and guard $j$, and require $h=0$.  All $34{,}304$ compressed
profiles succeed.  When $j$ is a nonport, the zero-excess one-port
request applies instead.

Appendix~\ref{sec:checks} describes the verification programs and the
independent whole-seed check. What remains is to show that the physical
strip admits one of these repairs or a further growth step.

\subsection{Raw exclusions at every birth}

A port is \emph{born} when first exposed, at the seed or a growth
step. We establish and preserve the property
\begin{equation}\label{eq:strip-no-ss}
 \begin{gathered}
 \text{No proper path $p-u-v$ in $F$, with $p$ a port,}\\
 \text{has both $u,v$ saturated in $F$.}
 \end{gathered}
\end{equation}
Here ``proper path'' means that its consecutive signs differ.

At the seed and the first two left births, use the following finite
raw test. Replace the seam at a port of sign $s$ by moving vertices
$p,u,v$ of signs $(s,-s,s)$ and edges
\[
 \operatorname{owner}(p)p,\quad pu,\quad uv.
\]
At $p,u,v,v$ attach fixed incidences of signs $-s,-s,s,-s$:
the spare of $p$, the mate of $u$, the mate of $v$, and its other
proper neighbour. Keep every other body incidence at its native sign.
If growth at the right has already occurred, freeze all its new
vertices. The moving part of the body is still the seed with zero,
one or two left cells. At the right end we see only the signs across
the original seams, which are unchanged before the first return.

In the cube of all signings, count every internal and fixed-incidence
equality. Search from the native word using single-coordinate flips
of cost at most the native cost plus one. At all eight seed ports
and all three new ports $(d',a',b')$ at each of the first two left
births, this search reaches the word with exactly
$z_0,z_1,z_2,z_3$ reversed. The cubes have dimensions $13,16,19$,
respectively. Later births require a structural argument.

At every right birth and from the third left birth onwards, $V$ is
a free negative centre with positive arms $X,J,M$. Their mates are
respectively the old $b=c'$, $Y$, and $b'$; their free negative
proper tips are the preceding $V$ (or $z_5$ at the first right
birth), $d'$, and $a'$. On the left the first two owner-sign pairs
$(\sigma(X),\sigma(Y))$ are $(-,-)$ and $(+,-)$; the second new
$V$ is free and all later pairs are $(+,+)$. On the right both
owners are positive from the first birth. Thus freeness is checked
at each birth without assuming that an earlier root stays good.

The owners $X,Y$ of the consumed pair have a two-edge body path.
Together with $XV,VJ,JY$ it makes a pentagon through $V$.  For the
next step the two owners are $M,X$, with two-edge path $M,V,X$.
Consequently an old match between two arms of $V$ would make a
triangle meeting this pentagon.  A duplicate proper tip gives a
square.  The three mates are distinct by the matching condition and
differ from the free tips.

In the displayed native sink the whole graph and the star
$\{V,X,J,M\}$ both have charge $+2$, since $V$
is negative and its three arms are positive. Deleting the star removes
three matches and leaves a balanced exterior of cost $c_0-3=m-5$
with six free pins of opposite signs in pairs. Reversing this new
star gives the other sink of the rerooted fork, of charge $-2$
and the same cost $c_0$. The seven-site raw cutoff of
Lemma~\ref{lem:pin-ss} applies to each newly exposed pin.
The surviving port $c'$ already has its certificate.

To carry a certificate through later growth and rephasing, fix its
birth body $B$ and endpoint star $R$. For the finite certificates,
$R=\{z_0,z_1,z_2,z_3\}$; for the structural ones,
$R=\{V,X,J,M\}$. The walk reverses $R$ and restores all other
sites. Both $R$ and the displayed native graph have charge $+2$:
the centre is negative and its three arms positive.

In this argument $G-B$ always means the exterior at birth, even
after the body has grown. A current port can therefore belong to
$G-B$ without being a contact of $B$.
Before a first return, each contact of $B$ keeps its sign and remains
free in $G-B$. Until absorbed, its sole seam still leads to $B$ and
its other edges are proper by current exterior freedom. Absorption
changes no signs. Thereafter all its neighbours are body vertices or
current ports, with signs fixed under rephasing. Thus its equalities
remain those at birth. Every pin of $R$ likewise keeps its matching
status: pins inside $B$ have fixed incident signs, and those outside
are free in $G-B$.

Reversing $R$ therefore remains admissible. Each arm releases its
positive mate and acquires its negative proper tip. These six pins
are distinct, the three receiving tips physically free, and all
centre--arm edges stay proper. Three equalities replace three, giving
cost $c_0$ and charge $+2-2(+2)=-2$. The endpoints are opposite
sinks of cost $c_0$. At a later birth, this reversal of the new star
$R$ need not give the opposite phase of the original star at $z_0$.

If \eqref{eq:strip-no-ss} fails at a current port $p$, the saturated
$u,v$ lie outside the body and are not ports. Replay the birth walk
on $B$ and $p,u,v$. Incidences at $B$ keep their birth signs;
freeness and saturation determine the remaining signs at $p,u,v$.
There is no edge $pv$, since its ends have the same sign and $p$
is free in $F$. Repeated fixed neighbours contribute once per actual
edge; intermediate matching degrees need not be admissible. The same
cost calculation gives ceiling $c_0+1$, with $p,u,v$ restored and
the opposite sink just verified. This proves \eqref{eq:strip-no-ss}
at every depth.

Any original claw pin outside the body is a free port, so saturated
paths in $F$ avoid every original pin. Lemma~\ref{lem:pinfree-sss}
therefore excludes three consecutive saturated vertices with unmated
endpoints: their prefix flips have cost excess at most $1,0,-1$.
Mated endpoints form a triangle; the switches below retain this fold.

\subsection{Passive ports}

Call a port \emph{active} if it has a saturated neighbour in $F$,
and \emph{passive} otherwise. Suppose first that all ports are passive.

Siblings may be adjacent in $F$, since their owner's triangle can
avoid the forced pentagons. Flipping and guarding one sibling gives
it the other's sign and forces their owner to the opposite sign.
Both seams are then proper, allowing the equality on the sibling edge.

The graph of exterior edges between different-owner ports is
bipartite, has maximum degree two and only four positive vertices.
Its nonempty components are paths on at most nine vertices or cycles
of length six or eight; a four-cycle would be a physical square.

For such an edge $ij$, with $i$ negative and $j$ positive, let $h$
be the other positive different-owner port neighbour of $i$, if any,
and $k$ the other negative different-owner port neighbour of $j$,
if any. Flip $i,j$, guard all present members of $i,j,h,k$, and
request excess zero. Test all distinct choices, with $h,k$ optional
and different owners on each recorded edge; only $i,k$ can be retired
marks. Of $529{,}536$ profiles, $64{,}502$ fail for the selected edge.
Replace each retired label in a failure by an anonymous negative
label and take the union over positions and lengths. The resulting
$50$ types contain every possible failed edge request.

Now enumerate alternating paths of orders $2,\ldots,9$ and cycles of
orders six and eight. Give their positive vertices distinct labels
from $\{1,2,5,6\}$, and their negative vertices distinct labels from
$\{0,3,4,7\}$ or separate anonymous retired labels. Up to path
reversal and cycle dihedral symmetry, even allowing sibling edges,
there are $17{,}200$ paths and $919$ cycles. Reading $(i,j,h,k)$ at
each edge, none has every edge among the $50$ failing types. Hence
every actual nonempty component has a successful edge. Its unchanged
exterior recipients have opposite signs and are distinct and free by
passivity; sibling seams are proper by the observation above. The cap
therefore gives an exact bisection.

Assume henceforth that there is no different-owner port edge. If
$F$ is properly coloured, some component meets ports with different
owners: otherwise the seam of an owner with a single seam would be
a bridge. Choose a shortest path between such ports. It has no
internal port. An extra port adjacent to an internal vertex gives
either a shorter pair or a distance-two pair; in the latter case
the equal signs ensure different owners. We may therefore use a
shortest pair, with a possible third port at its middle treated
separately. Sibling contacts at the ends stay outside the path and
the endpoint guards make their seams proper.

Flipping the path changes charge by zero for opposite-sign ends and
by $-2s$ for ends of sign $s$. All recipients are free. Two hits
to one recipient would come from equal-sign vertices at even path
separation: separation two gives a square, and larger separation
shortens the path. Thus the pair request gives a bisection.

If a length-two path has a third port at its middle, the three ports
have one sign and different owners. Flip the middle and the two ports
selected by the three-ports request, guarding the third. The charge
change is again $-2s$.

If $F$ has saturation, minimize its distance $d$ from the ports over
the allowed rephasings. Every exterior component meets the body, so
$d$ is finite. If $d=1$, the active analysis below requires a
different-owner port edge, already excluded. Hence $d\geq2$; choose
a shortest path to saturation with last free vertex $u$.

Suppose $u,t,v$ is proper with $t,v$ saturated, and let $r$ be
$v$'s other proper neighbour. If saturated, $r$ must be mated to
$t$ by the pin-free raw rule. Flip $t,v$, replacing their old
matches by $tu,vr$. The recipient $r$ is either free or released
from $t$ by this move; neither recipient is a port, by passivity
and $d\geq2$. Charge, matching count and all port conditions survive,
but $u$ becomes saturated, contradicting minimality. Thus every
saturated neighbour of $u$ has a free far proper tip.

If two such neighbours are not mates, flip them and $u$. Their
far tips are free nonports, distinct by square-freeness; the third
recipient, the predecessor of $u$, has the opposite sign. If it
is a port $i$ of sign $s$, the charge change is $-2s$ and the
fixed-guard request of excess $2s$ applies. Otherwise a native cap
of the appropriate excess $+2$ or $-2$ suffices.

Otherwise flip the prefix from its starting port through one midpoint.
For a mated pair, the omitted midpoint loses its mate before receiving
$u$. Its far tip cannot occur earlier on the prefix without shortening
the distance to saturation. Other recipients are free by minimality,
and the square and shortest-path argument excludes double hits. With
no extra port contact, the one-port requests supply the parity charges
zero and $2s$.

Any extra port contact along this prefix yields two ports at
distance two; a contact further along would itself be nearer
saturation.  Use that two-edge path instead.  Its middle is free.
If its third neighbour is free, use the pair or three-ports request
according as this neighbour is a nonport or a port.  If it is
saturated, then $d=2$ and its far proper tip is a free nonport by
the preceding normalization.  Flip one endpoint, the middle and
that midpoint.  Both port seams must be guarded, exactly one port
changes sign, and the charge change is $-2s$.  The distance-two
request supplies a choice of endpoint.  Cubicity prevents an extra
third port at this middle together with two saturated neighbours.
This exhausts the passive case, including its triangular folds.

\subsection{Active ports and the four exceptional pairs}

Suppose a port $i$ of sign $s$ has two saturated neighbours.
Their far proper tips are free by \eqref{eq:strip-no-ss}.  If the
two neighbours are not mates, flip $i$ and both.  The port $i$
remains free in $F$, while the two far tips receive equalities.
Those tips are distinct by the square exclusion.  The charge change
is $2s$, and the two-midpoints request guards every far tip which
is a port and has excess $-2s$.

If they are mates, flip $i$ and one midpoint. The other loses its
mate before receiving $i$, while the changed midpoint takes its free
far tip. Charge is unchanged. Guard $i$ and any far tip that is a
port, and use the $34{,}304$ ordered two-guard requests. Simplicity
excludes the far tip being $i$, and signs distinguish the recipients.
Every remaining active port therefore has one saturated neighbour.

If a midpoint is shared by two ports $i,j$, both have the same sign
$s$.  Their other neighbours $z,y$ are free, since each port has
only one saturated neighbour.  They differ, since otherwise
$i$--midpoint--$j$--$z$ would be a square.  Consider the following
three alternatives, with every named spare guarded only when it is
a port of a different owner:
\begin{center}
\begin{tabular}{c|c|c|c}
 flipped exterior sites&flipped ports&guards&cap excess\\ \hline
 $i$, midpoint&$i$&$i,j,z$&$0$\\
 $j$, midpoint&$j$&$i,j,y$&$0$\\
 $i,j$, midpoint&$i,j$&$i,j,z,y$&$2s$
\end{tabular}
\end{center}
Sibling spares are paid as above. In the first move $z,j$ receive
equalities and the midpoint releases its mate; the second is symmetric.
In the third, the ports take their distinct spares, both midpoint
edges stay proper, and its mate is released. No other equality changes.

Test every unordered same-sign pair $i,j$, with each spare guard
either absent or placed at an opposite-sign port other than its
sibling. Named spares are distinct and selected retired ports are
marked before shortening gaps. All $551{,}808$ profiles admit one of
the three moves; in $3{,}072$ profiles the third move is necessary.
Thus every surviving midpoint is \emph{private}: its other proper
neighbour is a free nonport.

At a private active port $i$, flip $i$ and its midpoint. The spare
of $i$ and the midpoint's far tip receive equalities, its old mate
is released, and charge is unchanged. The recipients have opposite
signs and hence differ. Guard $i$ and any different-owner spare port
$z$. Testing all $i$, with the spare guard absent or at an
opposite-sign non-sibling port $z$, gives $11{,}520$ profiles.
Exactly $256$ fail, $64$ for each ordered pair
\begin{equation}\label{eq:strip-private-exceptions}
 (0,2),\quad(1,3),\quad(4,6),\quad(5,7).
\end{equation}
Thus \emph{every} active port in the same exterior signing is either
a negative terminal $a$ with spare $c$, or a positive terminal $b$
with spare $d$, at its own end. The four possible sources and targets
are distinct, no target or retired port is a source, and the map to
spares is injective. In particular all targets are passive.

We need only negative growth through $(a,c)$. After one negative
cell, repair a positive exception by flipping $b$, its private
negative midpoint, and $d$. Charge increases by two and $b$ stays
free in $F$. The recipients are the positive spare $w$ of $d$
and the midpoint's positive nonport far tip. Both are free, by
passivity of $d$ and privacy, and distinct by square-freeness.

The cap request flips $b,d$, guards $d$ and any port $w$, and has
excess $-2$. A port $w$ can be only one of the other three positive
terminals. All $63\cdot2\cdot4=504$ requests succeed for
$0\leq L,R\leq7$ and $L+R>0$; padding preserves positive length.

At the initial seed, complement all signs and relabel by
\[
 \pi=(z_1\ z_2)(z_4\ z_5)(z_6\ z_7)(z_8\ z_9),
\]
fixing $z_0,z_3$ and transporting exterior labels with their
incidences. This preserves the seed edges and signed boundary data:
$(a,b,c,d)_L$ becomes $(b,a,d,c)_R$, and conversely. A positive
exception $(b,d)$ therefore becomes a negative pair $(a,c)$ at the
opposite end.

The transformed body differs from the displayed native signing exactly
on $z_0,z_1,z_2,z_3$. Choose the other sink of this same fork to
restore that signing; the pair retains charges $\pm2$ and cost $c_0$.
This last change is confined to the seed body. The complemented
exterior, its port signs and free or saturated status, and the selected
private midpoint stay fixed. The same vertices therefore supply
negative growth with passive spare $c$.

\subsection{The first return and termination}

It remains to check that a negative growth step has exactly the
physical boundary used by the cap calculation. Before growth,
$V=a$ and $J=c$ are distinct free ports, each with one body neighbour.
The saturated midpoint $M$ is not a port and has no old body edge;
its old mate and free proper tip are $b',a'$. Thus the added internal
edges are exactly \eqref{eq:strip-cell}: an edge $JM$ is impossible
because both ends are positive and $J$ is free in $F$, and simplicity
excludes duplicate edges.

Remove $a,c$, retain $b$ as $c'$, retire $d$, and add $a',b',d'$;
earlier retired slots keep their owners. The saturated $b'$ cannot be
an old free port, nor can $a'$ by privacy; their signs differ.
The remaining neighbour $d'$ of $J$ is outside the old body, since
$J$ had one old seam. Simplicity excludes $d'=V$, signs exclude
$d'=M,b'$, and $d'=a'$ would give the square $J,V,M,a'$.

The only possible new coincidence is therefore
\begin{equation}\label{eq:strip-return}
 d'=h,
\end{equation}
where $h$ is one unconsumed negative port: the newly retired $d$,
an earlier retired port on either side, or a negative terminal at
the opposite end. Previously absorbed vertices are in the body and
have already been excluded. There can be neither another return to
the body nor a simultaneous merger of two pairs.

\input{figures/first-return}

At a return (Figure~\ref{fig:first-return}), $h$ has two body incidences and one exterior neighbour
$w$, positive by old freeness. Were $w$ previously saturated, $h$
would be another active negative port with spare $J=c$, contradicting
the simultaneous injectivity from \eqref{eq:strip-private-exceptions}.
Thus $w$ is free. Flipping only $h$ creates just $hw$ and increases
exterior charge by two. Both seams at $h$, and any seam at $w$,
must be proper.

The return request puts code $2$ at both occurrences of $h$: the
new $d'$ and its old slot. If $w$ is a port, it also receives code
$2$. All other codes are native and the excess is $-2$. Test either
grown end of positive length, with $h$ at either opposite-end negative
terminal or one marked retired slot on either side, and with $w$
a nonport or any of the four positive terminals. Shortening unmarked
gaps gives $10{,}720$ requests, all accepted. The occurrence at $d'$
is an endpoint condition; an old retired location of $h$ is the only
mark. This includes the slot retired on the present step.

The cap has charge $n-2$, cancelling the exterior charge $-n+2$.
Crucially, the two zero seam capacities at $h$ are imposed together:
after the slots are identified, $hw$ is its only monochromatic edge.
Padding preserves these guards and the charge at every length.

Without a return the new contacts are distinct and free: $a'$ was
free, $b'$ loses $M$, and $d'$ was free because $J$ was passive.
Old ports retain freeness. The terminal signs remain $(-,+,+,-)$,
one negative port is retired, exterior charge falls by one, and
the native sinks keep cost $c_0$. The owner path gives the next
pentagon and the birth argument gives \eqref{eq:strip-no-ss}. These
invariants hold for growth at either end in any order.

\begin{proof}[Proof of Lemma~\ref{lem:strip}]
Assume that $G$ has no $2$-bisection and start with the seed.
The passive and active repairs leave an exceptional pair. At the
seed, symmetry lets us choose a negative pair; after one negative
cell every positive exception is repairable. Hence a negative pair
must always grow. A first return gives a bisection. Every step
without a return preserves the invariant and absorbs exactly three
new physical vertices. Induction would therefore produce $10+3n$
distinct vertices of $G$ for every $n\geq0$, contradicting finiteness.
\end{proof}

%% file: figures/seed.tex
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=0.8cm,
  vertex/.style={circle,draw,fill=white,inner sep=0pt,minimum size=5mm},
  port/.style={rectangle,draw,fill=white,inner sep=0pt,minimum size=4.5mm},
  every node/.style={font=\small},line width=0.6pt]
  \fill[black!9] (0,1)--(-1.5,1.7)--(-2.5,0)--(-1.5,-1.7)--(0,-1)--cycle;
  \fill[black!9] (0,1)--(1.5,1.7)--(2.5,0)--(1.5,-1.7)--(0,-1)--cycle;
  \node[vertex,label=above:$z_0$] (z0) at (0,1) {$-$};
  \node[vertex,label=above right:$z_1$] (z1) at (-1.5,1.7) {$+$};
  \node[vertex,label=above left:$z_2$] (z2) at (1.5,1.7) {$+$};
  \node[vertex,label=below:$z_3$] (z3) at (0,-1) {$+$};
  \node[vertex,label=above:$z_4$] (z4) at (-2.5,0) {$+$};
  \node[vertex,label=above:$z_5$] (z5) at (2.5,0) {$-$};
  \node[vertex,label=below right:$z_6$] (z6) at (-1.5,-1.7) {$-$};
  \node[vertex,label=below left:$z_7$] (z7) at (1.5,-1.7) {$+$};
  \node[vertex,label=above:$z_8$] (z8) at (-4,0) {$-$};
  \node[vertex,label=above:$z_9$] (z9) at (4,0) {$+$};
  \node[port,label=left:$a_L$] (aL) at (-5,-1) {$-$};
  \node[port,label=left:$b_L$] (bL) at (-5,1) {$+$};
  \node[port,label=below:$c_L$] (cL) at (-2.5,-2.7) {$+$};
  \node[port,label=above:$d_L$] (dL) at (-2.5,2.7) {$-$};
  \node[port,label=right:$a_R$] (aR) at (5,-1) {$-$};
  \node[port,label=right:$b_R$] (bR) at (5,1) {$+$};
  \node[port,label=above:$c_R$] (cR) at (2.5,2.7) {$+$};
  \node[port,label=below:$d_R$] (dR) at (2.5,-2.7) {$-$};
  \draw (z0)--(z1) (z0)--(z2) (z0)--(z3)
        (z2)--(z5)--(z7) (z3)--(z6)--(z4)--(z8) (z5)--(z9)
        (z8)--(bL) (z6)--(cL) (z1)--(dL) (z9)--(aR) (z7)--(dR);
  \draw[line width=1.4pt] (z1)--(z4) (z3)--(z7)
        (z8)--(aL) (z9)--(bR) (z2)--(cR);
\end{tikzpicture}
\caption{The ten-site strip seed in its native signing. Circles are
body vertices; squares are its eight distinct exterior ports. Thicker
lines mark every displayed monochromatic edge. The two
shaded pentagons share the edge $z_0z_3$, and $z_8,z_9$ are pendant within the
body. At either end the ordered ports $(a,b,c,d)$ have signs
$(-,+,+,-)$; subscripts $L,R$ distinguish the ends. Their owners are
$(z_8,z_8,z_6,z_1)$ on the left and $(z_9,z_9,z_2,z_7)$ on the right.
The original star is centred at $z_0$ and has arms $z_1,z_2,z_3$.}
\label{fig:strip-seed}
\end{figure}

%% file: figures/strip.tex
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=0.85cm,
  vertex/.style={circle,draw,fill=white,inner sep=0pt,minimum size=5mm},
  port/.style={rectangle,draw,fill=white,inner sep=0pt,minimum size=4.5mm},
  absorbed/.style={vertex,double,double distance=1.1pt},
  every node/.style={font=\small},line width=0.55pt]
  \fill[black!10] (-1.3,1)--(0,0)--(2.2,0)--(2.2,2)--(0,2)--cycle;
  \draw[densely dotted,rounded corners] (-2.2,-2.6) rectangle (0.45,2.8);
  \node[align=center] at (-0.85,3.2) {old body};
  \node[vertex,label=left:$\bar V$] (oldV) at (-1.3,1) {$-$};
  \node[vertex,label=above:$Y$] (Y) at (0,2) {$+$};
  \node[vertex,label=below left:$X$] (X) at (0,0) {$+$};
  \node[vertex,label=left:$Z$] (Z) at (0,-2) {$+$};
  \node[absorbed,label=above:{$c=J$}] (J) at (2.2,2) {$+$};
  \node[absorbed,label=above right:{$a=V$}] (V) at (2.2,0) {$-$};
  \node[absorbed,label=above:$M$] (M) at (4.4,0) {$+$};
  \node[port,label=right:{$b=c'$}] (b) at (1.15,-1.1) {$+$};
  \node[port,label=right:{$d\ \text{(retired)}$}] (d) at (2.2,-2) {$-$};
  \node[port,label=right:$d'$] (dp) at (4.4,2) {$-$};
  \node[port,label=right:$b'$] (bp) at (6,0.85) {$+$};
  \node[port,label=right:$a'$] (ap) at (6,-0.85) {$-$};
  \draw (X)--(oldV)--(Y) (X)--(V)--(J) (V)--(M) (Z)--(d)
        (J)--(dp) (M)--(ap);
  \draw[line width=1.2pt] (X)--(b) (Y)--(J) (M)--(bp);
\end{tikzpicture}
\caption{A negative extension with positive owners $X,Y$: every right
extension and the third and later left extensions. The shaded pentagon
is $\bar VXVJY\bar V$, where $\bar V$ is the preceding $V$, or $z_5$
at the first right extension. Double circles mark the absorbed vertices
$V=a,J=c,M$; squares are exterior ports. The thick edges are exactly
the displayed monochromatic edges. The four added body edges are
$XV,YJ,VJ,VM$. The old port $b$ becomes $c'$, while $d$ stays at $Z$
and retires. The new terminals $(a',b',c',d')$ have signs $(-,+,+,-)$
and owners $(M,M,X,J)$. Other edges are omitted; the dotted outline
is not a graph edge.}
\label{fig:strip}
\end{figure}

%% file: figures/first-return.tex
\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line width=0.55pt,every node/.style={font=\small},
  owner/.style={circle,draw,inner sep=0pt,minimum size=5mm},
  port/.style={rectangle,draw,inner sep=0pt,minimum size=4.8mm}]
  \foreach \offset/\oldsign/\jsign/\hsign/\oldedge/\exterioredge/\stage in {
    0/\pm/+/-/dashed/thin/{Before the flip},
    6/-/-/+/solid/very thick/{After completing the body}} {
    \begin{scope}[xshift=\offset cm]
      \node[owner,label=left:$J$] (j) at (0,0.61) {$\jsign$};
      \node[owner,label=left:{old owner}] (old) at (0,-0.61) {$\oldsign$};
      \node[port,label=above:{$h=d'$}] (h) at (1.4,0) {$\hsign$};
      \coordinate (w) at (2.7,0);
      \draw (j)--(h);
      \draw[\oldedge] (old)--(h);
      \draw[\exterioredge] (h)--(w);
      \fill (w) circle (1.6pt) node[right] {$w^{+}$};
      \node at (0.95,-1.19) {\stage};
    \end{scope}
  }
\end{tikzpicture}
\caption{At the first return, the new slot $d'$ and the old port $h$ are
one vertex. The dashed seam is monochromatic exactly when the old
owner is negative. After $h$ flips,
$hw$ is monochromatic, so the completion must give both body neighbours
of $h$ the negative sign.}
\label{fig:first-return}
\end{figure}

%% file: sections/terminal.tex
\section{The terminal contradiction}\label{sec:terminal}

We classify proper exteriors, then repair a nearest matching edge.
A twelve-vertex rotation settles the remaining case.

\begin{theorem}[Terminal classification]\label{thm:terminal-classification}
Let $G$ be a finite simple connected bridgeless cubic graph with no
square, no intersecting or adjacent triangles, no pentagon meeting a
triangle, and no hexagon meeting two triangles. Then $G$ has a
$2$-bisection or is the Petersen graph.
\end{theorem}

Suppose that $G$ has no $2$-bisection and is not Petersen.
Its short-cycle exclusions permit the least-fork and boundary
arguments, as under Lemma~\ref{lem:host}. Choose a maximizing
component $K$ as in Lemma~\ref{lem:maximum-preservation}. Its
$x\geq2$ centres and arms form $U$; put $F=G-U$.

By Lemmas~\ref{lem:port-geometry} and~\ref{lem:passive}, every port
and its $F$-neighbours are free in $F$. A negative port has only
its matching seam. A positive port is physically free; if repeated,
it meets two mated arms and has a free nonport as its remaining
neighbour. These are the only repetitions, and each repeated port
still has only one matching capacity.

\subsection{The proper exterior}

If $F$ is proper, degree counting leaves only the following small bodies.

\begin{lemma}\label{lem:terminal-surplus}
If $F$ is properly coloured, then $G$ has a $2$-bisection or $G$ is
the Petersen graph.
\end{lemma}

\begin{proof}
If two arms $a,b$ of $C$ are mates, flip $C,a,k$, where $k$ is
the third arm. Their old sum is $-1$, so $Q$ increases by two.
The unchanged $b$ loses $a$ and acquires $C$; the other equalities
go to the free positive tips of $a,k$, distinct by square-freeness.
Thus two arms of a good centre cannot be mates.

Let $o$ be the number of shared arms, $\ell=3x-o$ the number of
distinct arms, and $j$ the number of matching edges between arms.
An arm has at most two owners, since it also has its mate, and two
centres cannot share two arms without forming a square. There are
$3x-2o$ positive and $\ell-2j$ negative outgoing incidences, counting
both seams at a repeated port. Since $Q(F)=\ell-x-2$, signed
degree counting gives
\begin{equation}\label{eq:terminal-surplus}
  3(\ell-x-2)=2\bigl(e_{++}(F)-e_{--}(F)\bigr)
                    +(3x-2o)-(\ell-2j),
  \qquad
  e_{++}(F)-e_{--}(F)=\ell-j-3.
\end{equation}
For proper $F$, $j=\ell-3$. Now $2j\leq\ell$ gives $\ell\leq6$,
and $\ell\geq3x/2$ gives $x\leq4$.

\emph{Four centres.} Here $o=\ell=6$ and $j=3$. The shared-arm
graph is $K_4$, with each edge mated to its disjoint edge. There
are no outgoing incidences, so connectedness gives $G=U$.
To identify Petersen explicitly, label the centres $1,2,3,4$,
send centre $i$ to $\{i,5\}$, and the arm on $ij$ to
$\{1,2,3,4\}\setminus\{i,j\}$. Adjacency is disjointness of
two-subsets of a five-set.

\emph{Three centres.} Simplicity and $\ell\leq6$ give $o=3$.
The shared arms are $e_{12},e_{23},e_{31}$, and each centre has
one private arm $a_i$. Each shared arm is mated to the private
arm at the third centre; any other choice mates two arms at
one centre. The three positive tips are distinct, since repetition
would require two private arms to be mates. In the order
\[
 C_1,C_2,C_3,e_{12},e_{23},e_{31},a_1,a_2,a_3
\]
use $\mathtt{--++--++-}$. The body charge changes from $-3$ to $-1$,
balancing the unchanged exterior of charge $+1$. The equalities,
including the two seams at $a_1,a_2$, form a matching.

\emph{Two centres with a shared arm.} Write $k$ for the shared
arm, $a_1,a_2$ for the other arms at $C$, and $b_1,b_2$ for those
at $D$. The arm $k$ has no internal mate, so $j=2$ forces the
matches $a_i b_i$, after relabelling. A repeated positive tip
would lie on one such pair, giving a triangle meeting the
pentagon $C,a_i,b_i,D,k$. Thus all four positive tips are distinct.
In the order
$C,D,k,a_1,a_2,b_1,b_2$, the word $\mathtt{--+-++-}$ replaces
charge $-3$ by $-1$. The only centre equalities are $Ca_1$ and
$Db_2$; the positive $a_2,b_1$ each have just their free positive
seam. The negative seam at $k$ is proper, and the exterior is unchanged.

\emph{Two centres with disjoint arms.} Label the arms $a_i,b_i$
with mates $a_i b_i$. Here $Q(U)=-4$ and $Q(F)=2$. A repeated
positive port $p$ meets an aligned pair, say $a_1,b_1$. A second
repeat would give a six-cycle meeting two triangles. Flip $p$
and use
\begin{equation}\label{eq:theta-cap}
  \mathtt{--+-+++-}
  \quad\hbox{on }C,D,a_1,a_2,a_3,b_1,b_2,b_3.
\end{equation}
Both parts are now balanced. The negative $p$ is proper to its
two positive arms and has at most one equality in $F$;
$a_1,b_1$ are mates, and all other equalities form a matching.

Suppose instead that the six positive ports are distinct. Signed
degree counting in each component $H$ of $F$ gives $3Q(H)$ equal
to its number of ports. If no component meets both stars, those
meeting the three $C$-side ports have total charge one. Flip them,
give $C$ sign $-$ and its arms $+$, and give $D$ sign $+$ and
its arms $-$. Body and exterior are balanced, with proper seams.

Otherwise choose a shortest path in $F$ between the two sides.
Its positive endpoints give old sum one, and it has no internal
port. Flipping it balances $F$. An extra port can receive equality
only at the first neighbour of its own side's endpoint; a later
contact shortens a cross-side path. An ordinary outside vertex
cannot receive twice: consecutive positions have opposite signs,
positions two apart give a square, and larger separations shorten
the path.

If a shortest path has endpoint indices $i\ne j$, give
both centres and just $a_i,b_j$ positive signs. Each centre then
matches its selected arm, those arms have proper altered seams
and proper partner edges, and every extra positive port has an
unchanged negative arm. If all shortest paths have equal indices,
there is no extra port contact, since replacing the adjacent
endpoint would give an equally short path with unequal indices.
Relabel that common index as $1$ and use \eqref{eq:theta-cap}.
\end{proof}

Recall from Lemma~\ref{lem:twins} that adjacent ports are opposite
contacts of one private arm. These rows are disjoint, and their
remaining exterior neighbours are nonports.

\subsection{A nearest matching edge}

Keep the labelled body $U$ and its signs fixed. A \emph{permitted
rephasing} of $F$ is an admissible recolouring preserving its charge,
number of matching edges, physical port signs, and port freeness in
$F$. By Lemma~\ref{lem:maximum-preservation}, every centre of $K$
stays good, every link of $K$ survives, and rerooting there
reconstructs a least fork of cost $m$. Thus the colouring still
qualifies, and maximality keeps $K$ a full component. Other
components need not be preserved.

Every permitted rephasing has an exterior matching edge by
Lemma~\ref{lem:terminal-surplus}. Over all permitted rephasings,
minimize the distance $d$ in $F$ from any port to any matched vertex.
This family is finite and nonempty. Every component of
$F$ meets a port by connectedness, and passivity gives $d\geq2$.
Choose a shortest path
\[
       p=v_0,v_1,\ldots,v_{d-1}=u,t=v_d.
\]
It is proper, only $p$ is a port, and every vertex before $t$ is free in $F$.

\begin{lemma}\label{lem:terminal-midpoints}
Each matched neighbour of $u$ has a free further proper neighbour,
which is a nonport. If $u$ has two such matched neighbours that
are mates, a path flip ending at either one releases the old match
at the omitted one before giving it the equality with $u$.
\end{lemma}

\begin{proof}
Suppose the further proper neighbour $v$ of $t$ is matched,
and let $r$ be the further proper neighbour of $v$. If $r$ is
matched, Lemma~\ref{lem:pinfree-sss} forces $tr$ to be its match:
these sites and their matches lie in $F$ and avoid the free pins
of every good claw rooted in $U$. Flip $t,v$. If $r$ is free,
their two old matches are replaced by $tu,vr$; otherwise $tr$
and the old match at $v$ are replaced by the same edges.
The recipients $u,r$ are distinct by signs and are nonports:
$u$ is internal, and passivity excludes a port at $r$.
This permitted rephasing places a match at distance $d-1$,
a contradiction.

If $t,w$ are mates at $u$, the same argument applies. In particular,
if the proper successor $r$ of $t$ and its successor $z$ were
matched, the raw lemma would force $z=w$, giving the square
$u,t,r,w$. On a path flip through $t$, the omitted $w$ loses
$t$ and acquires only $u$; its far tip cannot be an earlier
path vertex without shortening the distance to $w$.
\end{proof}

Call these matched neighbours the \emph{midpoints} of $u$.
There are one or two, since $u$ has a free predecessor.
For two nonmated midpoints $t,w$, flipping $u,t,w$ changes
charge by $2\sigma(u)$. Its recipients are the predecessor
and the two free far tips, distinct by square-freeness and
opposite in sign to the predecessor.

If $u$ is positive and its predecessor is a nonport, this is exact.
A negative predecessor port is physically matched to $U$, so
$u$ already has three matched negative arms with free positive
further tips. Mated arms give the folded repair; otherwise $u$
is a new good centre linked through the port's old mate.

If $u$ is negative, compensate its charge loss of two by flipping
an old good star, gaining four. For $d\geq3$ all three recipients
are nonports, so any star works. For $d=2$, avoid the owner of
a unique predecessor, or both owners of a repeated one. This
is possible for $x\geq2$ and $x\geq3$, respectively. A star
hits each other positive tip at most once by square-freeness,
including any shared good centre, which was free. Its tips
cannot be nonport recipients of the three-site move.

The exception has $d=2$, repeated predecessor $p$, and $K=\{C,D\}$.
Let $a,b$ be their arms at $p$, and $A,J$ and $B,L$ their other
arms. Then $ab$ is an old match. Mated $t,w$ would form a
triangle adjacent to $a,b,p$; a further shared arm would give
a pentagon meeting that triangle.

The remaining links
are zero, one or two cross matches between $\{A,J\}$ and
$\{B,L\}$. For one or two, label them $AB,JL$ and use the
following words, with $0=-$ and $1=+$.
\[
\begin{array}{c|c|l}
 \text{additional matches}&
 \text{word on }C,D,a,b,A,J,B,L,p,u,t,w&
 \text{internal equalities}\\ \hline
 AB&\mathtt{001111010100}&ab,DB\\
 AB,JL&\mathtt{001101100011}&CA,DL,ab,pu
\end{array}
\]
Both words replace five positive sites by six. In the first,
$t,w$ release their positive mates and hit distinct free negative
tips; in the second they keep their matches. Each moved private
arm hits only its free positive tip. A duplicate tip would give
a six-cycle through $C,D$ meeting two triangles. Both repairs
are exact; the case with no additional match remains for
Section~\ref{sec:twelve-rotation}.

\subsection{The one-midpoint path and its boundary contacts}

Flip the path through one midpoint, omitting its mate if present
as in Lemma~\ref{lem:terminal-midpoints}. Every ordinary recipient
in $F$ is free and receives at most once: successive path signs
are opposite, separation two gives a square, and larger separation
shortens the path within $F$. An extra port must touch $v_0$
or $v_1$, since a later contact shortens the port-to-match path.
Cubicity permits at most one extra contact at $v_1$.

Choose an owner $C$ at $p$ and work in its balanced star exterior.
Put $s=\sigma(p)$. For even $d$, the path has old sum $s$;
give the arms sign $s$ and $C$ sign $-s$, balancing the exterior
charge $-2s$ with cap charge $2s$. For odd $d$, the path has
sum zero; give $C$ and the arm at $p$ sign $s$, and the other
arms $-s$. This cap is balanced.

In both cases the row at $p$ is uniformly $-s$ with arm sign $s$.
By Lemma~\ref{lem:twins}, an adjacent port at $v_0$ is its sibling:
its seam is proper if it receives a match, and a negative sibling
releases its old arm match on the same move.

For repeated $p$, either owner works: the other arm loses its
mate at the changed arm and takes the now negative $p$.
Since $p$ has no spare $F$ edge, this is its only match.
An extra positive port $h$ at $v_1$ not owned by $C$ keeps
its proper seams, even with two owners, and can accept one
equality. The remaining cases use the original colouring.

\emph{Negative $p,h$.} For $d>2$, flip $p,v_1,h$, of old sum
$-1$. Their old matches to $U$ disappear; their positive spares
are physically free and distinct by square-freeness. The third
recipient $v_2$ is a free nonport of the opposite sign.
For $d=2$, $v_1$ already has matched negative arms $p,h,t$
with free positive tips, giving a folded repair or a new
good centre linked to $K$.

\emph{Positive $p,h$ at one centre.} Let their distinct arms at
$C$ be $A,B$, with third arm $k$. For $d>2$, flip $p,v_1,h$
and the star of $C$, changing charge by $-2+4$. Their seams
to the changed arms $A,B$ are proper. A negative sibling
releases its arm match before taking the new equality; a
repeated port's other incident arm releases its old mate
and takes the flipped port.
Negative spares are distinct by square-freeness. The free positive
tip of $k$ differs from $p,h$ by square-freeness and is not
the nonport $v_2$.

For $d=2$, put $u=v_1$. The six-cycle $C,A,p,u,h,B,C$
allows at most one of $p,h$ to be repeated. First suppose
both are unique. Choose an overlapping centre $D$ if one
exists. Its shared arm must be $k$, since $A,B$ have exterior
positive tips. If $N,L$ are its other arms, the further matches
are none, $AN$, or $AN,BL$, after relabelling.

Without an overlap, connectedness of $K$ supplies a matching-linked
$D$. Choose a link at $A$ or $B$ if possible, otherwise at $k$.
The repairs are as follows.
\begingroup
\setlength{\arraycolsep}{3.5pt}
\renewcommand{\arraystretch}{1.12}
\begin{equation}\label{eq:terminal-shallow-caps}
\begin{gathered}
\begin{array}{l|ccccccccccc|l}
\text{Shared arm}&C&A&p&u&h&B&k&t&D&N&L&\text{equalities}\\\hline
\text{no further match}&-&+&-&+&-&+&+&-&-&+&+&\varnothing\\
AN&-&-&+&+&-&+&+&-&-&+&+&CA,pu\\
AN,BL&-&-&+&-&+&+&+&+&-&+&-&CA,DL,hB\\
\end{array}
\\[5pt]
\begin{array}{l|cccccccccccc|l}
\text{Other configurations}&C&A&p&u&h&B&k&t&D&N&L&R&\text{equalities}\\\hline
\text{no overlap; }AN&+&+&-&+&+&-&-&-&-&-&+&+&CA,DN,uh\\
\text{no overlap; only }kN&-&+&-&+&-&+&+&-&-&-&+&+&DN\\
p\text{ repeated on }AN&+&-&-&+&+&-&-&-&-&+&+&+&Ap,uh\\
\end{array}
\end{gathered}
\end{equation}
\endgroup
The final columns list internal equalities. In the second group
$D$ has arms $N,L,R$. Every row increases charge by two.

The negative spares of switched $p,h$ and the far tip of a
switched $t$ are pairwise distinct by squares through $u$.
A negative sibling releases its old arm match simultaneously.
Moved $D$ arms have distinct free positive tips by square-freeness;
a tip that is another good centre was physically free.

In the $AN$ row, extra matches from $B,k$ to $L,R$ disappear
when their $D$ endpoint changes. An unchanged negative arm
cannot give a second hit to a shared positive tip. In the
$kN$-only row, a repeated tip at $k$ can belong only to its
unchanged mate $N$, not to $L$ or $R$.

If one port is repeated, choose it as $p$; both are equally
near. Its arms $A$ at $C$ and $N$ at $D$ are mates. A further
overlap would give a pentagon meeting the triangle $A,N,p$.
The last table row keeps $B,k$ negative, pays further matches
to $L,R$, and leaves $h$ and its spare unchanged.

The moved tips of $L,R$ differ from each other, from $p$
(whose incidences are $A,N$), from unique $h$, and from
the old mate of $t$ (matched, whereas the tips were free).
Negative nonport recipients have no incidence with $U$.
Thus every table row is admissible on physical vertices.

\subsection{The twelve-vertex rotation}\label{sec:twelve-rotation}

It remains that $x=2$, positive $p$ meets the mated arms $a,b$
of $C,D$, these centres have no further link, and negative $u$
next to $p$ has two nonmated positive midpoints $t,w$.
Let $T$ consist of the triangle $a,b,p$, its outer neighbours
$C,D,u$, and their other two neighbours each. Label its
triangle vertices $T_i$, their outer neighbours $O_i$, and
the leaves at $O_i$ by $L_{i1},L_{i2}$. Put $E=G-T$.

The four $C,D$ leaves have distinct negative mates and free
positive tips; repeated tips would require another matching
link. The positive mates of $t,w$ are distinct and cannot
be those free tips. Their negative proper tips differ by
square-freeness and, being nonports of the original $F$,
cannot be old mates at $U$.

No proper edge joins a $C,D$ leaf to matched $t$ or $w$,
since that leaf's positive tip was free. This accounts for
every body incidence and gives twelve distinct contacts,
one of each sign at every leaf. Since $Q(T)=-2$, the exterior
$E$ is balanced and its twelve contacts are free.

Choose a majority sign $r$ on the triangle and its exceptional
vertex. Give $O_i$ the opposite sign to $T_i$, and its leaves
the opposite sign to $O_i$. These six native phases each have
charge $2r$ and seven equalities in or across $T$: one triangle
edge and one seam on each mixed leaf row.

The outer vertices at the two majority triangle vertices are good
centres of sign $-r$, linked by their mated central arms. Deleting
either star leaves charge zero, removes three matches, and gives
three mixed rows with distinct free contacts. Thus it reconstructs
a least fork. Complement for $r=+1$ to obtain positive centres
and total charge $-2$. Each phase qualifies for the same maximum
$x=2$, so its selected pair is a full component.

\input{figures/rotation}

For each contact, choose a phase making its outer owner a good
centre of the same sign. After complementing if needed, it is a single
proper positive port. A matched $E$-neighbour would remain
matched on deleting the two stars, contradicting positive
passivity. All twelve contacts are therefore passive in $E$.

Every admissible rephasing of $E$ preserving charge, matching
count, contact signs and contact freedom recreates these six
phases at the same cost. Thus the argument persists, though
the original two centres need not survive in each phase.

The following repairs change only $T$ and the indicated contacts.
Number its vertices $0,\ldots,11$, with edges
\begin{equation}\label{eq:twelve-edges}
 \begin{split}
 E(T)=\{&(0,1),(1,2),(2,0),(0,3),(1,4),(2,5),\\
        &(3,6),(3,7),(4,8),(4,9),(5,10),(5,11)\}.
 \end{split}
\end{equation}
Contact $i\in\{0,\ldots,11\}$ lies at leaf
$a(i)=6+\lfloor i/2\rfloor$, has sibling
$i^*=i\mathbin{\mathrm{xor}}1$ and old sign $s_i=(-1)^i$.
Reversing all signs gives the same test. A \emph{guarded}
contact must have a proper seam, since it may have an equality
in $E$. For flipped contacts $X$ and guarded contacts $H$,
let $\mathcal C(X,H,q)$ assert that some
$z\in\{-1,1\}^{12}$ satisfies
\begin{align}
 \sum_vz_v&=q,\label{eq:cap-predicate}\\
 z_{a(i)}&\ne s_i(-1)^{[i\in X]}&& (i\in H),\notag\\
 \sum_{w:vw\in E(T)}[z_v=z_w]
 +\sum_{i:a(i)=v}[z_v=s_i(-1)^{[i\in X]}]&\leq1
 &&(v\in V(T)).\notag
\end{align}
Here $[\mathcal A]$ is one or zero according as the
assertion $\mathcal A$ holds or fails.

\begin{lemma}[Twelve-vertex completion table]\label{lem:twelve-tables}
The following assertions hold.
\begin{enumerate}
\item For each contact $i$ and each $q\in\{0,2s_i\}$,
 $\mathcal C(\{i\},\{i,i^*\},q)$ holds.
\item For contacts $i,j$ in different leaf rows,
 $\mathcal C(\{i,j\},\{i,i^*,j,j^*\},s_i+s_j)$ holds.
\item For three contacts of equal sign $s$ in different
 leaf rows, two can be flipped so that the body has
 charge $2s$, with all three contacts and the siblings
 of the two flipped contacts guarded.
\item If $E$ has an edge between contacts in different
 leaf rows, there is an admissible change of $T$ and
 of at most three contacts that balances the whole graph.
\end{enumerate}
\end{lemma}

\begin{proof}
Enumerate the $2^{12}=4096$ body signings and retain exactly
those satisfying \eqref{eq:cap-predicate}. The first three
assertions give $24$ single-contact, $60$ different-row
unordered-pair and $40$ same-sign triple queries. For each
triple, try all three choices of unflipped contact. Every
query succeeds. The unaltered boundary admits charges
$-4,-2,2,4$, three words each, but no zero-charge word.

For (4), flip the opposite ends $i,j$ of a cross-row edge,
guard them and any spare that is a contact, and test charge
zero. Each spare is free in $E$, and their signs are opposite.
Represent a spare by its contact index or a single noncontact
symbol. Listing the positive endpoint first gives $1080$
profiles. Exactly $240$ fail; the test verifies that both
spares in every failure are contacts on rows different
from their adjacent endpoint.

The contact-induced graph has maximum degree two. If no edge
repair succeeds in a component containing a cross-row edge,
the failure condition forces every adjacent edge to cross
rows too. The component is therefore an alternating cycle
of cross edges, with at most twelve distinct vertices and
no square. Enumerate its remaining possibilities as follows.
\begin{enumerate}
\item Generate simple alternating cycles of distinct contact
indices of lengths $6,8,10,12$, modulo reversal and rotation.
Retain a cycle only when each edge, with its preceding and
succeeding indices, gives a failed profile.
\item Add the cycle and all twelve seams to \eqref{eq:twelve-edges}.
Discard only partial graphs with a square, intersecting or
adjacent triangles, a pentagon meeting a triangle, or a
hexagon meeting two triangles.
\item For each retained cycle and each interval $X$ of three
consecutive vertices, compute the contact matching degrees
after flipping $X$. Reject degrees exceeding one; guard
every degree-one contact and test
$\mathcal C(X,H,2\sum_{i\in X}s_i)$.
\end{enumerate}
The $162$ retained cycles comprise $112$ of length six,
$18$ of length eight and $32$ of length twelve. Each has
a successful interval. These tests use only integer sums,
equality comparisons and the specified finite enumerations;
they impose no bound on $|G|$.

For physical admissibility, an ordinary spare receives at
most one equality in a two-contact flip, and the spares
have opposite signs. In a retained cycle both exterior
incidences of each contact lie on the cycle, so a
three-contact flip has no ordinary outside recipient.
The predicate counts all contact and body equalities,
and its body charge cancels the exterior change.
\end{proof}

\emph{Proper $E$.} Some path joins different leaf rows;
otherwise a leaf and the exterior components meeting its
contacts attach to the rest only by its edge to the outer
vertex, a bridge. Choose a shortest such path. Length one
is covered by Lemma~\ref{lem:twelve-tables}(4).

An internal contact shortens a different-row subpath. At
length at least three, a third-row contact at an internal
vertex likewise shortens a path to an endpoint. A contact
spare on an endpoint's row is its sibling. Flip the path
and use the two-row query: opposite endpoint signs give
old sum zero, and equal signs $s$ give old sum $s$, paid
by body charge $s_i+s_j$.

At length two, the middle may meet a third contact of the
same sign $s$ on a third row. Flip the middle vertex and
the two contacts selected by the triple query; their old
sum is $s$, so the exterior change is $-2s$. The cap has
charge $2s$ and guards their siblings and the remaining contact.
Ordinary recipients receive at most once by the preceding
shortest-path and square argument.

\emph{Matched $E$.} Over admissible rephasings preserving
charge, matching count, contact signs and contact freedom,
minimize the distance from any contact to any matched vertex.
Every native phase still qualifies after complementing if needed,
so phase-specific passivity gives $d\geq2$.
Lemma~\ref{lem:terminal-midpoints} applies: the matched sites
and their matches lie in $E$, outside the body and the free
pins of every selected good claw. Take a nearest path
$p=v_0,\ldots,u,t$ and put $s=\sigma(p)$.

With one midpoint, use the path flip and single-row query
of charge zero or $2s$ according to parity, guarding $p$
and its sibling. Extra contacts can touch only $v_0,v_1$;
cross-row adjacency is excluded, so at $v_0$ only the
guarded sibling can occur.

An extra contact $h$ at $v_1$ has sign $s$ and a different
leaf row. For $d\geq3$, flip $p,v_1,h$ and use the two-row
query of charge $2s$. The recipient $v_2$ is a free
noncontact, and the two contact spares are free or guarded
siblings.

For $d=2$, choose a native phase making the outer owners
of $p,h$ good centres of sign $-s$. If their owner is the
same, choose any other outer vertex as the second centre.
The total charge is $2s$; $p,h$ match their sign-$s$ leaves,
while $t$ keeps its match in $E$.

Their further tips are physically free: a contact spare is
a noncontact or a sibling with proper leaf seam, and the
far tip of $t$ is a noncontact. Thus $v_1$ is a third good
centre of sign $-s$, linked through a port--leaf matching
edge, contrary to $x=2$ after complementation if needed.

For two nonmated midpoints and $d\geq3$, flip $u,t,w$.
Its charge change $2\sigma(u)$ is balanced by a native
phase of opposite charge; all three recipients are free
noncontacts. For mated midpoints, use the one-midpoint path:
the omitted midpoint loses its mate before taking $u$,
and earlier extra contacts are treated as above.

Finally, for two midpoints at $d=2$, choose a phase making
the owner of $p$ good of sign $-s$. The three arms $p,t,w$
of $u$ are matched, of sign $s$, with free further tips.
Nonmated $t,w$ make $u$ a third linked good centre.
If they are mates, flip $u,t,p$. Their old sum $s$ cancels
the phase's charge $2s$. The unchanged $w$ loses $t$ and
takes $u$; $p$ loses its leaf and takes its free spare;
$t$ takes its free noncontact far tip. The last two
recipients differ by the square through $u,p,t$.

\begin{proof}[Conclusion of the proof of
Theorem~\ref{thm:terminal-classification}]
The preceding cases give a $2$-bisection, a component exceeding
the chosen maximum, or the closed Petersen graph. Each contradicts
our assumptions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Lemma~\ref{lem:host} a smallest counterexample satisfies all the
short-cycle restrictions. Theorem~\ref{thm:terminal-classification}
identifies it as Petersen, contrary to its choice.
\end{proof}

%% file: figures/rotation.tex
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1.13cm,y=1.13cm,
  rv/.style={circle,draw,inner sep=1pt,minimum size=7mm,font=\scriptsize},
  rplus/.style={rv,fill=orange!18},
  rminus/.style={rv,fill=blue!12},
  rgood/.style={rminus,double,double distance=1pt},
  rport/.style={rectangle,draw,fill=white,inner sep=0pt,
                minimum size=4.5mm,font=\small},
  rproper/.style={draw=black!55,line width=.6pt},
  rmatch/.style={draw=red!65!black,line width=1.5pt}]
  % Triangle signs are (+,+,-): the representative has r=+1.
  \foreach \i/\a/\sgn/\osgn/\ts/\os in
    {1/210/+/-/rplus/rgood,2/330/+/-/rplus/rgood,
     3/90/-/+/rminus/rplus}{
    \node[\ts] (rt\i) at (\a:.9)
      {$\begin{array}{@{}c@{}}T_{\i}\\\sgn\end{array}$};
    \node[\os] (ro\i) at (\a:2)
      {$\begin{array}{@{}c@{}}O_{\i}\\\osgn\end{array}$};
    \draw[rproper] (rt\i)--(ro\i);
    \foreach \j/\offset in {1/-17,2/17}{
      \pgfmathsetmacro{\la}{\a+\offset}
      \node[\ts] (rl\i\j) at (\la:3.1)
        {$\begin{array}{@{}c@{}}L_{\i\j}\\\sgn\end{array}$};
      \draw[rproper] (ro\i)--(rl\i\j);
      \node[rport] (rp\i\j) at ({\la-6}:4.02) {$+$};
      \node[rport] (rn\i\j) at ({\la+6}:4.02) {$-$};
      \ifnum\i=3
        \draw[rproper] (rl\i\j)--(rp\i\j);
        \draw[rmatch] (rl\i\j)--(rn\i\j);
      \else
        \draw[rmatch] (rl\i\j)--(rp\i\j);
        \draw[rproper] (rl\i\j)--(rn\i\j);
      \fi
    }
  }
  \draw[rmatch] (rt1)--(rt2);
  \draw[rproper] (rt1)--(rt3)--(rt2);
  \node[font=\small,align=center] at (0,-2.3)
    {$Q(T)=+2$};
\end{tikzpicture}
\caption{One of the six phases of the twelve-vertex body: $r=+1$
and $T_3$ is exceptional. Circles are the twelve body vertices;
squares are the twelve distinct contacts in $E$, whose further edges
are omitted. Each leaf has one contact of each sign. The seven thick
edges are exactly the monochromatic edges in or across the body:
$T_1T_2$ and one seam at each leaf. The double circles mark the two
minority good centres $O_1,O_2$, linked through their mated arms
$T_1,T_2$. Moving the exceptional triangle vertex and reversing the
body signs gives all six phases; every contact row remains mixed.}
\label{fig:twelve-rotation}
\end{figure}

%% file: sections/ando.tex
\section{The sharp Strong Ando bound}\label{sec:ando}

Abreu, Goedgebeur, Labbate and Mazzuoccolo formulated the Strong
Ando conjecture: every cubic graph has a bisection into isomorphic
induced linear forests \cite[Conjecture~2.17]{abreu}. Das,
Pokrovskiy and Sudakov proved the original Ando conjecture, which
asks for isomorphic induced parts, for all sufficiently large
connected cubic graphs \cite[Theorem~1.3]{dps}. 

Let $\lambda(G)$ be the smallest possible largest component order
in a bisection into isomorphic induced linear forests; isolated
vertices count as paths. Set $\lambda(G)=\infty$ when no such
bisection exists.

\begin{corollary}\label{cor:ando}
For every finite simple connected bridgeless cubic graph $G$,
\[
 \lambda(G)=
 \begin{cases}
 1,&\text{if $G$ is bipartite},\\
 4,&\text{if $G$ is the Petersen graph},\\
 2,&\text{otherwise}.
 \end{cases}
\]
\end{corollary}

\begin{proof}
For a bisection $A\sqcup B$, cubicity gives
\[
 3|A|=2e(A)+e(A,B),\qquad
 3|B|=2e(B)+e(A,B).
\]
Thus $e(A)=e(B)$. In a $2$-bisection, the two induced matchings
have equally many edges and isolated vertices, so are isomorphic.
This implication is due to Abreu et al.\ \cite[Proposition~2.3]{abreu}.
Theorem~\ref{thm:main} now gives $\lambda(G)\le 2$ outside Petersen.
Equality $\lambda(G)=1$ characterizes bipartite graphs, whose parts
have equal size by cubicity.

For Petersen, label the outer cycle $u_i$, its spokes $u_i v_i$ and its
inner edges $v_i v_{i+2}$, with indices modulo five. The path
$u_0u_1u_2u_3$ and the isolated vertex $v_4$ form one class. The
complement induces the path $v_2v_0v_3v_1$ and the isolated vertex $u_4$.
Thus each class is $P_4\sqcup K_1$. The known exclusion of an isomorphic
bisection with components of order at most three gives equality
\cite[Observation~4.3]{abreu}.
\end{proof}

%% file: sections/rooted.tex
\section{Two pieces joined by a bridge}\label{sec:rooted}

A bridge in a cubic graph separates two pieces of odd order. To
obtain a $2$-bisection, it suffices to colour each side admissibly,
balance the vertices away from its bridge endpoint, and give the two
endpoints opposite signs.

A \emph{shore} is a finite simple connected bridgeless graph with one
degree-two vertex $r$, its root, and all other vertices of degree three.
Deleting the unique bridge of a cubic graph gives two shores.
In any graph with a distinguished vertex $r$, a \emph{rooted colouring}
is admissible and balances the vertices other than $r$. Given such a
colouring on each shore, reverse one if necessary so their roots have
opposite signs. The bridge is then proper and the unit charges cancel.

To recover rooted colourings from the universal one-bridge assertion,
join a shore to the subdivision vertex $s$ of an edge $xy$ of $K_{3,3}$.
In every admissible colouring of $K_{3,3}-xy$,
the bipartition classes are monochromatic and opposite
\cite[Lemma~7]{emt}: each nonterminal opposes the other class's
majority, and each terminal sees two opposite-class nonterminals.
The subdivided shore therefore contributes exactly $\sigma(s)$,
and $s$ already has a like neighbour. Any $2$-bisection forces
$\sigma(r)=-\sigma(s)$ and balances the original shore outside $r$.
Thus the universal assertions are equivalent. We prove the rooted
assertion for cycle-permutation cores by construction, and for
bridgeless vertex-transitive cores using Theorem~\ref{thm:main} and
the Petersen construction. For a general shore the question remains open.

Each one-bridge graph $G$ covered here also has $\lambda(G)=2$.
Indeed, a $2$-bisection gives isomorphic matchings by the degree count
in Corollary~\ref{cor:ando}. A cubic bipartite graph has no bridge:
if $X,Y$ were the bipartition classes on one side of a bridge, counting
internal edges from each class would give $3(|X|-|Y|)=\pm1$.

For a shore $H$ with root neighbours $u,v$, a balanced admissible colouring
of $H-r$ extends precisely when $u,v$ agree or at least one is free.
Here \emph{free} means having no like-coloured neighbour in the current
graph. Give agreeing ends an opposite root; for opposite ends, give
it the sign of a free end. Failure to extend a specified colouring
does not imply failure of the rooted assertion.

In a three-edge-colourable cubic graph every prescribed subdivision
admits a rooted colouring. Put the edge in one colour class and
alternate vertex signs on the even cycles formed by the other two.
The old vertices are balanced and both terminals are free after deletion.

\subsection{Prescribed subdivisions and chains}
A \emph{cycle-permutation graph} consists of two disjoint $n$-cycles,
$n\ge3$, joined by a perfect matching. The unrooted bisection construction using
one monochromatic edge per odd cycle is due to Abreu et al.
\cite[Proposition~2.8]{abreu}. We control every prescribed subdivision, including Petersen,
independently of Theorem~\ref{thm:main}.

\begin{theorem}\label{thm:permutation}
The subdivision of any prescribed edge of a cycle-permutation graph
admits a rooted colouring. Two such subdivided graphs, joined by a bridge at
their roots, admit a $2$-bisection.
\end{theorem}

\begin{proof}
The three-edge-colouring construction covers even $n$, and also the
case of adjacent vertices with adjacent mates: replacing those two
cycle edges by their joining edges gives an even Hamiltonian cycle,
whose complement is a perfect matching.

Let $n$ be odd. For a marked cycle edge, alternate on the even
subdivided cycle with $r$ positive. The mates of its $(n+1)/2$
negative old vertices contain an adjacent pair on the other cycle.
Give that pair positive signs and alternate elsewhere. This positive
\emph{defect} is the sole monochromatic cycle edge; its endpoints
have negative mates. The cycles have charges zero and one, so
deleting the positive root leaves balance.

For a marked joining edge, assume no adjacent mates. Write the
matching $A_iB_{p(i)}$, with indices modulo $n$, and define
$\varepsilon(d)=+1$ for odd representatives in $\{1,\ldots,n-1\}$,
and $-1$ for even representatives. Then
$\varepsilon(-d)=-\varepsilon(d)$. With a defect at $i,i+\alpha$,
$\alpha=\pm1$, position $k\ne i$ has the sign of $i$ exactly when
$\varepsilon(k-i)=\alpha$.

Choose a central edge $A_iB_j$, $j=p(i)$, a positive defect
$A_iA_{i+\alpha}$ and a negative defect $B_jB_{j+\beta}$.
Alternating elsewhere balances the cycles. Their far endpoints
have proper matching edges precisely when
\begin{equation}\label{eq:perm-directions}
 \alpha=\varepsilon(p^{-1}(j+\beta)-i),\qquad
 \beta=\varepsilon(p(i+\alpha)-j).
\end{equation}
The central endpoints have opposite signs, and vertices off the
defects can acquire a like neighbour only along their joining edges.
Since adjacent mates were excluded, only the central joining edge
meets both defects. Every other joining edge can be subdivided:
agreeing ends take an opposite root; opposite ends include an endpoint
off the defects, free after deletion.

Put $s_i=\varepsilon(p(i+1)-p(i))$ and
$t_j=\varepsilon(p^{-1}(j+1)-p^{-1}(j))$.
The second equation's values at $\alpha=+1,-1$ are
$s_i,-s_{i-1}$. At a transition of $s$ they agree: choose that
$\beta$, then obtain $\alpha$ from the first equation. A transition
of $t$ works symmetrically. A nonconstant cyclic sequence has at
least two transitions, allowing a central edge other than the
prescribed one. If both sequences are constant and equal,
the equations reduce to $\alpha=t\beta$, $\beta=s\alpha$ and
are soluble at every central edge.

For opposite constants, reverse one cycle if necessary to obtain
$s=-1,t=+1$, and label the marked edge $A_0B_0$. Set
$k=p(1)$ and $q=p^{-1}(k-1)$. Then $k$ is positive and even.
Since $A_0,A_1$ have nonadjacent mates, $k\ne n-1$. Thus
$2\le q\le n-1$, and $t_{k-1}=\varepsilon(1-q)=+1$. The representative $n+1-q$
is therefore odd, so $q$ is odd.
Use positive defect $A_0A_1$ and negative defect $B_{k-1}B_k$.
The endpoints $A_1,B_k$ are mates, while $B_{k-1}$ has positive
mate $A_q$. The last endpoint $A_0$ loses its marked edge.
Since the distance $n-k+1$ from $k-1$ to $0$ is even, $B_0$
is positive like $A_0$. A negative root completes the colouring;
the old cycles retain opposite unit charges. Finally, reverse
one rooted colouring if necessary and join opposite roots.
\end{proof}

Free terminals also allow chains of these pieces.
\begin{proposition}\label{prop:chain}
Deleting any edge of a cycle-permutation graph leaves a balanced
admissible colouring with a free terminal. For a defining cycle
edge, either nominated terminal can be made free. Joining any
finite chain of these pieces, then adding a root adjacent to its
two outer terminals, admits a rooted colouring.
\end{proposition}

\begin{proof}
Three-edge-colourability gives two free terminals. For joining edges,
the preceding defect construction leaves one endpoint off both
defects; in the opposite-constant case this is $B_0$, since
$2\le k\le n-1$.

For a cycle edge write $n=2h+1$. In the preceding construction
let $S$, of size $h+1$, comprise vertices whose mates are negative,
and label the nominated terminal's mate $0\in S$. A positive
defect makes $0$ negative exactly on edges
$12,34,\ldots,(2h-1)(2h)$. The complementary edges are the two
through $0$ and $h-1$ disjoint edges. If none lies inside $S$,
both neighbours of $0$ are absent and $|S|\le1+(h-1)$,
a contradiction. Choose such a complementary defect inside $S$;
then $0$ is positive and the nominated negative terminal is free.

Orient successive piece colourings so every join is proper. Root
insertion fails only for opposite matched outer terminals. Then
the first piece has a free right terminal and the last a free left
terminal. Some join has two free ends: otherwise freeness of each
right terminal forces the next right terminal free, contradicting
the last matched outer terminal. Reverse all pieces beyond that
join. It accepts its sole new equality, the outer terminals now
agree, and each piece remains balanced. Insert an opposite root.
A single piece already has a free terminal.
\end{proof}

\subsection{An odd factor cycle with chords}
The cycle-edge construction tolerates matching chords on the odd cycle.

\begin{proposition}\label{prop:odd-phase}
Let $H$ be a shore and let $M$ be a perfect matching of $H-r$.
Suppose $H-M$ has exactly one odd cycle $C$ and that its root cycle
$R$ is even. Alternate signs on all even cycles, with $r$ positive.
Let $P,N$ count the vertices of $C$ whose matching mates lie outside
$C$ and have positive, respectively negative, sign. If $N>P$, at
least $N-P$ edges of $C$ can serve as its unique positive monochromatic
cycle edge, producing a rooted colouring in which $r$ is free.
\end{proposition}
\begin{proof}
Write $m=|C|$. Each positive defect determines a unique colouring of $C$,
alternating elsewhere. Only its endpoints can be overloaded. Call a
vertex--defect incidence forbidden if the vertex's matching mate is
positive in that candidate.
A positive external mate forbids both incidences, and a negative one
forbids neither. For an internal matching chord $vw$, the two candidates
incident with $v$ agree at $v$ and give opposite signs to every other
vertex. Exactly one therefore makes $w$ positive. Counting chord
endpoints separately, there are
\[
  2P+(m-P-N)=m+P-N
\]
forbidden incidences. Each excluded edge uses a forbidden incidence, leaving at least
$N-P$ choices. Their defect endpoints have negative mates; every other
vertex has two opposite cycle neighbours. The total charge is $+1$,
contributed by $C$, and both root neighbours are negative.
\end{proof}

For each even cycle $Q$, put $d_Q=P_Q-N_Q$, counting only matching
edges from $C$ to $Q$. The phase of $R$ is fixed by $r$; reversing
any other $Q$ negates $d_Q$. Thus the sufficient condition is
\begin{equation}\label{eq:root-phase}
 d_R-\sum_{Q\ne R}|d_Q|<0.
\end{equation}
In particular, it holds if $d_R\le0$: when $d_R=0$, the odd number
of external matching incidences of $C$ makes some other $d_Q$ odd.

\begin{corollary}\label{cor:chordless-cycle}
Suppose a finite simple connected bridgeless cubic graph has a spanning factor consisting of exactly two
odd cycles $A,C$, and $A$ has no chord. Subdividing any specified cycle
edge of $A$ admits a rooted colouring with a free root, even when $C$
has matching chords.
\end{corollary}
\begin{proof}
After subdivision, alternate on $R=A+r$ with $r$ positive. All old
vertices of $A$ have their matching mates on $C$, so
$P=(|A|-1)/2$ and $N=(|A|+1)/2$. Apply
Proposition~\ref{prop:odd-phase}.
\end{proof}
The corollary covers edges of the chordless cycle, not joining edges
or edges of the chorded cycle. Additional even factor cycles require
\eqref{eq:root-phase}; chordlessness alone no longer suffices.

\subsection{Where a subdivision can fail}
Call an edge of a cubic graph \emph{good} if its subdivision admits a
rooted colouring. Goodness is invariant under automorphisms.

\begin{proposition}\label{prop:good-edges}
Let $G$ be a connected simple cubic graph of order $n$ admitting a
$2$-bisection. The edges that are not good form a union of vertex-disjoint
paths. At least $n/2+4$ edges are good. If $G$ is vertex-transitive,
every edge is good.
\end{proposition}
\begin{proof}
Choose a $2$-bisection minimizing the monochromatic edges. Each is
good, as is every proper edge with a free endpoint. The remaining
edges form a graph $F$ of maximum degree two. A cycle $D$ in $F$
alternates signs, and each of its vertices has its monochromatic mate
off its two cycle edges. Flipping $D$ preserves balance and validity
and makes every edge leaving $D$ proper. Minimality forbids any such
edge; connectedness makes $D$ spanning. Its complementary matching and
two alternating edge colours give a three-edge-colouring, so every edge
is good. Otherwise $F$, and hence its subgraph of edges that are not
good, is a linear forest.

Let $f$ be the number of free vertices. The two classes have equal
numbers of monochromatic edges by the cubic degree sum, hence equal
numbers of free vertices. If $f=0$, the proper edges form even cycles
and again every edge is good. Otherwise $f\ge2$ is even. Besides the
$(n-f)/2$ monochromatic edges, all $3f-e_0$ edges incident with free
vertices are good, where $e_0$ counts edges between free vertices.
For $f=2$, simplicity gives $e_0\le1$ and the bound $n/2+4$.
For $f\ge4$, use $e_0\le3f/2$ to get at least $n/2+f$.
For $f=0$, all $3n/2\ge n/2+4$ edges work since $n\ge4$.
Equality holds for $K_4$, whose six edges are good.

If $G$ is vertex-transitive and a $2$-bisection has a free vertex,
move it to an endpoint of the specified edge. Otherwise the
three-edge-colouring argument applies.
\end{proof}
Consequently every edge orbit containing a cycle consists of good edges.
Theorem~\ref{thm:main} supplies the bisection hypothesis for bridgeless
cores other than Petersen; Theorem~\ref{thm:permutation} covers Petersen
itself. Thus every prescribed subdivision of a connected simple
bridgeless vertex-transitive cubic graph admits a rooted colouring.
An isolated bad edge in an asymmetric core remains possible.

\input{sections/shore-tools}

%% file: sections/shore-tools.tex
\subsection{Bipartite substitutions and a root-triangle reduction}
These reductions also cover Petersen. Label it by outer cycle $012340$, spokes $i(i+5)$, and inner
edges $57,79,96,68,85$. In Petersen minus $01$, the positive set
\begin{equation}\label{eq:petersen-port}
 \{0,1,2,8,9\}
\end{equation}
gives a balanced admissible colouring with positive terminals:
$0$ is free and $1$ has positive neighbour $2$. Edge-transitivity
covers every deleted edge.

For parallel completions we extend Theorem~\ref{thm:main}. As in
Section~\ref{sec:reductions}, parallel edges count separately toward
the monochromatic degree bound of one.
\begin{lemma}\label{lem:parallel-completion}
Every connected loopless bridgeless cubic multigraph other than Petersen
has a $2$-bisection. If a pair of parallel-edge endpoints is specified,
their colours can be chosen opposite.
\end{lemma}
\begin{proof}
Induct on the order, using Theorem~\ref{thm:main} for simple graphs.
The triple-edge graph is immediate. Otherwise choose a digon $ab$,
the specified one if present, and let $x,y$ be the other neighbours.
They are distinct, since $x=y$ would force a bridge at $x$.
Delete $a,b$ and add $xy$. The smaller graph is loopless, connected
and bridgeless: replace the path $xaby$ by $xy$ in cycles.

If the added edge is parallel, use the strengthened induction to make
$x,y$ opposite. If it is not parallel, a $2$-bisection suffices:
opposite terminals take new vertices $a,b$ opposite to their respective
neighbours; equal terminals become free when $xy$ is deleted and take
opposite $a,b$ in either order.

If the smaller graph is Petersen,
use \eqref{eq:petersen-port}, giving the common terminal sign to the
new vertex adjacent to its free terminal. In every case $a,b$ are
opposite, balance is preserved and all attachments are admissible.
\end{proof}

\begin{proposition}\label{prop:rooted-reductions}
The following constructions preserve rooted colourability.
\begin{enumerate}
\item Let a two-edge cut of a connected simple bridgeless cubic graph
separate a bipartite piece $S$ from a piece $T$. Every edge inside $S$
and both cut edges are good.
\item If every edge of such a cubic graph is good, this remains true
after replacing an edge by a connected bipartite two-terminal graph,
whose terminals have degree two and whose other vertices have degree
three, provided the resulting graph is simple and bridgeless.
\item Every shore with a triangle through its root admits a rooted
colouring.
\end{enumerate}
\end{proposition}
\begin{proof}
Write the cut edges as $ua,vb$, with $u,v\in S$ and $a,b\in T$.
The ports on either side are distinct; coincident ports would force
a bridge. The bipartition degree sums give three times the difference of part
sizes equal to the difference of their port counts, of absolute value
at most two. Thus the parts are equal and the ports opposite. Every
proper colouring of $S$ is balanced.

The cubic completion $T+ab$ is loopless and bridgeless, because a cycle's
excursion through $S$ can be replaced by $ab$. By Theorem~\ref{thm:main}, Lemma~\ref{lem:parallel-completion}, and
\eqref{eq:petersen-port}, $T$ has a balanced admissible colouring
in which equal-coloured ports include a free port: deleting a
monochromatic added edge frees both ends; a parallel added edge permits
opposite ends; Petersen has the displayed colouring.

If $a,b$ are opposite, phase $S$ to make both seams proper. If they
agree, phase $S$ so its unique monochromatic seam meets a free port of
$T$. To subdivide an edge inside $S$, give the root either sign, except that it must oppose an endpoint
already matched at a seam. At most one endpoint has this restriction. To subdivide $ua$, instead phase $S$ to make $vb$ proper
and give the root sign $-\sigma(a)$. Any equality is at $u$, which
was free inside $S$. The old vertices remain balanced, proving (1).

For (2), new edges are covered by (1). For a root on an unchanged edge,
retain its rooted colouring of the old graph and properly colour the
inserted piece. Opposite old attachment signs permit two proper seams;
equal signs leave both attachments free after deletion of their old edge.
The new piece is balanced, so the root retains its required majority.

For (3), write the triangle as $ruv$, and let $a,b$ be its external
neighbours. Again $a\ne b$, or a bridge would result. Delete the triangle
and add $ab$; its exterior is connected, and every exterior bridge is
bypassed by $ab$, so the completion is loopless and bridgeless.
As above its edge-deleted exterior has a balanced colouring in which
equal terminals include a free terminal. Choose $u,v$ opposite. For
opposite $a,b$, make both seams proper; for equal $a,b$, give their
common sign to the new vertex at a free terminal. Give $r$ the sign
of the other new vertex in the latter case, and either sign in the
former. Admissibility is preserved, and the exterior together with $u,v$
remains balanced.
\end{proof}

Bipartite substitutions may therefore be iterated in all the established
families. For cycle-permutation cores this is independent of
Theorem~\ref{thm:main}: the published cycle-permutation bisection theorem
supplies each initial non-Petersen completion \cite[Theorem~2.12]{abreu};
\eqref{eq:petersen-port} supplies Petersen; and a proper phase on an
inserted bipartite piece preserves a bisection thereafter. A minimum
rooted counterexample cannot have a triangle through its root.

%% file: sections/root-obstruction.tex
\subsection{A prescribed matching at a root}\label{subsec:rootobstruction}

Every cubic graph with exactly one bridge has a perfect matching.
Indeed, delete the root $r$ from a shore $H$. For any
$S\subseteq V(H-r)$, an odd component of $H-r-S$ has an odd edge
boundary in $H$, of size at least three by bridgelessness. If there
are $q$ such components then $3q\le 3|S|+2$. Tutte's criterion \cite{tutte} gives
a perfect matching of $H-r$; the bridge completes the two matchings.

Cutting every edge of a prescribed perfect matching would balance
$H-r$, but this stronger requirement can fail. Take a
perfect matching $M$ of Petersen and replace one edge $uv\in M$ by a
square $ab yx a$ with seams $ua,vb$. Join a new root $r$ to $x,y$.
The shore is simple and bridgeless. In a colouring cutting every edge of $(M-uv)\cup\{ua,vb,xy\}$, we have $x\ne y$ in colour.
If $a,b$ agreed, their common edge would force both $x$ and $y$ to
have the other colour. Thus $a,b$ differ, as do $u,v$. Restoring $uv$ would give an
admissible colouring of Petersen cutting $M$, hence an impossible
$2$-bisection. The matching cannot be prescribed arbitrarily.

%% file: sections/root-limit.tex
\subsection{A limitation of two-terminal replacements}\label{subsec:root-limit}
Replacing a root by a fixed cubic gadget and applying
Theorem~\ref{thm:main} does not make every resulting bisection
transferable while keeping the exterior fixed.

\begin{proposition}\label{prop:root-cap-limit}
Let $C$ be a finite connected simple graph with distinct degree-two
terminals $x,y$ and all other degrees three. Suppose that adding a new
edge $xy$ gives a bridgeless cubic multigraph; the new edge may be
parallel to an existing edge. There is a finite simple connected bridgeless cubic graph $G$, formed
by joining $x,y$ to the terminals of a disjoint graph, with a
$2$-bisection whose exterior colouring does not extend to a rooted
colouring when $C$ is replaced by a single root. This replacement
produces a shore.
\end{proposition}

\begin{proof}
First we colour $C$ admissibly with opposite terminal signs. Write
$J=C+e$, where $e=xy$ is the new closing edge. Every specified
edge $ab$ of a bridgeless loopless cubic multigraph lies in a perfect
matching. Indeed, for $S\subseteq V(J)\setminus\{a,b\}$, let $q$ count
the odd components of $J-\{a,b\}-S$. Each has an odd edge boundary
of size at least three. The boundaries end in $S\cup\{a,b\}$, with at most four incidences
at $\{a,b\}$. Thus
$3q\le3|S|+4$. Since $|V(J)\setminus\{a,b\}|$ is even,
$q\equiv|S|\pmod2$, so $q\le|S|$. Tutte's perfect matching
criterion \cite{tutte} applied to $J-\{a,b\}$ proves the assertion.

Choose a perfect matching $M$ containing $e$, and a perfect matching
$N$ containing another edge at $x$, so that $e\notin N$.
The component of $M\mathbin{\triangle}N$ containing $e$ is an even
alternating cycle. Deleting $e$ leaves an odd-length $x$--$y$ path
$P$ in $C$. A two-edge cycle gives a one-edge path. Alternate signs along $P$
and freeze them. Interior vertices have two opposite-sign path
neighbours; terminals have one and degree two. Thus frozen vertices
remain admissible whatever the other signs. Assign
signs arbitrarily off $P$ and flip any unfrozen vertex with at least
two like neighbours. Each flip decreases the monochromatic-edge count, so the process
terminates with the required colouring.

Let $q_C$ be its charge. If $q_C\ne0$, take a second copy of $C$
with all signs reversed and join corresponding terminals. The joins are proper, giving a $2$-bisection. Replacing the first
copy by a root leaves exterior charge $-q_C\ne0$, precluding a
rooted colouring with those signs.

If $q_C=0$, use instead a diamond $D=K_4-ab$, with terminals $a,b$
and other vertices $c,d$. Give $a,c$ positive signs and $b,d$ negative
signs. This is balanced and admissible, and both terminals already
have a like neighbour. Join the terminals of $C$ to those of $D$
so that both joining edges are proper. This is again a $2$-bisection. Replacing $C$ by a root gives one
of $a,b$ a second like neighbour, whichever sign the root takes.

Both constructions give simple connected cubic graphs. Every bridge
of $C$ separates its terminals, since adding $xy$ removes all bridges.
Joining two copies, or joining $C$ to the diamond, bypasses each
such bridge through the other piece; each joining edge also lies on
a cycle. Hence $G$ is bridgeless. Replacing $C$ by the two-edge path
through the root similarly gives a bridgeless shore.
\end{proof}

The obstruction concerns a specified bisection and fixed exterior,
not rooted colourability of the shore. Selecting a suitable bisection
or recolouring the exterior may still yield a reduction.

%% file: sections/rooted-data.tex
\subsection{A finite test beyond two cycles}\label{subsec:rooted-data}
The oddness of a cubic graph is the least number of odd cycles in a
spanning $2$-factor. A cycle-permutation graph has oddness at most two.
Goedgebeur, M\'a\v{c}ajov\'a and \v{S}koviera classified the 31 snarks
of order 44, oddness four and cyclic connectivity exactly four
\cite[Theorem~6 in the preprint]{gms}.
Subdividing each of their 66 edges gives $31\cdot66=2{,}046$ marked
shores. All admit rooted colourings. Each witness has a positive root
and splits the 44 old vertices $22$--$22$; the local check counts
like-coloured neighbours at every vertex. The
\href{https://github.com/michaeliu4/ban-linial-bisections/releases/tag/v1.2.0}{verification archive}
contains the graph list and all edge-indexed witnesses.

%% file: sections/conclusion.tex
\section{Concluding remarks}\label{sec:closing}

Does every shore admit an admissible colouring that balances the vertices outside
its root? By Section~\ref{sec:rooted}, this is the one-bridge case of
Esperet, Mazzuoccolo and Tarsi's conjecture for cubic graphs with a
perfect matching \cite[Conjecture~9]{emt}. An affirmative answer would extend the exact bisection theorem to every
connected simple cubic graph with exactly one bridge. The Petersen construction in
Section~\ref{subsec:rootobstruction} shows why one cannot prescribe a
matching off the root and require every edge of it to be cut.

Can one find the $2$-bisection of Theorem~\ref{thm:main} in polynomial
time? Each descent takes at most $|E(G)|$ flips. The obstacle to an efficient construction is the choice of starting
colouring: the proof minimizes the cost among colourings that reach
opposite majorities, then maximizes the size of a linked component
over all qualifying colourings.

%% file: sections/verification.tex
\section{Finite calculations}\label{sec:checks}

The finite tests take a body and prescribed exterior signs as input.
Sections~\ref{sec:reductions}--\ref{sec:terminal} show which bodies
can occur. The programs, inputs and witness colourings are archived in release
\href{https://github.com/michaeliu4/ban-linial-bisections/releases/tag/v1.2.0}{v1.2.0 of \nolinkurl{michaeliu4/ban-linial-bisections}}.

\subsection*{A cap with physical boundary conditions}

For each of the $2^{|B|}$ signings of a body $B$, count the
monochromatic internal edges and seams at each endpoint. A body vertex allows one equality. At an exterior contact, subtract from one
the number of monochromatic edges wholly in the exterior after the prescribed move. Seams to the same contact share this allowance.

A request prescribes the exterior signs after a flip, the seams that
must be proper, and the charge in $B$. Retain a signing if it meets
these conditions and all vertex allowances. Equation~\eqref{eq:flip}
accounts for the exterior charge. Sections~\ref{sec:contacts}--\ref{sec:terminal}
establish the allowances for each move; Appendix~\ref{app:contact-certificate}
treats identifications among negative contacts.

For example, the two ends of the ten-vertex seed in
Figure~\ref{fig:strip-seed} must use the same colouring of
$z_0,\ldots,z_9$. On the left the first two seams share $z_8$,
and on the right the first two share $z_9$
\eqref{eq:strip-end-owners}. Each such pair uses one vertex's allowance.
An independent whole-seed enumeration compares the complete attainable
charge sets with the two-end calculation for all $4^8=65\,536$ signed
boundary words, including the $18\,104$ words with no feasible seed.

\subsection*{Checks for strips of unbounded length}

Section~\ref{sec:strip} represents each unmarked cell by its two
boundary signatures and half the excess over its native charge. A signature
specifies the signs and spare matching capacities of four contacts.
Of the $7{,}012$ weighted triples attainable with seven cells, every
one occurs with eight cells and the same excess. Composition then
lifts each successful unmarked gap of length seven to any longer gap.
The marked cells are retained. At a first return two seams meet the
same physical vertex, and both must be proper if that vertex has
already acquired a match in the exterior.

\subsection*{Triangle expansions of Petersen}

\textup{(R3)} Expanding any nonempty subset of Petersen vertices to
triangles gives a graph with a $2$-bisection.

To check this, let $S$ be the expanded subset. An admissible triangle
has majority sign $\tau_u$, charge $\tau_u$, and a unique minority
corner facing some neighbour $m(u)$. Enumerate the $\binom{10}{5}/2=126$
balanced words $\tau$ up to sign reversal and the three choices of
$m(u)$ at each $u\in S$. An unexpanded vertex has sign $\tau_u$.
In an expanded triangle only the corner facing $m(u)$ has sign $-\tau_u$.

Apply \eqref{eq:reduction-sign-test} to the triangles and the fifteen
edges joining the designated corners or unexpanded vertices. All
$2^{10}-1=1023$ nonempty subsets have a witness. Permuting corners gives
an isomorphic graph. The verifier is
\texttt{checks/petersen-triangle-expansions.js}.

Now let $H$ be the host of a smallest counterexample $G$ in
Lemma~\ref{lem:host}, with expanded set $S$. Then $H$ differs from Petersen:
for $S=\varnothing$ it is $G$, and otherwise \textup{(R3)} would bisect $G$.
For $S\ne\varnothing$, $|V(H)|=|V(G)|-2|S|$, so minimality gives a
$2$-bisection of $H$.

\subsection*{Coverage and reproducibility}

Table~\ref{tab:finite} gives the principal finite domains. The strip checks
support Lemma~\ref{lem:strip}. The archive README maps the checks to their programs.
A failed first move is retained whenever its failure determines which
move to use next.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}p{0.47\textwidth}p{0.45\textwidth}@{}}
\toprule
Finite predicate & Extent of the check \\
\midrule
Petersen restorations $K_0,K_1,K_2$ \textup{(R1)} &
2\,160 labelled cases for each body: 360 incident-edge and
1\,800 disjoint-edge cases; 6\,480 in total \\
Marked-square transfer \textup{(R2)} &
120 eligible signed boundary rows \\
Nonempty triangle expansions of Petersen \textup{(R3)} &
All $2^{10}-1=1{,}023$ marked subsets \\
Early strip births & Single-flip searches on $13,16,19$ vertices, for
eight seed ports and three ports at each of the next two left births \\
Unmarked strip transfer & All $7{,}012$ weighted triples at length
seven occur at length eight \\
Ten-vertex tree (Lemma~\ref{lem:ten-cap}) &
166 charge and proper-seam requests \\
Mated-midpoint guards and physical first return &
34\,304 and 10\,720 profiles, respectively \\
Passive strip-port adjacency &
529\,536 profiles; every candidate path or cycle has a repairable edge \\
Sparse strip interfaces &
825\,728 profiles across six stated move types \\
Shared active midpoint &
551\,808 profiles; all 3\,072 cases needing the third move admit it \\
Private active midpoint and change of growing sign &
11\,520 private profiles, with the 256 specified growth cases;
504 sign-change profiles \\
Twelve-vertex rotation (Lemma~\ref{lem:twelve-tables}) &
24 single-port requests, 60 pairs, 40 eligible triples and
162 residual cross-row cycle templates \\
\bottomrule
\end{tabular}
\caption{Principal finite calculations. Each uses exact integer arithmetic.}
\label{tab:finite}
\end{table}

The first command runs the main Python and JavaScript checks. The next two
verify the local words and early births, and the rooted witnesses, respectively.
\begin{verbatim}
python3 run.py
python3 extensions/manuscript-local/run.py
python3 extensions/order44-rooted/verify.py
\end{verbatim}
The main checks include independent implementations of the two-end strip
and whole-seed calculations.

%% file: sections/contact-certificate.tex
\subsection{The direct negative-contact certificate}\label{app:contact-certificate}

Lemma~\ref{lem:passive} reduces ten replacement words to the boundary test
below. Different names for exterior contacts may denote the same vertex.
We must count all the equal-colour edges it receives.

An exposed \emph{role} is one edge from a body vertex, its owner, to
an exterior contact.  The role types and their old signs are
\[
\begin{array}{c|c|l}
\text{type}&\text{sign}&\text{condition in the native colouring}\\ \hline
\mathtt P&+&\text{physically free}\\
\mathtt N&-&\text{physically free}\\
\mathtt M&+&\text{the old matching mate of its owner}\\
\mathtt m&-&\text{the old matching mate of its owner}\\
\mathtt e&-&\text{free in }E_C=G-\{C,A,B,J\}.
\end{array}
\]
A contact of type $\mathtt e$ can be free in $G$ or matched to one of
$A,B,J$. For example, $t:\mathtt{eM}$ specifies two contacts: its
negative far tip and its positive old mate. Their signs distinguish them.

Tables~\ref{tab:contact-bodies} and~\ref{tab:contact-variants} give the
body data. Write
\[
 S=\{CA,CB,CJ\},\qquad I=\{Aq,qr,Br,qt\}.
\]
Add each variant's links to its base edges. Unlisted body signs are
negative. Read the replacement in the given vertex order, with $1=+1$
and $0=-1$. The role list gives all exposed incidences after the links
are added.

\begin{table}[H]
\centering\small
\begin{tabular}{@{}c l l p{0.41\textwidth}@{}}
\toprule
Family & Vertex order & Native positive set & Base edges \\
\midrule
$8$ & $CABJqrst$ & $Crt$ & $S\cup I\cup\{rs,Js\}$ \\
$9$ & $CABJqrstw$ & $Crtw$ & $S\cup I\cup\{rs,Js,sw,tw\}$ \\
$12$ & $CDABJLRqrstw$ & $CDrtw$ &
$S\cup I\cup\{rs,Js,DA,DL,DR,sw\}$ \\
$2$ & $CDABJLRqtu$ & $CDtu$ &
$S\cup\{DA,DL,DR,Aq,qt,qu\}$ \\
$A$ & $CDABJLMqrt$ & $CDrt$ & $S\cup I\cup\{DA,DL,DM\}$ \\
$J$ & $CDABJLMqrt$ & $CDrt$ & $S\cup I\cup\{DJ,DL,DM\}$ \\
$D$ & $CDABJLMRqrt$ & $CDrt$ & $S\cup I\cup\{DL,DM,DR\}$ \\
\bottomrule
\end{tabular}
\caption{Body templates for the direct negative-contact repairs.
Family $2$ is the two-active case; $A,J$ indicate the shared arm,
and $D$ indicates disjoint stars.}
\label{tab:contact-bodies}
\end{table}

\begingroup
\small
\begin{longtable}{@{}l@{\hspace{12pt}}l@{\hspace{12pt}}l@{\hspace{12pt}}>{\raggedright\arraybackslash}p{0.44\textwidth}@{\hspace{12pt}}r@{}}
\caption{All sixteen labelled variants and their retained partition
counts.  The first part of a variant label is its family in
Table~\ref{tab:contact-bodies}.}\label{tab:contact-variants}\\
\toprule
Variant & \shortstack[l]{Added\\links} & Replacement & Exposed roles by owner & Count \\
\midrule
\endfirsthead
\multicolumn{5}{l}{\textit{Table~\ref{tab:contact-variants}, continued}}\\
\toprule
Variant & \shortstack[l]{Added\\links} & Replacement & Exposed roles by owner & Count \\
\midrule
\endhead
$8$ & $\varnothing$ & $10101010$ &
$A:\mathtt P,\allowbreak\ B:\mathtt m,\allowbreak\ J:\mathtt P,\allowbreak\ s:\mathtt P,\allowbreak\ t:\mathtt{eM}$ & 4 \\
$9$ & $\varnothing$ & $101010110$ &
$A:\mathtt P,\allowbreak\ B:\mathtt m,\allowbreak\ J:\mathtt P,\allowbreak\ t:\mathtt e,\allowbreak\ w:\mathtt e$ & 3 \\
$12/0$ & $\varnothing$ & $001101100110$ &
$B:\mathtt m,\allowbreak\ J:\mathtt P,\allowbreak\ L:\mathtt{Pm},\allowbreak\ R:\mathtt{Pm},\allowbreak\ t:\mathtt{eM},\allowbreak\ w:\mathtt{eM}$ & 15 \\
$12/L$ & $BL$ & $100001111001$ &
$J:\mathtt P,\allowbreak\ L:\mathtt P,\allowbreak\ R:\mathtt{Pm},\allowbreak\ t:\mathtt{eM},\allowbreak\ w:\mathtt{eM}$ & 6 \\
$12/R$ & $BR$ & $100001111001$ &
$J:\mathtt P,\allowbreak\ L:\mathtt{Pm},\allowbreak\ R:\mathtt P,\allowbreak\ t:\mathtt{eM},\allowbreak\ w:\mathtt{eM}$ & 6 \\
$2/1$ & $BL$ & $0011101100$ &
$B:\mathtt P,\allowbreak\ J:\mathtt{Pm},\allowbreak\ L:\mathtt P,\allowbreak\ R:\mathtt{Pm},\allowbreak\ t:\mathtt{eM},\allowbreak\ u:\mathtt{eM}$ & 3 \\
$2/2$ & $BL,JR$ & $0010110011$ &
$B:\mathtt P,\allowbreak\ J:\mathtt P,\allowbreak\ L:\mathtt P,\allowbreak\ R:\mathtt P,\allowbreak\ t:\mathtt{eM},\allowbreak\ u:\mathtt{eM}$ & 1 \\
$A/0$ & $\varnothing$ & $1001011100$ &
$B:\mathtt m,\allowbreak\ J:\mathtt{Pm},\allowbreak\ L:\mathtt{Pm},\allowbreak\ M:\mathtt{Pm},\allowbreak\ r:\mathtt N,\allowbreak\ t:\mathtt{NM}$ & 3 \\
$A/JL$ & $JL$ & $1001011100$ &
$B:\mathtt m,\allowbreak\ J:\mathtt P,\allowbreak\ L:\mathtt P,\allowbreak\ M:\mathtt{Pm},\allowbreak\ r:\mathtt N,\allowbreak\ t:\mathtt{NM}$ & 2 \\
$A/JM$ & $JM$ & $1001011100$ &
$B:\mathtt m,\allowbreak\ J:\mathtt P,\allowbreak\ L:\mathtt{Pm},\allowbreak\ M:\mathtt P,\allowbreak\ r:\mathtt N,\allowbreak\ t:\mathtt{NM}$ & 2 \\
$A/BL$ & $BL$ & $1000011110$ &
$J:\mathtt{Pm},\allowbreak\ L:\mathtt P,\allowbreak\ M:\mathtt{Pm},\allowbreak\ r:\mathtt N,\allowbreak\ t:\mathtt{NM}$ & 3 \\
$A/BLJ$ & $BL,JM$ & $1000011110$ &
$J:\mathtt P,\allowbreak\ L:\mathtt P,\allowbreak\ M:\mathtt P,\allowbreak\ r:\mathtt N,\allowbreak\ t:\mathtt{NM}$ & 2 \\
$J/0$ & $\varnothing$ & $0001111100$ &
$A:\mathtt P,\allowbreak\ B:\mathtt m,\allowbreak\ J:\mathtt m,\allowbreak\ L:\mathtt{Pm},\allowbreak\ M:\mathtt{Pm},\allowbreak\ r:\mathtt N,\allowbreak\ t:\mathtt{NM}$ & 3 \\
$D/BL$ & $BL$ & $10010011100$ &
$A:\mathtt P,\allowbreak\ J:\mathtt{Pm},\allowbreak\ L:\mathtt P,\allowbreak\ M:\mathtt{Pm},\allowbreak\ R:\mathtt{Pm},\allowbreak\ r:\mathtt N,\allowbreak\ t:\mathtt{NM}$ & 13 \\
$D/BLM$ & $BL,JM$ & $10010011100$ &
$A:\mathtt P,\allowbreak\ J:\mathtt P,\allowbreak\ L:\mathtt P,\allowbreak\ M:\mathtt P,\allowbreak\ R:\mathtt{Pm},\allowbreak\ r:\mathtt N,\allowbreak\ t:\mathtt{NM}$ & 13 \\
$D/BLR$ & $BL,JR$ & $10010011100$ &
$A:\mathtt P,\allowbreak\ J:\mathtt P,\allowbreak\ L:\mathtt P,\allowbreak\ M:\mathtt{Pm},\allowbreak\ R:\mathtt P,\allowbreak\ r:\mathtt N,\allowbreak\ t:\mathtt{NM}$ & 13 \\
\midrule
\multicolumn{4}{r}{Total retained partitions} & 92 \\
\bottomrule
\end{longtable}
\endgroup

Enumerate partitions of the labelled roles without quotienting by
automorphisms. Each block contains at most three roles, all of one sign
and with distinct owners. Represent the block by one vertex joined to
its owners. The resulting simple graph $H$ has degree three on the
body and at most three outside it. Insert no exterior--exterior edges.

For a block $B_0$ of sign $s$, let
\[
 O(B_0)=\{v:\text{$v$ owns a role in $B_0$ and its native sign is $s$}\}.
\]
Retain the partition exactly when all of the following hold:
\begin{enumerate}
\item The graph $H$ has no simple $4$-cycle, and no simple
$3$-cycle and simple $5$-cycle have a common vertex.  Cycles
need not be induced.
\item For every block, $|O(B_0)|\leq1$.  If the block contains
a role of type $\mathtt P$ or $\mathtt N$, then $O(B_0)$ is
empty.  If it contains a role of type $\mathtt e$, then
$O(B_0)\subseteq\{A,B,J\}$.  A role of type $\mathtt M$ or
$\mathtt m$ already has an equally signed owner in the listed
native colouring, so it supplies the asserted old matching edge.
\item Only in variants $2/1$ and $2/2$, inspect the owners
in $\{B,J,L,R\}$ of all $\mathtt P$ roles in each block.
If more than one occurs, there must be exactly two and the
edge between those owners must occur in $H$.
\end{enumerate}
In the two variants of the third filter, every good positive centre
owns the shared arm $A$, so $K=\{C,D\}$ and Lemma~\ref{lem:port-geometry}
applies. Other variants allow a positive contact to be a good centre
outside the patch.
 
Check the old and new monochromatic degrees at every body vertex, with
all role incidences present. Both must be at most one, and the new
word must have exactly one more positive vertex. Distinct owners within
a block make these tests independent of identifications.
For every retained partition, with replacement sign $\tau$, check
\[
 \bigl|\{v:\text{$v$ owns a role in $B_0$ and }\tau(v)=s\}\bigr|\leq1
 \qquad\text{for every block }B_0.
\]
All $92$ retained partitions satisfy the inequality. Thus the new
colouring gains charge two and respects the allowance at every contact.

Every physical instance gives a retained partition by identifying equal
contacts. Unlisted edges keep their signs. Every such edge incident to a contact was proper:
a $\mathtt P$ or $\mathtt N$ contact was free, an $\mathtt M$ or $\mathtt m$
contact was matched to its owner, and an $\mathtt e$ contact could only
be matched to $A,B,J$. Restoring the exterior therefore preserves
admissibility. Testing additional partitions that have no cubic
completion only strengthens the check. The verifier is
\texttt{checks/check\_negative\_caps.py} in the public archive.